\documentclass[11pt,a4paper]{article}
\usepackage[toc,page]{appendix}
\usepackage{tocbibind}
\usepackage{anyfontsize}
\IfFileExists{biblatex.sty}{%
  \usepackage[backend=biber,style=alphabetic]{biblatex}
  \addbibresource{biblio_merged.bib}
}{%
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \newcommand{\printbibliography}{\bibliographystyle{alpha}\bibliography{biblio_merged}}
}
\IfFileExists{stmaryrd.sty}{\usepackage{stmaryrd}}{}   
\usepackage{amsmath,amscd}
\usepackage{verbatim}
\usepackage{mathrsfs}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{mathtools}
\usepackage{todonotes}
\usepackage{amsthm,longtable} 
\usepackage{booktabs}
\usepackage{amssymb}
\IfFileExists{faktor.sty}{\usepackage{faktor}}{}
\usepackage{xfrac}
\usepackage{mdframed}
\usepackage[margin=2.5 cm]{geometry}
\usepackage{enumerate}
\usepackage{bm}
\usepackage{url}
\usepackage[colorlinks={true},linkcolor={blue},citecolor={blue}, urlcolor={blue}]{hyperref}
\usepackage[noabbrev,nameinlink]{cleveref}
\usepackage{comment}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{spy,calc,intersections,through,hobby,patterns,decorations.pathmorphing}
\theoremstyle{plain}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\RR}{\mathbb R}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\Fp}{\mathbf F_p}

\newcommand{\Cp}{\mathbf C_p}
\newcommand{\OCp}{\mathcal{O}_{\mathbf{C}_p}}

\newcommand{\OD}{\mathcal O_D}

\newcommand{\OL}{\mathcal O_L}
\newcommand{\Os}{\mathcal O_{L,s}}
\newcommand{\PP}{\mathfrak P}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\A}{\mathfrak A}
\newcommand{\Nrd}{\operatorname{Nrd}}

\newcommand{\nrd}{\operatorname{nrd}}

\newcommand{\an}{{\mathrm{an}}}

\newcommand{\ad}{\mathrm{ad}}

\newcommand{\Y}{\mathcal Y}
\newcommand{\K}{\mathcal K}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\Spec}{Spec}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\GG}{\widetilde G}
\newcommand{\M}{\mathcal M_{\infty,\eta}^{\circ,\mathrm{ad}}}

\DeclareMathOperator{\Spf}{Spf}

\DeclareMathOperator{\trop}{trop}
\DeclareMathOperator{\qlog}{qlog}

\definecolor{Ucolor}{HTML}{157E85}
\definecolor{Rcolor}{HTML}{B67527}
\definecolor{AScolor}{HTML}{356AA0}
\definecolor{Hcolor}{HTML}{7554A4}
\definecolor{Ocolor}{HTML}{72808D}

\tikzset{
  vertex/.style={
    draw, rounded corners=2pt, align=center, thick,
    minimum height=8mm, inner sep=4pt, font=\small
  },
  ordinary/.style={
    vertex, draw=gray, fill=gray!6,
    minimum width=18mm, font=\scriptsize
  },
  U/.style={
    vertex, draw=Ucolor, fill=Ucolor!8, minimum width=11mm
  },
  R/.style={
    vertex, draw=Rcolor, fill=Rcolor!9, minimum width=11mm
  },
  H/.style={
    vertex, draw=Hcolor, fill=Hcolor!8, minimum width=26mm
  },
  AS/.style={
    vertex, draw=AScolor, fill=AScolor!7, minimum width=26mm
  },
  count/.style={
    fill=white, inner sep=2pt, align=center, font=\scriptsize
  }
}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\theoremstyle{plain}
\newtheorem{lemma}[definition]{Lemma}
\theoremstyle{plain}
\newtheorem{theorem}[definition]{Theorem}
\theoremstyle{plain}
\newtheorem{corollary}[definition]{Corollary}
\theoremstyle{plain}
\newtheorem{proposition}[definition]{Proposition}
\theoremstyle{remark}

\theoremstyle{plain}

\theoremstyle{definition}
\newtheorem{remark}[definition]{Remark}
\theoremstyle{definition}
\newtheorem{example}[definition]{Example}
\theoremstyle{remark}

\title{Non-Archimedean metrics on modular curves}
\author{Paolo Dolce \and Paul Alexander Helminck \and Pietro Mercuri}
\date{}
\begin{document}

\maketitle
\begin{abstract}
We use tropicalizations of quasi-logarithms on infinite-level
Lubin--Tate spaces, together with the results of \cite{WS16}
and \cite{Hel24}, to determine the semistable reduction type
of any modular curve at primes $p>3$. Our description includes
explicit formulas for the lengths of all edges in the dual
intersection graph of a semistable model, or equivalently,
for the thicknesses of the corresponding nodes.

For $X_0(N)$, we determine these graphs explicitly. As an
application, we obtain an asymptotic formula for the stable
Faltings height of $J_0(N)$ and asymptotic bounds for the
essential minimum of $X_0(N)$ as $N$ tends
to infinity through integers coprime to $6$.
\end{abstract}

\makeatletter
\@starttoc{toc}
\makeatother

\section{Introduction}

Semistable models of curves play an important role in Arakelov geometry, as they give a way to determine invariants such as canonical N\'{e}ron-Tate heights, the stable Faltings height and the self-intersection of the Arakelov canonical divisor. To determine these invariants, one needs the corresponding polarized or weighted metric graph of a semistable model over every prime. This is the dual intersection graph of the semistable model, combined with the genera of the irreducible components and the thicknesses of the singularities.

For modular curves, this polarized metric graph is only known specifically in various restricted cases such as $X_{0}(N)$ for $N$ not too divisible ($v_{p}(N)\leq 4$ and $p>3$), and for arbitrary congruence subgroups of level at most one. In this paper, we show how to obtain the polarized metric graph for arbitrary modular curves over primes away from $2$ and $3$. This can be seen as a complete determination of the semistable reduction type of modular curves.
\begin{theorem}\label{thm:MainTheorem}
    Let $\Gamma\subset \text{SL}_{2}(\ZZ)$ be a congruence subgroup with modular curve $X_{\Gamma}$ over $\Cp$, for $p\neq{2,3}$. Then the metric induced from the CM tree and the tropical quasi-logarithms completely gives the edge lengths of the polarized metric graph of a semistable model of $X_{\Gamma}$.
\end{theorem}
In combination with the results in \cite{WS16} and \cite{Hel24},
this completely determines the polarized metric graphs associated
to modular curves. For the definition of the CM tree and tropical
quasi-logarithms, see Sections~\ref{sec:CMTree}
and~\ref{sec:TropicalQuasiLogarithms1}. We explicitly describe these
graphs for $X_0(N)$ in Section~\ref{sec:GraphForX0N}. The corresponding
group-theoretic calculations are given in the companion paper
\cite{DHMgraphs}.

As a corollary, we obtain various asymptotics for the
Arakelov invariants associated to the curve $X_0(N)$.
We write $g_N$ for the genus of $X_0(N)$ and put
\[
    N_1=\prod_{p\parallel N}p.
\]
Throughout these corollaries, we let $N$ tend to infinity
through integers coprime to $6$.

\begin{corollary}[Stable Faltings height]\label{cor:intro-height}
The stable Faltings height of the Jacobian of $X_0(N)$
satisfies
\[
    h_F^{\mathrm{st}}(J_0(N))
    =
    \frac{g_N}{6}\left(\log N+\log N_1\right)
    +O\left(g_N\log\log N\right).
\]
In particular, for squarefree and squarefull levels,
respectively, we have
\[
    h_F^{\mathrm{st}}(J_0(N))
    \sim
    \begin{cases}
        \dfrac{g_N}{3}\log N,
            &N\text{ squarefree},\\[6pt]
        \dfrac{g_N}{6}\log N,
            &N\text{ squarefull}.
    \end{cases}
\]
\end{corollary}

\begin{corollary}[Asymptotic Bogomolov bounds]\label{cor:intro-bogomolov}
Let $\widehat h_\Theta$ be the N\'eron--Tate height
associated to the canonical principal polarization
of $J_0(N)$. For every $\epsilon>0$ and every sufficiently
large $N$, the set
\[
    \left\{
    P\in X_0(N)(\overline{\QQ}):
    \widehat h_\Theta([P]-[\infty])
    \leq
    (1-\epsilon)
    \left(
        \frac14\log N+\frac1{12}\log N_1
    \right)
    \right\}
\]
is finite. On the other hand, the set
\[
    \left\{
    P\in X_0(N)(\overline{\QQ}):
    \widehat h_\Theta([P]-[\infty])
    \leq
    (2+\epsilon)
    \left(
        \frac14\log N+\frac1{12}\log N_1
    \right)
    \right\}
\]
is infinite.
\end{corollary}

\subsection{Related results in the literature}

For squarefree $N$, we have $N_1=N$, so that
Corollary~\ref{cor:intro-height} gives the asymptotic
$h_F^{\mathrm{st}}(J_0(N))\sim (g_N/3)\log N$ of
Jorgenson and Kramer \cite[Theorem~6.2]{JK}.
Jorgenson, Kramer, Smajlovi\'c and Spilioti give a more precise
asymptotic in this case \cite[Theorem~1.2]{JKSS}.
The bounds in Corollary~\ref{cor:intro-bogomolov} agree with those
of Michel and Ullmo \cite{MU98}, who use twice our height.

For $N=p^r$ with $r\geq2$, we have $N_1=1$, so the leading term
of the stable Faltings height is $(g_N/6)\log N$.
As $p$ tends to infinity, Banerjee and Chaudhuri obtained this
asymptotic and the corresponding Bogomolov bounds for $r=2$
\cite{BC21}, and Banerjee, Chaudhuri and Das obtained them for
$r=3,4$ \cite{BCD26}. For larger fixed $r$, the latter authors
express the remaining contribution in terms of an energy on the
reduction graph \cite[Proposition~3.8]{BCD26}.

For general $N$ prime to $6$, Dolce and Mercuri \cite{DM24}
compute the asymptotic self-intersection of the Arakelov canonical
divisor on the minimal regular model over $\ZZ$.
As observed in \cite[Remark~4.4]{JKSS}, for nonsquarefree $N$ the
arithmetic Noether formula for the stable Faltings height requires
the finite contributions on a semistable model over a number field.
We show that only the primes $p\parallel N$ contribute to their
leading term. This accounts for $\log N_1$ in
Corollary~\ref{cor:intro-height}, even when the prime-power
exponents vary with $N$.

\subsection{The strategy}

We now discuss the overall strategy for finding a semistable model of a modular curve. We follow \cite{Hel24}, emphasizing the new material introduced in this paper. We start by explaining the main new ingredient: tropical quasi-logarithms. These arise as the valuations of the period mappings studied in \cite{HopkinsGross1994} and \cite{ScholzeWeinstein2013}.  %

To explain this, let $L/\QQ_p$ be a quadratic extension with uniformizer $\pi$ and residue field of order $q$. Let $F$ be a Lubin--Tate formal $\mathcal O_L$-module of height one over $\mathcal O_L$. Its underlying formal group has height two. We fix an embedding $L\hookrightarrow\Cp$ and base change $F$ to $\OCp$. We put $h=v(\pi)$ and $c=h/(q-1)$. We choose a parameter $T$ such that $[\pi]_F(T)=\pi T+T^q$.
Its geometric points can be identified with the maximal ideal $\mathfrak{m}_{\Cp}=\{t\in \Cp:|t|<1\}$. We can then consider the universal covering $\widetilde{\mathcal U}(F)$, whose $\Cp$-valued points are given by 
\[
\widetilde{\mathcal U}(F)(\Cp)=\{(t_{0},t_{1},...)\in \mathfrak{m}^{\mathbb{N}}_{\Cp}\,|\,[\pi]_F(t_i)=t_{i-1}\text{ for }i\geq1\}. 
\]
This can be identified with the $\Cp$-valued points of the perfectoid unit disk. We now consider the quasi-logarithm from \cite{ScholzeWeinstein2013}, which is a vector-valued map
\[
\qlog:\widetilde{\mathcal U}(F)\to \mathbb{A}(N)^{\ad}.
\]
Here $N$ is the covariant Dieudonn\'{e} module of $F$ tensored with $\Cp$, and $\mathbb{A}(N)$ is the corresponding affine space. For a $\Cp$-linear map of vector spaces $\ell:N\to \Cp$, we obtain a morphism of affine spaces 
\[
\mathbb{A}(N)\to \mathbb{A}(\Cp).
\]
Here the latter is simply the affine line over $\Cp$. We now consider the Berkovich map, sending an adic point to its unique rank-$1$ generization:
\[
\mathbb{A}(\Cp)^{\ad}\xrightarrow{q_X} \mathbb{A}(\Cp)^{\an},
\]
where $X=\mathbb A(\Cp)^{\ad}$, see Definition \ref{def:BerkovichMap}. On the level of Berkovich spaces, we have the natural tropicalization map
\[
\mathbb{A}(\Cp)^{\an}\to \mathbb{R}\cup\{\infty\}.
\]
By combining these maps, we obtain the tropical quasi-logarithm. 
\begin{definition}
Let $N$ be the $\Cp$-rational Dieudonn\'{e} module and let 
    $\ell:N\to \Cp$ be a linear map of $\Cp$-vector spaces. The tropical quasi-logarithm associated to $\ell$ is the map
    \[
   \trop\circ q_X\circ\mathbb A(\ell)^{\ad}\circ\qlog: \widetilde{\mathcal U}(F)\to \mathbb{R}\cup\{\infty\}.
    \]
\end{definition}

We now choose a special quasi-logarithm: the Hodge quasi-logarithm. We note that this depends on our lift of the formal group. The construction is as follows for a formal group $F$.
If we interpret the Dieudonn\'{e} module as the Lie algebra of the universal vector extension $\text{E}(F)$ of $F$, then the corresponding functional is induced by the natural surjective map of Lie algebras 
\[
\text{Lie}(\text{E}(F))\to \text{Lie}(F).
\]
Here $\text{Lie}(F)$ is a one-dimensional $\Cp$-vector space, so we indeed obtain a functional. 
There is an explicit formula for this Hodge quasi-logarithm. We can view a rank-$1$ point of $\widetilde{\mathcal U}(F)$ as a point over a complete non-archimedean extension $K$ of $\Cp$ with valuation $v_K$. Such a point corresponds to a sequence $(t_0,t_1,\ldots)$ in $\mathfrak m_K$ such that $[\pi]_F(t_i)=t_{i-1}$ for $i\geq1$.
\begin{lemma}[\cite{ScholzeWeinstein2013}, Lemma~3.2.5]
    The tropicalization of the Hodge quasi-logarithm is given by $v_K(\log_F(t_0))\in\RR\cup\{\infty\}$.
\end{lemma}
In Section \ref{sec:TropicalQuasiLogarithms1}, we study the valuation of this Hodge quasi-logarithm in terms of $B=v(y)$, where $y=\lim_{n\to\infty}t_n^{q^n}$ is the corresponding perfectoid coordinate. We use the compatible roots
\[
    y^{q^{-r}}=\lim_{n\to\infty}t_{n+r}^{q^n}\qquad(r\geq0).
\]
This coordinate is independent of the lift and behaves well with respect to endomorphisms on the special fiber. %

There is also a purely combinatorial object that captures the main properties of this function. Consider %
the piecewise-linear function $L:\RR_{>0}\to \RR$ given by 
    \[
    L(B)=\min_{j\in\mathbb Z}
    \left\{jh+q^{-j}B\right\}.
    \]
    This function gives a lower bound for the tropical Hodge quasi-logarithm. More precisely, for $B=v(y)$ we have
\[
    L(B)\leq v_K(\log_F(t_0)).
\]
Equality holds unless $B=cq^j$ for some $j\in\ZZ$ and the two terms of least valuation cancel, see Proposition~\ref{pro:MainQLOGProposition}. The piecewise-linear function can be found in Figure~\ref{fig:TropicalQLOGIntro}.
\begin{figure}[ht]
    \begin{center}
    \begin{tikzpicture}
\def\qq{3}
\def\hh{1}
\def\jmin{-2}
\def\jmax{2}
\pgfmathsetmacro{\cc}{\hh/(\qq-1)}
\pgfmathsetmacro{\xminval}{\cc*\qq^(\jmin)}
\pgfmathsetmacro{\xmaxval}{\cc*\qq^(\jmax)}
\begin{axis}[width=12cm,height=8cm,axis lines=left,xlabel={$B$},ylabel={$L(B)$},xmin=0,xmax=\xmaxval,legend pos=south east,grid=major]
\addplot[blue,very thick,mark=*,samples at={-2,-1,0,1,2},variable=\t] ({\cc*\qq^\t},{\hh*\t+\cc});
\addlegendentry{$L(B)$}
\addplot[gray,dashed,thick,domain=\xminval:\xmaxval,samples=250] {\hh*ln(x/\cc)/ln(\qq)+\cc};
\addlegendentry{$h\log_q(B/c)+c$}
\end{axis}
\end{tikzpicture}
\end{center}
\caption{\label{fig:TropicalQLOGIntro}The lower bound $L(B)$ and the shifted logarithm with base $q$. The two functions differ by a bounded additive term. }
\end{figure}
Here the horizontal axis can be seen as the valuation of the perfectoid coordinate arising from the Lubin-Tate lift. The vertical axis gives the generic valuation of the Hodge quasi-logarithm. We note that it is a very good piecewise-linear approximation to a usual logarithm in base $q$, where $q$ is the order of the residue field.  
\begin{remark}
    Note that this is not the same as fixing $A_{0}=v(t_{0})$ and considering all possible $v(\text{log}_{F}(t_{0}))$. Indeed, the piecewise linear function we obtain from this is 
    \[
L_{0}(A)
=
\min_{n\geq0}\{q^nA-nh\},
\]
which is linear (the identity function) for $A\geq{c}$. 
\end{remark}

We now explain how this relates to semistable models of modular curves. Consider one of the affinoids $Z_{x,m}\subset \mathcal{M}_{\infty}$ constructed in \cite{WS16}. Since its reduction has a unique generic point, we find a unique Shilov boundary point $\xi_{x,m}$, see Corollary~\ref{cor:WeinsteinShilovPoint}. That is, the spectral norm is multiplicative, and it gives a valuation of rank one. Now consider the projection morphism
\[
\pi_{0}:\mathcal{M}_{\infty}\to \mathcal{M}
\]
that sends a point in the infinite Lubin-Tate space to the level-zero space, where no level structure is recorded. The space $\mathcal{M}$ can also be identified with the deformation disk for the formal group. Note that we have a commutative period diagram 
\[
\begin{tikzcd}
\mathcal M_\infty
    \arrow[rr, "\Phi_\infty"]
    \arrow[dr, "\pi_0"']
&&
\mathbb P(N_C)
\\
& \mathcal M_0
    \arrow[ur, "\Phi_0"']
&
\end{tikzcd}
\]

We are now interested in finding the exact location of $\pi_{0}(\xi_{x,m})$. That is, we know that it is a Gauss point $\zeta_{a_{k},p^{-r}}$ centered around a CM point $a_{k}$ with respect to a deformation parameter, and we want to find $r$. The idea is as follows: we first compute the tropicalization of the period map on the perfectoid level.  For every $\xi_{x,m}$, this gives a rational number. For this, we need to know the exact initial forms of the quasi-logarithms at the Shilov points.  

Now we consider the period map on the deformation disk. The quasi-canonical lifts of the chosen Lubin-Tate module will be zeros of this period map for a given choice of quasi-logarithms. We can then locally use Weierstrass preparation to write 
\[
\psi=U(u)\cdot \prod_{j=1}^{d_k}(u-a_{k,j}),
\]
where $a_{k,1},\ldots,a_{k,d_k}$ are the parameters of the quasi-canonical lifts of the fixed conductor in the disk under consideration, and $U(u)$ is a unit. By determining the exact valuation differences of the quasi-canonical lifts (as a byproduct of determining the global CM tree in terms of quaternion algebra arithmetic), this gives an explicit piecewise linear function. We however do not know  the fixed constant valuation of $U(u)$. For this, we use a single test point in each case, although this could have been done in a myriad of ways. For instance, one can calculate this using Newton polygons. At any rate, this gives the tropicalization of the period map on level zero. 

We now compare the two tropicalizations of the period maps. We know its value at $\pi_{0}(\xi_{x,m})$ by the perfectoid calculation. On the other hand, we also know that its tropicalization is a strictly increasing piecewise linear function with fixed slopes and values near this point. There is then only one place where they overlap, which gives the desired location of the point. 

After this, the reconstruction of the metric structure is as in \cite{Hel24}. Namely, we have a fixed edge length on level zero. The edge lengths above are then obtained by dividing by the expansion factors. These are in turn determined by group theory in terms of the linking orders in \cite{WS16}. 

We explicitly determine the corresponding polarized metric graphs for $X_0(N)$ in Section~\ref{sec:GraphForX0N}. The group-theoretic calculations are given in \cite[\S4]{DHMgraphs}.

\begin{remark}
We have also found a second proof of the edge length formulas for $X_0(N)$ using the slope formula for the different due to Cohen, Temkin and Trushin \cite[Theorems~4.1.6 and~4.5.4]{CTT16}. This proof still uses the edge lengths of the CM tree computed in Section~\ref{sec:CMTree}.
\end{remark}

\subsection{Outline of the paper}

The article is organized as follows. 
We start in Section \ref{sec:Preliminaries} by establishing our notation and recalling several essential concepts, including Shilov points, deformations of formal groups, universal coverings, quasi-logarithms and semistable models of Lubin-Tate towers. In Section \ref{sec:CMTree}, we study the combinatorial structure of the CM tree, giving the exact metric structure and the different number of branches. This can be seen as a generalization of \cite{GZ85}. In Section \ref{sec:TropicalQuasiLogarithms1}, we then study tropicalizations of Hodge quasi-logarithms associated to formal Lubin-Tate modules. We tropicalize these both on the infinite level, where we have level structures up to any height, and on level zero, where we use our results on the CM tree. By comparing these two approaches, we find the final metric structure for the polarized metric graph associated to the stable model of any modular curve $X_{\Gamma}$. We do this in Section \ref{sec:GraphForX0N} for $X_{0}(N)$. Finally, in Section \ref{sec:x0-heights}, we use this material on $X_{0}(N)$ to determine the asymptotics of the stable Faltings height, the self-intersection of the Arakelov canonical divisor and asymptotic bounds for the essential minimum for $N$ coprime to $6$.  

\subsection{Notation}

We will use the following notation throughout this paper.
\begin{enumerate}
    \item We write $C=\mathbf{C}_p$ for the field of complex
    $p$-adic numbers, $\mathcal O_C$ for its valuation ring
    and $\mathfrak m_C$ for its maximal ideal.

    \item We normalize the $p$-adic valuation by $v(p)=1$
    and write $|x|=p^{-v(x)}$ for the corresponding
    absolute value.

    \item We write $k=\overline{\mathbf F}_p$ and $W=W(k)$
    for its ring of Witt vectors. We put $K_0=W[1/p]$.

    \item For a scheme $X$ of finite type over $C$, we write
    $X^{\ad}$ and $X^{\an}$ for its adic and Berkovich
    analytifications, respectively.

    \item We write $D$ for the quaternion division algebra
    over $\Qp$, $\OD$ for its maximal order and $\PP$ for
    the maximal two-sided ideal of $\OD$. We write $v_D$ for the
    unique valuation on $D$ extending $v_p$ and put
    \[
        \operatorname{ord}_D(d)=2v_D(d)=v_p(\Nrd(d)).
    \]
\end{enumerate}

\subsection{AI Statement}

The first new dual intersection graphs for $X_{0}(N)$ were obtained 
by hand in late 2025 during a visit of the second and third authors 
to the first author. The main idea at the time was to use Keating's 
results to determine the structure of the CM tree and then transport 
this structure to $X_{0}(N)$ to obtain asymptotic bounds for the 
self-intersection of the Arakelov canonical divisor. The combinatorial 
integral formula and the symmetry argument were also found by hand 
around this time. 

The authors subsequently spent much of the first part of 2026 working 
out the details of this approach and writing up the proofs for 
$X_{0}(N)$.
In particular, the main focus was on an argument using a generalization of the Atkin-Lehner involution as in \cite{McMurdy04}, where the dual intersection graph for a semistable model of $X_{0}(125)$ was obtained. During this time, AI was used for exploring and understanding material in the literature.

In Fall 2026, the authors had written up the main argument for the CM tree using ChatGPT. While sharpening the Atkin-Lehner argument using AI, the authors were eventually led to the idea of using quasi-logarithms and their tropicalizations. Understanding and simplifying this argument took much of the remainder of Fall 2026 and Winter 2026. In December 2026, the authors used AI to draft the arguments and calculations in Sections~6.2--6.8. AI was also used to assist with revisions of the manuscript. 

The current manuscript represents a work in progress, in the sense that we are streamlining the exposition and the main arguments.  
\section{Preliminaries}\label{sec:Preliminaries}

In this section, we recall all the preliminary notions we need to determine the metric graphs of semistable models of modular curves. We start by recalling certain notions surrounding Banach algebras and Shilov points. In particular, this gives a convenient lemma for finding rank-$1$ points in perfectoid spaces. We then move to deformations of formal groups, where we prove a slightly more general representability theorem. We then recall universal coverings, quasi-logarithms and period maps. %
Finally, we give an overview of the results from Weinstein we need. 

\subsection{Shilov points}\label{sec:ShilovPoints}

We start by recalling the notion of a Shilov boundary for an arbitrary uniform Banach $K$-algebra. For us, $K$ will always be $\Cp$. This will give us the rank-$1$ valuations in $\mathcal{M}_{\infty}$ that are of interest to us for constructing the metric structure on the Berkovich analytifications of  modular curves at various primes. %

\begin{definition}
\label{def:shilov:boundary}
Let $A$ be a Banach $C$-algebra. A
\emph{boundary} of $\mathcal M(A)$ is a
nonempty closed subset $B\subseteq\mathcal M(A)$
such that
\[
\|f\|_{\mathrm{sp}}
=
\max_{x\in B}|f(x)|
\qquad\text{for every }f\in A.
\]
A \emph{Shilov boundary} is
a boundary contained in every other boundary. In particular, if it exists, it is unique. 
Its points are called \emph{Shilov boundary points} or simply \emph{Shilov points}.
\end{definition}

If $A$ is topologically of finite type, then Shilov points automatically exist. 

\begin{theorem}
Let $A$ be a $C$-affinoid algebra that is topologically of finite type. Then
$\mathcal{M}(A)$ admits a unique Shilov
boundary $\Gamma(A)$. Moreover,
$\Gamma(A)$ is a nonempty finite set.
\end{theorem}

\begin{proof}
See \cite[Corollary~2.4.5]{Berkovich1990}.
\end{proof}

We will show that Shilov boundary points also exist in several cases when $A$ is perfectoid over $C$. 

\begin{theorem}\label{thm:shilov:singleton}
Suppose that \(A\) is a nonzero uniform Banach \(C\)-algebra and that
\begin{enumerate}
 \item[\textup{(i)}] \(\widetilde A\) is an integral domain;
 \item[\textup{(ii)}] \(\lVert f\rVert_{\mathrm{sp}}\in |C^\times|\) for every nonzero \(f\in A\).
\end{enumerate}
Then the spectral norm is multiplicative.  It defines a point
\(\xi\in\mathcal M(A)\), and \(\Gamma(A)=\{\xi\}\). In other words, $\xi$ is the unique Shilov boundary point of $\mathcal{M}(A)$. %
\end{theorem}

\begin{proof}
Let \(f,g\neq0\).  Choose \(a,b\in C^\times\) such that
\(|a|=\lVert f\rVert_{\mathrm{sp}}\) and \(|b|=\lVert g\rVert_{\mathrm{sp}}\).  Both \(F=f/a\) and
\(G=g/b\) have spectral norm one, so their reductions are nonzero.
By integrality,
\[
 \overline{FG}=\bar F\bar G\neq0.
\]
Therefore \(\lVert FG\rVert_{\mathrm{sp}}=1\), and
\begin{equation}\label{eq:shilov:multiplicative}
 \lVert fg\rVert_{\mathrm{sp}}=\lVert f\rVert_{\mathrm{sp}}\lVert g\rVert_{\mathrm{sp}}.
\end{equation}
This also shows that \(fg\neq0\).  Thus \(f\mapsto\lVert f\rVert_{\mathrm{sp}}\)
defines a bounded multiplicative seminorm \(\xi\). Since $|f(\xi)|=||f||_{\text{sp}}=\text{max}_{z\in\mathcal{M}(A)}|f(z)|$, we find that the induced point $\xi\in \mathcal{M}(A)$ is a closed boundary. %

We verify that every closed boundary contains \(\xi\).  Let \(B\)
be a closed boundary not containing $\xi$. Note that this is compact since $\mathcal{M}(A)$ is compact. For every $y\in B$, there exists an $f_{y}\in A$ such that $|f_{y}(y)|<||f_{y}||_{\text{sp}}$. Indeed, $y\neq \xi$, so there exists $f_{y}$ such that $|f_{y}(y)|\neq ||f_{y}||_{\text{sp}}$. Since we always have $|f_{y}(y)|\leq||f_{y}||_{\text{sp}}$, we conclude that $f_{y}$ is the desired element.   

After rescaling, we may assume \(\lVert f_y\rVert_{\mathrm{sp}}=1\).  The open subsets
\(\{z:|f_y(z)|<1\}\) cover the compact space \(B\).  Choose a finite
subcover corresponding to \(f_1,\ldots,f_s\). We now define $F=\prod_{i=1}^{s}f_{i}$.   At every point of \(B\),
at least one factor of $F$ has absolute value strictly less than one and every factor has absolute
value at most one.  Hence for every $z\in B$, we have 
\[
|F(z)|= \prod_{i=1}^s |f_i(z)|<1.
\]
The maximum on the compact set \(B\) is strictly less than one, whereas
\eqref{eq:shilov:multiplicative} gives \(\lVert \prod_i f_i\rVert_{\mathrm{sp}}=1\).  In other words, $B$ is not a boundary, a contradiction. 
\end{proof}

\begin{proposition}\label{prop:shilov:generic}
Let $A$ be as in Theorem~\ref{thm:shilov:singleton}. Then the reduction map
on rank-one points is
\[
 \operatorname{red}:\mathcal M(A)\longrightarrow\operatorname{Spec}\widetilde A,
 \qquad
 \operatorname{red}(z)=\{\bar f: f\in A^\circ,\ |f(z)|<1\}.
\]
Its fiber over the generic point \((0)\) consists precisely of \(\xi\).
In particular the reduction homomorphism
\[
 \widetilde A\longrightarrow\widetilde{\mathcal H(\xi)}
\]
is injective, and extends to an embedding of \(\operatorname{Frac}(\widetilde A)\).
Here \(\mathcal H(\xi)\) is the completed residue field of the
analytic point \(\xi\).
\end{proposition}

\begin{proof}
At \(\xi\), the inequality \(|f(\xi)|<1\) is equivalent to
\(\bar f=0\).  Thus \(\operatorname{red}(\xi)=(0)\).
Conversely, suppose \(\operatorname{red}(z)=(0)\).  For \(f\neq0\), choose
\(c\in C^\times\) with \(|c|=\lVert f\rVert_{\mathrm{sp}}\).  Since
\(\overline{f/c}\neq0\), one has \(|(f/c)(z)|=1\).  Thus
\(|f(z)|=\lVert f\rVert_{\mathrm{sp}}\) for every \(f\), which proves \(z=\xi\).
The claim about residue fields is the same zero-kernel assertion.
\end{proof}

\begin{definition}
    The graded reduction of $A$ is \[
 \operatorname{gr} A=\bigoplus_{r>0} A_{\leq r}/A_{<r},
\] where
\[
A_{\leq r}=\{f:\|f\|_{\mathrm{sp}}\leq r\},
\qquad
A_{<r}=\{f:\|f\|_{\mathrm{sp}}<r\}.
\]
If $A$ is as in Theorem~\ref{thm:shilov:singleton},
then $\operatorname{gr}A$ is an integral domain because
$\|\cdot\|_{\mathrm{sp}}$ is multiplicative. 

\end{definition}

\begin{definition}\label{def:BerkovichMap}
Let $X$ be an adic space over $C=\Cp$. For every
point $x\in X$, there is a unique maximal generization
$x^{\mathrm{max}}$ of $x$, which is a point of rank
one, see \cite[Proposition~2.29]{Scholze2012}.
We write $X^{\mathrm{Berk}}$ for the set of rank-$1$
points of $X$ and define the \emph{Berkovich map}
\[
    q_X\colon X\longrightarrow X^{\mathrm{Berk}},
    \qquad x\longmapsto x^{\mathrm{max}}.
\]
We endow $X^{\mathrm{Berk}}$ with the quotient topology
induced by $q_X$.

We can describe this map explicitly as follows.
Let $\operatorname{Spa}(R,R^+)$ be an affinoid
neighborhood of $x$ and let
\[
    v_x\colon R\longrightarrow
    \Gamma_x\cup\{\infty\}
\]
be an additive valuation representing $x$. For every
$f\in R$, we put
\[
    v_{x^{\mathrm{max}}}(f)
    =
    \sup\left\{
        \frac{m}{n}\in\QQ:
        m\in\ZZ,\ n\in\ZZ_{>0},\
        mv_x(p)\leq nv_x(f)
    \right\}.
\]
This gives the real-valued valuation corresponding
to the maximal generization of $x$, normalized so
that $v_{x^{\mathrm{max}}}(p)=1$. We write
\[
    |f(x^{\mathrm{max}})|
    =p^{-v_{x^{\mathrm{max}}}(f)}
\]
for the corresponding multiplicative seminorm.
\end{definition}

\begin{remark}
For $X=\operatorname{Spa}(R,R^+)$, we can identify
$X^{\mathrm{Berk}}$ with the Berkovich spectrum
$\mathcal M(R)$. In particular, the Berkovich map
takes the form
\[
    q_X\colon\operatorname{Spa}(R,R^+)
    \longrightarrow\mathcal M(R),
    \qquad
    x\longmapsto
    \left(f\mapsto p^{-v_{x^{\mathrm{max}}}(f)}\right).
\]
The map $q_X$ restricts to the identity on the
rank-$1$ points of $X$ under this identification.
\end{remark}

\subsubsection{A density argument}
\label{sec:shilov:tower}

We now show that the conditions of Theorem \ref{thm:shilov:singleton} are satisfied when we can approximate $A$ by reduced strict $C$-affinoid algebras. Here we recall that for an affinoid $C$-algebra that is topologically of finite type, the kernel of the
spectral seminorm is its nilradical $\sqrt{(0)}$ by 
\cite[Proposition~6.2.1/4]{BGR}. We thus find that a standard affinoid $C$-algebra is reduced if and only if the spectral seminorm is a norm.  %

\begin{definition}
Let $A$ be a Banach $C$-algebra. We say that
$A$ admits a \emph{dense filtered presentation
by reduced strict affinoid algebras} if there
exists a family $(A_i)_{i\in I}$ of
$C$-subalgebras of $A$ satisfying the following
conditions:
\begin{enumerate}
    \item Each $A_i$ is a reduced strict
    $C$-affinoid algebra that is topologically of finite type. 
    \item For every $i,j\in I$, there exists
    $k\in I$ such that
    \[
    A_i\subseteq A_k,
    \qquad
    A_j\subseteq A_k.
    \]
    \item The union of the $A_i$ is dense
    in $A$, i.e.,
    \[
    A=\overline{\bigcup_{i\in I}A_i}.
    \]
\end{enumerate}
Here, the closure is taken with respect
to the Banach topology of $A$.
\end{definition}

\begin{lemma}
\label{lem:shilov:dense}
Let $A$ be a nonzero uniform Banach $C$-algebra,
where $C$ is algebraically closed. Suppose that
$A$ contains a dense filtered union of reduced
strict $C$-affinoid algebras $A_n$, with bounded
inclusion maps, and that the induced maps
\[
\rho_n:\mathcal M(A)\longrightarrow\mathcal M(A_n)
\]
are surjective. Then
\[
\|f\|_{\mathrm{sp}}\in|C^\times|
\qquad(0\neq f\in A).
\]
Consequently, if $\widetilde A$ is integral,
then $A$ has a unique Shilov point.
\end{lemma}

\begin{proof}
Note that if $\rho_{n}(z)=w$, then $|f(z)|=|f(w)|$ for any $f\in A_{n}$, since the map of Berkovich spaces restricts seminorms. The surjectivity together with the spectral-radius formula then imply %
$\|f\|_{\mathrm{sp},A}=\|f\|_{\mathrm{sp},A_{n}}$ for every $f\in A_{n}$.  
Since $A_n$ is a reduced strict affinoid
algebra over the algebraically closed field
$C$, its nonzero spectral norms belong to
$|C^\times|$ by the maximum modulus
principle for strict affinoid algebras
\cite[Proposition~6.2.1/4]{BGR}.

Now let $0\neq f\in A$. By density, there
exists $g\in A_n$ for some $n$ such that
\[
\|f-g\|_{\mathrm{sp}}<\|f\|_{\mathrm{sp}}.
\]
The ultrametric inequality implies
\[
\|f\|_{\mathrm{sp}}
=\|g\|_{\mathrm{sp}}
\in|C^\times|.
\]
The final assertion follows from
Theorem~\ref{thm:shilov:singleton}.
\end{proof}

\begin{remark}
Suppose that $C$ is algebraically closed and
$A$ is a reduced strict $C$-affinoid algebra.
Then
\[
\|f\|_{\mathrm{sp}}\in |C^\times|
\qquad (0\neq f\in A).
\]
Indeed, by the maximum modulus principle
for strict affinoid algebras, the spectral
norm of $f$ is attained at a rigid point
$x\in\mathcal M(A)$. Since the residue
field of $x$ is a finite extension of $C$,
it equals $C$. Consequently,
\[
\|f\|_{\mathrm{sp}}=|f(x)|\in|C^\times|.
\]
See \cite[Proposition~6.2.1/4]{BGR}.
\end{remark}

\subsection{Deformations of formal groups}

We now define deformations of formal groups, as in \cite[Definition~6.1.1]{ScholzeWeinstein2013} and \cite[\S~2.9]{BoyarchenkoWeinstein2016}. See \cite{RapoportZink1996} for the original definition. 
\begin{definition}\label{def:DeformationCategories}
Throughout this paper, we will use the following notation: 
\begin{enumerate}
    \item We write $\mathrm{Nilp}_W$ for the category
    of $W$-algebras in which $p$ is nilpotent. For $R\in\mathrm{Nilp}_W$, we put $\bar R=R/pR$.

    \item We write $\mathrm{Alg}_W$ for the category
    of complete separated adic $W$-algebras whose
    structure morphisms are continuous. The morphisms
    in this category are continuous $W$-algebra
    homomorphisms.

    \item We write $\mathcal C$ for the category of
    complete Noetherian local $W$-algebras with residue
    field $k$, equipped with their maximal-ideal-adic
    topology. The morphisms in this category are local
    $W$-algebra homomorphisms inducing the identity on
    the residue field.
\end{enumerate}

For $R\in\mathrm{Alg}_W$, we denote the ideal of
topologically nilpotent elements of $R$ by
$\operatorname{Nil}(R)$. If $J$ is an ideal of definition
of $R$, then
\[
    \operatorname{Nil}(R)=\sqrt J.
\]
We put
\[
    R_{\mathrm{red}}=R/\operatorname{Nil}(R).
\]
Since $p$ is topologically nilpotent in $R$, the
quotient $R_{\mathrm{red}}$ is naturally a $k$-algebra. We regard $\mathrm{Nilp}_W$ as a full subcategory
of $\mathrm{Alg}_W$ by equipping its objects with the
discrete topology. %
\end{definition}

\begin{definition}\label{def:DeformationFormalGroup}
Let $k=\overline{\mathbf F}_p$ and let $W=W(k)$ be its ring
of Witt vectors. We fix a one-dimensional commutative formal
group $G_0$ of height two over $k$. For $R\in\mathrm{Nilp}_W$, we write $(G_0)_{\bar R}$ for the base change of $G_0$ along
$k=W/pW\to\bar R$.

A deformation of $G_0$ over $R$ consists of a
one-dimensional commutative $p$-divisible formal group $G$
of height two over $R$ together with a quasi-isogeny of height zero
\[
    \rho\colon (G_0)_{\bar R}\dashrightarrow G_{\bar R}.
\]

An isomorphism between two deformations $(G,\rho)$ and
$(G',\rho')$ is an isomorphism $f\colon G\xrightarrow{\sim}G'$
over $R$ such that
\[
    f_{\bar R}\circ\rho=\rho'.
\]
 We denote the set of isomorphism
classes by $\operatorname{Def}^{\mathrm{RZ}}_{G_0}(R)$.
For a homomorphism $R\to R'$ in $\mathrm{Nilp}_W$, we send
$[G,\rho]$ to $[G_{R'},\rho_{\bar R'}]$, where $\rho_{\bar{R'}}$ is the morphism obtained by base change over $R\to R'$. %
We extend this deformation functor to $R\in\text{Alg}_{W}$ with ideal of definition $I$ by setting \[
\operatorname{Def}^{\mathrm{RZ}}_{G_0}(R)
    =\varprojlim_n\operatorname{Def}^{\mathrm{RZ}}_{G_0}(R/I^n).
\]
See \cite[Section 2.2]{ScholzeWeinstein2013}.
\end{definition}

\begin{theorem}\label{thm:RepresentabilityTheorem}
Let $B=W[[u]]$ with its $(p,u)$-adic topology. The formal
scheme $\Spf(B)$ represents $\operatorname{Def}^{\mathrm{RZ}}_{G_0}$
on $\mathrm{Alg}_W$, so that we have %
 a natural bijection
\[
    \operatorname{Def}^{\mathrm{RZ}}_{G_0}(A)
    \simeq\operatorname{Hom}^{\mathrm{cont}}_W(B,A).
\]
\end{theorem}

\begin{proof}
By \cite[Theorem~2.5]{AnschutzLT}, we may identify $G_0$
with the base change to $k$ of the Honda formal group of
height two over $\mathbf F_p$. The result now follows by applying  %
\cite[Theorem~2.9 and Proposition~3.18]{AnschutzLT}.  %
\end{proof}

\begin{definition}[Parametrizations]\label{def:ParametrizationDeformationFunctor}
We call an isomorphism of functors on $\mathrm{Nilp}_W$
\[
    \theta\colon\operatorname{Def}^{\mathrm{RZ}}_{G_0}
    \xrightarrow{\sim}\Spf(B)
\]
a \emph{parametrization}. We use the same notation for its
extension to $\mathrm{Alg}_W$. %
For $x\in\operatorname{Def}^{\mathrm{RZ}}_{G_0}(A)$ we write
$u_\theta(x)=\theta(A)(x)(u)$, or simply $u(x)$ when $\theta$
is clear. We write $(G^{\text{univ}},\alpha^{\text{univ}})$ for the universal deformation. %
\end{definition}

\begin{remark}
    We now recall how this deformation functor is related to elliptic curves. Consider the Deligne-Mumford stack $\mathcal{X}=\mathcal{M}_{1,1}$ of elliptic curves over $\Spec(\ZZ)$. Let $x$ be the geometric point corresponding to a supersingular elliptic curve $\overline{E}/k$, and let $\text{Def}_{\overline{E}}=\Spf(\widehat{\mathcal{O}}_{\mathcal{X},x})$ be the corresponding induced local deformation functor. We view this as a functor %
    on $\text{Nilp}_{W}$. Note that by taking the completion at the identity of a deformation, we obtain a natural transformation
\[
\text{Def}_{\overline{E}}\to 
\operatorname{Def}^{\mathrm{RZ}}_{\hat{E}}
\]
This is in fact an isomorphism, as follows 
  from the Serre-Tate theorem and Grothendieck's lifting theorems for formal schemes. 
\end{remark}

\begin{remark}
    If $j(\overline{E})\neq 0,1728$, then the local deformation functor $\text{Def}_{\overline{E}}$ is representable by $W(k)[[j-j_{0}]]$ for any lift $j_{0}$ of $j(\overline{E})$ to $W(k)$. Explicitly, consider the parameter space \[
U=\operatorname{Spec}\left(
\mathbf Z\left[j,\frac1{j(j-1728)}\right]
\right).
\]
We can define the elliptic curve $\mathcal{E}/U$
by
\[
\mathcal E_j\colon
y^2+xy=x^3-\frac{36}{j-1728}x
-\frac1{j-1728}.
\]
The $j$-invariant of this elliptic curve is exactly $j$. 
We pull the curve back along the map $\Spec(B)\to U$ given by
$j\mapsto j_0+u$ and choose an identification of the special fiber
with $\overline E$. This gives the universal family. Indeed,
$j-j_0$ pulls back to $u$, so its class in the relative cotangent
space of the universal deformation ring is nonzero. But the universal deformation ring is a power series ring in one variable over $W$, so   %
$j-j_0$ is a parameter.

Suppose that $p>3$. At $j(\overline E)=0$ and $1728$, we can
choose a parameter $t$ on the universal deformation space such that
$j=t^3$ and $j-1728=t^2$, respectively. For these parameters,
see the proof of \cite[Lemma~3.19]{Hel24}.

When $p=3$, we can use the Legendre family
\[
E_\lambda:\quad y^2=x(x-1)(x-\lambda).
\]
Here the unique supersingular elliptic curve is given by $\lambda=-1$, and the corresponding local deformation parameter is $u=\lambda+1$. 

For $p=2$, we can use the Hesse pencil, given in local coordinates by 
\[
E_\lambda:\quad X^3+Y^3+Z^3-3\lambda XYZ=0.
\]
Here the local deformation parameter is $u=\lambda$ for the unique supersingular elliptic curve in characteristic two. 
    
\end{remark}

\subsection{Infinite Lubin--Tate spaces and universal coverings}\label{sec:InfiniteLubinTateSpaces}

We now define the corresponding infinite Lubin--Tate
spaces $\mathcal M_\infty$. We start by recalling the notion of a Drinfeld level structure. %
\begin{definition}
Let $R\in\mathrm{Nilp}_W$ and let $(G,\rho)$ be an
RZ-deformation of $G_0$ over $R$. For every $m\geq1$,
we put
\[
    \Lambda_m=(p^{-m}\Zp/\Zp)^2.
\]
A \emph{Drinfeld level $p^m$ structure} on $G$ is a
$\Zp$-module homomorphism
\[
    \phi_m\colon\Lambda_m\longrightarrow G[p^m](R)
\]
such that
\[
    G[p]=\sum_{a\in\Lambda_1}[\phi_m(a)]
\]
as effective Cartier divisors on $G$. Here we view
$\Lambda_1$ as a subgroup of $\Lambda_m$, and
$[\phi_m(a)]$ denotes the divisor associated to the
section $\phi_m(a)$.

In terms of a coordinate $T$ on $G$, this condition
means that
\[
    \prod_{a\in\Lambda_1}
    (T-T(\phi_m(a)))\mid [p]_G(T)
\]
in $R[[T]]$, see \cite[\S~2.2]{WS16}.
\end{definition}

\begin{definition}\label{def:InfiniteLubinTateSpace}
For every $m\geq 0$, let $\mathcal M_m^{(0)}$ be
the deformation functor of $G_0$ with Drinfeld level
$p^m$ structure. We define the infinite-level
Lubin--Tate space by
\[
    \mathcal M_\infty
    =\mathcal M_\infty^{(0)}
    =\varprojlim_m\mathcal M_m^{(0)}.
\]
An element $x\in \mathcal{M}_{\infty}(R)$ is an isomorphism class $[G_{x},\rho_{x},(\phi_{m}(x))]$, where $(G_{x},\rho_{x})$ is a deformation of $G_{0}$ over $R$, and
\[
    \phi_m(x)\colon\Lambda_m\longrightarrow G[p^m](R),
    \qquad
    \Lambda_m=(p^{-m}\Zp/\Zp)^2,
\]
is a Drinfeld level $p^m$ structure satisfying
\[
    \left.\phi_{m+1}(x)\right|_{\Lambda_m}=\phi_m(x)
\]
for every $m\geq1$. For $R\in\mathrm{Alg}_W$ with ideal of definition $I$,
we put
\[
    \mathcal M_\infty(R)
    =\varprojlim_n\mathcal M_\infty(R/I^n).
\]
\end{definition}
\begin{remark}
    If we write $\mathcal M_m^{(0)}=\Spf(A_m)$, then
\[
    \mathcal M_\infty=\Spf(A_\infty),
    \qquad
    A_\infty=\widehat{\varinjlim_m A_m},
\]
where we take the completion with respect to the
ideal generated by the maximal ideal of $A_0=W[[u]]$,
see \cite[Definition~2.7.1 and Remark~2.7.2]{WS16}.
\end{remark}

\begin{remark}
Let $x\in\mathcal M_\infty(\OCp)$. On the generic fiber, each
$\phi_m(x)$ identifies $(\Zp/p^m\Zp)^2$ with $G_x[p^m](C)$
via $a\mapsto\phi_m(x)(p^{-m}a)$. We can therefore represent the compatible system $(\phi_{m}(x))_{m\geq{1}}$ as an isomorphism 
\[
    \phi\colon\Zp^2\xrightarrow{\sim}T_p(G_x),
\]
where $T_{p}(G_{x})$ is the $p$-adic Tate module of $G_x$. 
This isomorphism induces an isomorphism of rational Tate modules %
\[
    \phi_{\Qp}\colon\Qp^2
    \xrightarrow{\sim}V_p(G_x),
\]
as in \cite[Definition~4.1.1]{WS16}. See also
\cite[Definition~6.3.3 and Theorem~6.3.4]
{ScholzeWeinstein2013}.
\end{remark}

We now recall the definition of the universal covering
of a formal group. We will use this construction to
describe $\mathcal M_\infty$ inside the product of
two copies of a single universal covering.

\begin{definition}\label{def:UniversalCovering}
Let $R\in\mathrm{Alg}_W$ and let $G$ be a
$p$-divisible formal group over $R$. We define the
\emph{universal covering} of $G$ to be the functor
\[
    \widetilde G\colon
    \mathrm{Alg}_R\longrightarrow
    \mathrm{Vect}_{\Qp}
\]
given by
\[
    \widetilde G(S)
    =\varprojlim_{[p]_G}G(S).
\]
In other words, an element of $\widetilde G(S)$ is
a sequence $(Y^{(m)})_{m\geq0}$ of elements of $G(S)$
satisfying
\[
    [p]_G(Y^{(m+1)})=Y^{(m)}
\]
for every $m\geq0$. We denote the projection onto
the $m$-th coordinate by
\[
    \operatorname{pr}_m\colon\widetilde G\to G.
\]
See \cite[\S~2.4]{WS16} and
\cite[\S~3.1]{ScholzeWeinstein2013}.
\end{definition}

\begin{remark}\label{rem:UniversalCoveringComparison}
Let $R\in\mathrm{Nilp}_W$ and consider two
RZ-deformations $(G_1,\rho_1)$ and $(G_2,\rho_2)$
of $G_0$ over $R$. We write $\bar R=R/pR$.
The two framings give a quasi-isogeny
\[
    \rho_2\circ\rho_1^{-1}\colon
    (G_1)_{\bar R}\dashrightarrow(G_2)_{\bar R}.
\]
By \cite[Proposition~3.1.3(i)--(ii)]
{ScholzeWeinstein2013}, this quasi-isogeny induces %
an isomorphism of universal coverings
\[
\widetilde{\rho}_{2}\circ\widetilde{\rho}^{-1}_{1}:\widetilde{G}_{1}\to \widetilde{G}_{2}.
\]
For every test algebra $R$, we thus obtain an isomorphism
\[
\widetilde{G}_{1}(R)\to \widetilde{G}_{2}(R).
\]
We similarly obtain isomorphisms over complete adic algebras by taking inverse limits. %
\end{remark}

\begin{definition}\label{def:UniversalCoveringMaps1}
Let $R\in\mathrm{Alg}_W$ and fix an RZ-deformation
$(G,\rho)$ of $G_0$ over $R$. We denote its universal
covering by $\widetilde G$ and put
\[
    \mathcal M_{\infty,R}
    =\mathcal M_\infty\times_{\Spf(W)}\Spf(R).
\]

Let $S\in\mathrm{Nilp}_W$ be equipped with a continuous
$W$-algebra homomorphism $R\to S$. We denote the
base change of $(G,\rho)$ to $S$ by $(G_S,\rho_S)$.
Consider a point
\[
    x=[H,\tau,(\phi_m(x))_{m\geq1}]
    \in\mathcal M_{\infty,R}(S).
\]
For the standard basis vectors $e_1,e_2$ of $\Zp^2$,
we put
\[
    Y_i^{(m)}(x)=\phi_m(x)(p^{-m}e_i),
    \qquad Y_i^{(0)}(x)=0.
\]
Since the Drinfeld level structures are compatible,
we have
\[
    [p]_H(Y_i^{(m+1)}(x))=Y_i^{(m)}(x).
\]
We thus obtain two elements
\[
    Y_i(x)=(Y_i^{(m)}(x))_{m\geq0}
    \in\widetilde H(S).
\]

By Remark~\ref{rem:UniversalCoveringComparison},
the quasi-isogeny
\[
    \rho_S\circ\tau^{-1}\colon
    H_{S/pS}\dashrightarrow G_{S/pS}
\]
induces an isomorphism
\[
    c_x\colon\widetilde H
    \xrightarrow{\sim}\widetilde G.
\]
We define
\[
    X_i(x)=c_x(Y_i(x)),\qquad i=1,2,
\]
where $Y_i(x)\in \widetilde{H}(S)$ and consequently $X_{i}(x)\in \widetilde{G}(S)$. Since this construction is functorial in $S$, we
obtain two morphisms of formal schemes over $\Spf(R)$
\[
    X_i\colon\mathcal M_{\infty,R}
    \longrightarrow\widetilde G
\]
and hence a morphism
\[
    (X_1,X_2)\colon\mathcal M_{\infty,R}
    \longrightarrow
    \widetilde G\times_{\Spf(R)}\widetilde G.
\]
\end{definition}

We now recall how the determinant pairing on $\widetilde G\times_{\Spf(R)}\widetilde G$ describes
the image of this morphism.

\begin{definition}\label{def:LubinTateDeterminant}
Let $(G,\rho)$ be a deformation of $G_0$
over $W$. We consider the second exterior powers
$\bigwedge^2 G_0$ and $\bigwedge^2 G$, which are
one-dimensional formal groups of height one. For every $m\geq1$, we have a universal alternating
bilinear morphism of finite flat group schemes
\[
    \delta_m\colon
    G[p^m]\times G[p^m]
    \longrightarrow (\bigwedge^2 G)[p^m],
\]
see \cite[Theorem~2.5.1]{WS16}.
As in \cite[\S~2.6]{WS16}, these pairings induce an
alternating $\Qp$-bilinear morphism of universal
coverings
\[
    \delta\colon
    \widetilde G\times\widetilde G
    \longrightarrow\widetilde{\bigwedge^2 G},
\]
which we call the \emph{determinant pairing}.
\end{definition}

\begin{remark}
Suppose that $G_0$ is the formal group of a %
supersingular elliptic curve $\overline E$ over $k$. Let $E$ be a lift of $\overline{E}$ over $W$. %
We then have the Weil pairings 
\[
    e_{p^m}\colon
    E[p^m]\times E[p^m]\longrightarrow\mu_{p^m}.
\]
Since these pairings are alternating and perfect,
they induce isomorphisms
\[
    \bigwedge^2(E[p^m])\xrightarrow{\sim}\mu_{p^m}.
\]
We can therefore identify
$(\bigwedge^2 G)[p^\infty]$ with $\mu_{p^\infty}$
and $\bigwedge^2 G$ with the formal multiplicative
group $\widehat{\mathbf G}_m$.
Under these identifications, the determinant pairing
\[
    \delta\colon
    \widetilde G\times\widetilde G
    \longrightarrow\widetilde{\widehat{\mathbf G}_m}
\]
is the pairing on universal coverings induced by
the Weil pairings.
\end{remark}

We write $\mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}$
for the height-zero component of the infinite-level
Lubin--Tate space associated to $\bigwedge^2 G_0$.
By \cite[Proposition~2.5.2]{WS16}, the determinant
of a Drinfeld basis of level $p^m$ is a Drinfeld
basis of level $p^m$ for the second exterior power.
Since the determinant morphism preserves the height
of the framing quasi-isogeny, we obtain a morphism
\[
    \det\colon\mathcal M_\infty^{(0)}
    \longrightarrow
    \mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}.
\]
We also have a morphism
\[
    X_{\bigwedge^2 G}\colon
    \mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}
    \longrightarrow\widetilde{\bigwedge^2 G}
\]
by the height-one version of
Definition~\ref{def:UniversalCoveringMaps1}. From this, we now obtain the following version of the infinite Lubin-Tate space.  

\begin{theorem}\label{thm:WeinsteinDeterminant}
The following diagram of formal schemes is Cartesian.
\[
\begin{CD}
    \mathcal M_\infty^{(0)}
    @>{\det}>>
    \mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}
    \\
    @V{(X_1,X_2)}VV
    @VV{X_{\bigwedge^2 G}}V
    \\
    \widetilde G\times\widetilde G
    @>{\delta}>>
    \widetilde{\bigwedge^2 G}.
\end{CD}
\]
In particular, we have an isomorphism of formal schemes
\[
    \mathcal M_\infty^{(0)}
    \xrightarrow{\sim}
    (\widetilde G\times\widetilde G)
    \times_{\widetilde{\bigwedge^2 G}}
    \mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}.
\]
\end{theorem}

\begin{proof}
See \cite[Theorem~2.7.3]{WS16}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:WeinsteinDeterminant} shows that
we can describe deformations of height zero together
with level structures entirely in terms of the universal
covering $\widetilde G$ of a single deformation $G$ of $G_{0}$. Indeed, let $x\in\mathcal M_\infty^{(0)}(\OCp)$ and write $c_{x}:\widetilde{G}_{x}\to \widetilde{G}$ for the induced isomorphism of universal coverings. We then obtain the embedded Tate module 
\[
    \Lambda_x=c_x(T_p(G_x))
    \subseteq\widetilde G(\OCp).
\]
The two elements $X_1(x)$ and $X_2(x)$ form a
$\Zp$-basis of $\Lambda_x$. As $x$ varies, the
universal covering $\widetilde G$ remains fixed,
whereas the embedded Tate module $\Lambda_x$ varies
with the underlying deformation.

Since $\bigwedge^2 G_0$ has height one, its
height-zero deformation space without level structure
is isomorphic to $\Spf(W)$. The points of
$\mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}(\OCp)$
therefore correspond to generators of the Tate
module $T_p(\bigwedge^2 G)$. After fixing a generator $t\in T_p(\bigwedge^2 G)$,
Theorem~\ref{thm:WeinsteinDeterminant} gives
\[
    \mathcal M_\infty^{(0)}(\OCp)
    \simeq
    \left\{
    (X_1,X_2)\in\widetilde G(\OCp)^2:
    \delta(X_1,X_2)\in\Zp^\times t
    \right\}.
\]
For a fixed RZ-deformation $(G,\rho)$ of $G_0$,
we will use $X_1$ and $X_2$ as coordinates on
$\mathcal M_\infty^{(0)}$ throughout the rest
of the paper.
\end{remark}

\begin{definition}\label{def:ConnectedInfiniteLubinTateSpace}
Let $(G,\rho)$ be a deformation of $G_0$ over $W$
and let 
\[
    t\in T_p(\bigwedge^2 G)
\]
be a generator. We define $\mathcal M_\infty^\circ$ to be the fiber
of the determinant morphism
\[
    \det\colon\mathcal M_\infty^{(0)}
    \longrightarrow
    \mathcal M_{\bigwedge^2 G_0,\infty}^{(0)}
\]
over the $\OCp$-valued point corresponding to $t$.
By Theorem~\ref{thm:WeinsteinDeterminant}, we can
identify $\mathcal M_\infty^\circ$ with the fiber
of the determinant pairing
\[
    \delta\colon
    \widetilde G_{\OCp}\times_{\Spf(\OCp)}
    \widetilde G_{\OCp}
    \longrightarrow
    \widetilde{\bigwedge^2 G}_{\OCp}
\]
over $t$, see \cite[\S~2.9]{WS16}. We denote its adic generic fiber over $C$ by
$\mathcal M_{\infty,\eta}^\circ$. This is a perfectoid
space and is the geometrically connected component
of $\mathcal M_{\infty,\eta,C}^{(0)}$ corresponding
to the choice of determinant $t$.
\end{definition}

\subsection{Quasi-logarithms and period maps}\label{sec:QuasiLogarithms}

In this section, we discuss quasi-logarithms and period maps. The quasi-logarithms are defined on the universal covering of a deformation. The fiber-product description in Theorem~\ref{thm:WeinsteinDeterminant} gives rise to two quasi-logarithms, and their image cuts out the Hodge line in the Dieudonn\'{e} module. This gives the period map on the infinite level. On the other hand, one can also use Grothendieck-Messing theory to define the period map on level zero. These two maps are compatible, in the sense that they give rise to a commutative diagram. This is the main content of this section.       %
\begin{definition}\label{def:AffineVectorScheme}
Let $V$ be a finite-dimensional vector space over $C$.
We consider the functor from the category of
$C$-algebras to the category of sets given by
\[
    R\longmapsto V\otimes_C R.
\]
This functor is represented by the symmetric algebra
$\operatorname{Sym}_C(V^\vee)$, where
$V^\vee=\operatorname{Hom}_C(V,C)$. We denote the
corresponding affine vector scheme by
\[
    \mathbb A(V)
    :=\operatorname{Spec}(\operatorname{Sym}_C(V^\vee))
\]
and its associated adic space over $C$ by
$\mathbb A(V)^{\ad}$. Every $C$-linear map
$\ell\colon V\to V'$ induces a morphism
\[
    \mathbb A(\ell)\colon\mathbb A(V)
    \longrightarrow\mathbb A(V')
\]
given on $R$-valued points by $\ell\otimes_C 1_R$.
We denote the corresponding morphism of adic spaces
by $\mathbb A(\ell)^{\ad}$.
\end{definition}

\begin{definition}\label{def:DieudonneIdentification}
    Let $M(G_0)$ be the covariant Dieudonn\'e module
of $G_0$ and put
\[
    N_C=M(G_0)\otimes_W C.
\]
This is a two-dimensional vector space over $C$. 
Let $(G,\rho)$ be a deformation of $G_{0}$. Consider the universal vector extension
\[
    0\longrightarrow V(G)
    \longrightarrow E(G)
    \xrightarrow{q_G}G
    \longrightarrow 0.
\] 
By the crystalline description of $N$, the quasi-isogeny $\rho$ induces an isomorphism
\[
    \rho_*\colon N_C\xrightarrow{\sim}
    \operatorname{Lie}(E(G))\otimes_W C,
\]
see \cite[\S~3.2]{ScholzeWeinstein2013}. We have a map $\text{Lie}(E(G))\otimes_{W}C\to \text{Lie}(G)\otimes_{W}C$. This induces a map 
\[
N_{C}\to \text{Lie}(G)\otimes_{W}C
\]
that we call the Hodge quotient associated to the deformation $(G,\rho)$. 
\end{definition}
\begin{remark}
    From the crystalline theory, it follows that the Dieudonn\'{e} module remains invariant over all deformations, but the Hodge quotient changes, as in the complex case. This is the idea behind the upcoming period map. We will also give a different definition of this period map that uses the universal covering $\widetilde{G}$ and quasi-logarithms. Both approaches will be useful for computing with period maps.  
\end{remark}

We now recall the construction of the quasi-logarithm
map from \cite[Definition~3.2.3]{ScholzeWeinstein2013}
and \cite[\S~2.7]{BoyarchenkoWeinstein2016}.
\begin{definition}
\label{def:QuasiLogarithm}
Let $(G,\rho)$ be a deformation of $G_{0}$. We will identify $\text{Lie}(E(G))_{C}=\text{Lie}(E(G))\otimes_{W}C$ with $N_{C}$ through the framing $\rho$, as in Definition \ref{def:DieudonneIdentification}.  
Let $A$ be a $p$-adically complete and separated
$\mathcal O_C$-algebra and let
\[
    Y=(Y^{(0)},Y^{(1)},\ldots)\in\widetilde G(A).
\]
For every $m\geq0$, choose a lift
$Z^{(m)}\in E(G)(A)$ of $Y^{(m)}$ under $q_G$.
We put
\[
    s_G(Y)=\lim_{m\to\infty}
    [p^m]_{E(G)}(Z^{(m)}).
\]
The limit exists and is independent of the chosen
lifts, since
\[
    [p]_{E(G)}(Z^{(m+1)})-Z^{(m)}
    \in V(G)(A).
\]

We define the \emph{quasi-logarithm map} by
\[
    \operatorname{qlog}(Y)
    =
    \log_{E(G)}(s_G(Y))
    \in N_C\otimes_C A[1/p].
\]
On the adic generic fiber, this gives a 
$\Qp$-linear morphism
\[
    \operatorname{qlog}\colon
    \widetilde G_{\eta,C}
    \longrightarrow\mathbb A(N_C)^{\ad}.
\]
\end{definition}

\begin{definition}
\label{def:ScalarQuasiLogarithm}
Let $\ell\colon N_C\to C$ be a $C$-linear map.
By functoriality of the affine vector space construction in Definition \ref{def:AffineVectorScheme},
we obtain a morphism
\[
    \mathbb A(\ell)^{\ad}\colon
    \mathbb A(N_C)^{\ad}
    \longrightarrow\mathbb A(C)^{\ad}
    \simeq\mathbb A_C^{1,\ad},
\]
where the last identification is induced by the
basis element $1\in C$.

We call the composite
\[
    \lambda_\ell\colon
    \widetilde G_{\eta,C}
    \xrightarrow{\operatorname{qlog}}
    \mathbb A(N_C)^{\ad}
    \xrightarrow{\mathbb A(\ell)^{\ad}}
    \mathbb A_C^{1,\ad}
\]
the \emph{scalar quasi-logarithm} associated to
$\ell$, or simply a \emph{quasi-logarithm}.

For a complete affinoid $(C,\mathcal O_C)$-algebra
$(R,R^+)$ and an element
$Y\in\widetilde G_{\eta,C}(R,R^+)$, we thus have
\[
    \lambda_\ell(Y)
    =\ell(\operatorname{qlog}(Y))
    \in R.
\]
\end{definition}

For every deformation of $G_0$, we obtain a
distinguished quasi-logarithm from its Hodge
filtration. We first describe this construction
for our fixed deformation $(G,\rho)$.

\begin{definition}
\label{def:HodgeQuasiLogarithm}
Let $(G,\rho)$ be the fixed reference deformation of $G_{0}$, 
and let $(H,\rho_H)$ be any other deformation of $G_0$ over
$\OCp$. We consider the Hodge quotient
\[
    \theta_H\colon
    N_C\xrightarrow{(\rho_H)_*}
    \operatorname{Lie}(E(H))_C
    \xrightarrow{dq_H}
    \operatorname{Lie}(H)_C.
\]
We choose a coordinate $T$ on $H$, which gives
an isomorphism
\[
    dT\colon\operatorname{Lie}(H)_C
    \xrightarrow{\sim}C.
\]
We define the \emph{Hodge quasi-logarithm}
associated to $(H,\rho_H)$ and $T$ to be the
scalar quasi-logarithm associated to the linear form
\[
    \ell_H=dT\circ\theta_H.
\]
We denote this quasi-logarithm by
\[
    \lambda_H\colon
    \widetilde G_{\eta,C}
    \longrightarrow\mathbb A(C)^{\ad},
\]
where $(G,\rho)$ is our fixed reference deformation.
\end{definition}

\begin{lemma}\label{lem:HodgeQuasiLogarithm1}
Let
\[
    \operatorname{pr}_0\colon
    \widetilde G_{\eta,C}\longrightarrow G_{\eta,C}
\]
be the projection onto the zeroth coordinate.
The Hodge quasi-logarithm is given by
\[
    \lambda_G(Y)
    =\log_G\bigl(T(\operatorname{pr}_0(Y))\bigr),
\]
where $\log_G$ is the formal logarithm of $G$
in the coordinate $T$, normalized by
$\log_G'(0)=1$.
In particular, for
$Y=(Y^{(0)},Y^{(1)},\ldots)\in\widetilde G(\mathcal O_C)$,
we have
\[
    \lambda_G(Y)=\log_G(T(Y^{(0)})).
\]
\end{lemma}

\begin{proof}
By \cite[Lemma~3.2.5]{ScholzeWeinstein2013},
the following diagram commutes.
\[
\begin{CD}
    \widetilde G_{\eta,C}
    @>{\operatorname{qlog}}>>
    \mathbb A(N_C)^{\ad}
    \\
    @V{\operatorname{pr}_0}VV
    @VV{\mathbb A(\theta_G)^{\ad}}V
    \\
    G_{\eta,C}
    @>{\log_G}>>
    \mathbb A(\operatorname{Lie}(G)_C)^{\ad}.
\end{CD}
\]
We obtain the desired identity after identifying
$\operatorname{Lie}(G)_C$ with $C$ through $dT$.
\end{proof}

We now use the quasi-logarithm map to give two
descriptions of the Gross--Hopkins period map.
The first uses the Hodge filtration of the
deformation, whereas the second uses the
coordinates $X_1$ and $X_2$ on the infinite-level
Lubin--Tate space.

\begin{definition}
\label{def:GrossHopkinsPeriodMap}
We write $\mathbb P(N_C)$ for the projective space
parametrizing one-dimensional subspaces of $N_C$. Let $G^{\mathrm{univ}}$ be the universal deformation
over $\mathcal M_0^{(0)}$. By Grothendieck--Messing
theory, we obtain the Hodge quotient 
\[
    \theta_{\mathrm{univ}}\colon
    N_C\otimes_C
    \mathcal O_{\mathcal M_{0,\eta,C}^{(0)}}
    \longrightarrow
    \operatorname{Lie}(G^{\mathrm{univ}})_{\eta,C},
\]
see \cite[\S~6.1]{ScholzeWeinstein2013}.
The kernel of this quotient is a line subbundle
of the trivial vector bundle with fiber $N_C$.

We define the \emph{Gross--Hopkins period map}
at level zero to be the associated morphism
\[
    \Phi_0\colon
    \mathcal M_{0,\eta,C}^{(0)}
    \longrightarrow\mathbb P(N_C)^{\ad}.
\]
If $x$ corresponds to a
deformation $(G_x,\rho_x)$ over $\mathcal O_C$,
then
\[
    \Phi_0(x)=\ker(\theta_{G_x}),
\]
where $\theta_{G_x}\colon N_C\to
\operatorname{Lie}(G_x)_C$ is the Hodge quotient
associated to $(G_x,\rho_x)$.
\end{definition}

\begin{definition}
We now define the period map on $\mathcal{M}^{(0)}_{\infty,\eta,C}$.     
We consider the two morphisms
\[
    X_1,X_2\colon
    \mathcal M_{\infty,\eta,C}^{(0)}
    \longrightarrow\widetilde G_{\eta,C}
\]
obtained from the universal Drinfeld level
structures. Let $(R,R^+)$ be a complete affinoid
$(C,\mathcal O_C)$-algebra and let
$x\in\mathcal M_{\infty,\eta,C}^{(0)}(R,R^+)$.
By \cite[Definition~6.3.5 and
Lemma~6.3.6]{ScholzeWeinstein2013}, the $R$-linear
map
\[
\begin{aligned}
    R^2&\longrightarrow N_C\otimes_C R,\\
    (a,b)&\longmapsto
    a\operatorname{qlog}(X_1(x))
    +b\operatorname{qlog}(X_2(x))
\end{aligned}
\]
has rank exactly one.

We define the \emph{Gross--Hopkins period map}
at infinite level by
\[
    \Phi_\infty\colon
    \mathcal M_{\infty,\eta,C}^{(0)}
    \longrightarrow\mathbb P(N_C)^{\ad},
\]
where
\[
    \Phi_\infty(x)=
    R\operatorname{qlog}(X_1(x))
    +R\operatorname{qlog}(X_2(x))
    \subseteq N_C\otimes_C R.
\]
\end{definition}

\begin{remark}\label{rem:GrossHopkinsCompatibility}
Let
\[
    \pi_0\colon
    \mathcal M_{\infty,\eta,C}^{(0)}
    \longrightarrow\mathcal M_{0,\eta,C}^{(0)}
\]
be the morphism that forgets the level structure.
The following diagram commutes.
\[
\begin{CD}
    \mathcal M_{\infty,\eta,C}^{(0)}
    @>{\Phi_\infty}>>
    \mathbb P(N_C)^{\ad}
    \\
    @V{\pi_0}VV
    @|\\
    \mathcal M_{0,\eta,C}^{(0)}
    @>{\Phi_0}>>
    \mathbb P(N_C)^{\ad}.
\end{CD}
\]

Indeed, let $x$ be a $C$-valued point of the
infinite-level Lubin--Tate space and write
$(G_x,\rho_x)$ for the underlying RZ-deformation.
Under the comparison of universal coverings, the
elements $X_1(x)$ and $X_2(x)$ correspond to
elements of $T_p(G_x)$. Their zeroth projections
in $G_x$ are therefore zero.

By \cite[Lemma~3.2.5]{ScholzeWeinstein2013} and the
functoriality of the quasi-logarithm map, we have
\[
    \theta_{G_x}
    \bigl(\operatorname{qlog}(X_i(x))\bigr)=0,
    \qquad i=1,2.
\]
Since the two quasi-logarithms span a
one-dimensional subspace of $N_C$, we obtain
\[
    \left\langle
    \operatorname{qlog}(X_1(x)),
    \operatorname{qlog}(X_2(x))
    \right\rangle_C
    =\ker(\theta_{G_x}).
\]
The same identification holds over complete
affinoid $(C,\mathcal O_C)$-algebras by the proof
of \cite[Lemma~6.3.6]{ScholzeWeinstein2013}.
In particular, we have an equality of morphisms
\[
    \Phi_\infty=\Phi_0\circ\pi_0.
\]
\end{remark}

We now define an affine version of the period map in terms of scalar quasi-logarithms. 

\begin{definition}\label{def:AffinePeriodMaps}
Let $\ell_0,\ell_1$ be a basis of $N_C^\vee$ and let
$\lambda_0,\lambda_1$ be the corresponding scalar
quasi-logarithms. We consider the affine chart
\[
    U=\mathbb P(N_C)\setminus\mathbb P(\ker(\ell_1))
\]
with coordinate
\[
    \frac{\ell_0}{\ell_1}\colon U\xrightarrow{\sim}
    \mathbb A_C^1,\qquad
    [v]\longmapsto\frac{\ell_0(v)}{\ell_1(v)}.
\]
For $i=0,\infty$, we put
\[
    U_i=\Phi_i^{-1}(U^{\ad}).
\]
We define the \emph{affine Gross--Hopkins period maps}
associated to $\ell_0,\ell_1$ by
\[
\begin{aligned}
    \psi_0\colon U_0&\longrightarrow\mathbb A_C^{1,\ad},
    &\psi_0&=\frac{\ell_0}{\ell_1}\circ\Phi_0,\\
    \psi_\infty\colon U_\infty&\longrightarrow
    \mathbb A_C^{1,\ad},
    &\psi_\infty&=\frac{\ell_0}{\ell_1}\circ\Phi_\infty.
\end{aligned}
\]

More explicitly, recall that $\Phi_\infty$ is given
by the line spanned by $\operatorname{qlog}(X_1)$ and
$\operatorname{qlog}(X_2)$. For $j=1,2$, we therefore
have
\[
    \psi_\infty
    =
    \frac{\lambda_0(X_j)}{\lambda_1(X_j)}
\]
on the locus where $\lambda_1(X_j)\neq0$. Note that one can use both $X_{1}$ and $X_{2}$ here, as it gives the same formula. 
These two loci cover $U_\infty$, and the two quotients
agree on their intersection.

By Remark~\ref{rem:GrossHopkinsCompatibility}, we have
$U_\infty=\pi_0^{-1}(U_0)$ and
\[
    \psi_\infty=\psi_0\circ\pi_0.
\]
In particular, for a point $z\in U_0(C)$ and any lift
$x\in U_\infty(C)$ of $z$, we have
\[
    \psi_0(z)
    =
    \frac{\lambda_0(X_j(x))}{\lambda_1(X_j(x))}
\]
for either choice of $j$ for which the denominator
is nonzero.
\end{definition}

\subsubsection{Tropicalizing quasi-logarithms}

We now define tropical quasi-logarithms by composing
the scalar quasi-logarithms with the tropicalization
map on the Berkovich affine line.

\begin{definition}
\label{def:TropicalQuasiLogarithms}
Consider the natural map
\[
    q\colon\mathbb A(C)^{\ad}
    \longrightarrow\mathbb A(C)^{\an}
\]
that sends a point to its maximal generization.
We choose $1\in C$ as a basis of $C$ over itself
to obtain an isomorphism of schemes
\[
    \mathbb A(C)\simeq\Spec(C[T]).
\]
Under this identification, we have the natural
tropicalization map
\[
\begin{aligned}
    \trop\colon\mathbb A(C)^{\an}
    &\longrightarrow\mathbb R\cup\{\infty\},\\
    (P,v_P)&\longmapsto v_P(T(P)).
\end{aligned}
\]
Here $T(P)$ is the image of $T$ in the
scheme-theoretic residue field $k(P)$ of $P$,
and $v_P$ extends the valuation on $C$ normalized
by $v(p)=1$.

Let $\ell\in N_C^\vee$ and let $\lambda_\ell$
be the corresponding scalar quasi-logarithm.
We define the \emph{tropical quasi-logarithm}
associated to $\ell$ to be the composite
\[
    \widetilde G_{\eta,C}
    \xrightarrow{\lambda_\ell}
    \mathbb A(C)^{\ad}
    \xrightarrow{q}
    \mathbb A(C)^{\an}
    \xrightarrow{\trop}
    \mathbb R\cup\{\infty\}.
\]
We denote the resulting function on the underlying
topological space of $\widetilde G_{\eta,C}$ by
\[
    \trop(\ell)\colon\widetilde G_{\eta,C}
    \longrightarrow\mathbb R\cup\{\infty\}.
\]
\end{definition}

\begin{definition}
\label{def:TropicalHodgeQuasiLogarithm}
Let $(G,\rho)$ be our fixed reference deformation
and let $(H,\rho_H)$ be another deformation of
$G_0$ over $\mathcal O_C$. We choose a coordinate
$t$ on $H$ and consider the linear form
\[
    \ell_H\colon
    N_C\xrightarrow{\theta_H}
    \operatorname{Lie}(H)_C
    \xrightarrow{dt}C
\]
associated to the Hodge quotient of $H$. We define the \emph{tropical Hodge quasi-logarithm}
of $(H,\rho_H)$ to be the tropical quasi-logarithm
associated to $\ell_H$. We view this as a function
\[
    \trop(\ell_H)\colon\widetilde G_{\eta,C}
    \longrightarrow\mathbb R\cup\{\infty\}.
\]
\end{definition}

\begin{remark}
We can give an explicit description of the tropical
Hodge quasi-logarithm in terms of the formal
logarithm of $H$. Let
\[
    c_H\colon\widetilde H_{\eta,C}
    \xrightarrow{\sim}\widetilde G_{\eta,C}
\]
be the isomorphism of universal coverings induced
by the framings $\rho_H$ and $\rho$. Let $K/C$ be a complete non-Archimedean field
extension and consider an element
\[
    Y\in\widetilde H(\mathcal O_K).
\]
In the coordinate $t$, we can represent $Y$ by
a sequence
\[
    \widetilde t=(t_0,t_1,\ldots),
    \qquad
    t_i\in\mathfrak m_K,
    \qquad
    [p]_H(t_{i+1})=t_i.
\]
By Lemma~\ref{lem:HodgeQuasiLogarithm1}, we then have
\[
    \trop(\ell_H)(c_H(Y))
    =v_K(\log_H(t_0)).
\]

Note that the tropical Hodge quasi-logarithm is
independent of the choice of coordinate on $H$.
Indeed, if $t'$ is another coordinate, then
$dt'=a\,dt$ on $\operatorname{Lie}(H)$ for some
$a\in\mathcal O_C^\times$. The corresponding
Hodge quasi-logarithms therefore differ by a
factor of valuation zero.
\end{remark}

\begin{remark}
For every $\ell\in N_C^\vee$ and $a\in C^\times$,
we have
\[
    \trop(a\ell)=v(a)+\trop(\ell).
\]
In particular, the class of $\trop(\ell)$ modulo
additive constants depends only on the projective
class of $\ell\neq0$ in $\mathbb P(N_C^\vee)$.
\end{remark}

We will explicitly compute these tropical Hodge quasi-logarithms in Section \ref{sec:TropicalQuasiLogarithms}. Their generic values are given by a piecewise linear function that closely resembles the ordinary logarithm.

\subsection{Semistable models of infinite Lubin-Tate spaces}

We now recall the affinoids used in \cite{WS16}.
These will be important for our arguments using
quasi-logarithms. Throughout this subsection, we work
with a fixed connected component
$\mathcal M_{\infty,\eta,C}^{\circ}$ corresponding to
a choice of determinant $t$.

\begin{definition}
\label{def:ModifiedCenteredCoordinates}
Let $G$ be a fixed deformation of $G_{0}$, giving rise to a fiber product universal covering presentation of $\mathcal{M}^{\circ}_{\infty}$ through Theorem \ref{thm:WeinsteinDeterminant}, see Definition \ref{def:ConnectedInfiniteLubinTateSpace}. 
Let $x\in\mathcal M_{\infty,\eta,C}^{\circ}(C)$
be a CM point with CM field $L/\Qp$, and let
$\sigma$ be the nontrivial automorphism of $L/\Qp$.
Recall that $x$ induces two embeddings
\[
    i_1\colon L\hookrightarrow M_2(\Qp),
    \qquad
    i_2\colon L\hookrightarrow D.
\]
Write $(x_1,x_2)$ for the image of $x$ in the
product of the two universal coverings. The embeddings satisfy
\[
    (x_1,x_2)i_1(a)=i_2(a)(x_1,x_2)
    \qquad(a\in L),
\]
see \cite[\S\S~2.9 and~4.1]{WS16}. We identify $L$ with its image under $i_2$. Since
\[
    V_x=\Qp x_1+\Qp x_2
\]
is a one-dimensional $L$-vector space, we can
choose a generator $x_0$ of $V_x$ over $L$ and
write
\[
    x_1=\alpha_1x_0,\qquad x_2=\alpha_2x_0
\]
for a $\Qp$-basis $\alpha_1,\alpha_2$ of $L$.
We put
\[
    A=
    \begin{pmatrix}
        \alpha_1&\alpha_2\\
        \alpha_1^\sigma&\alpha_2^\sigma
    \end{pmatrix}
    \in\mathrm{GL}_2(L).
\]
Following \cite[\S~5.4, (5.4.1)]{WS16}, we define
the \emph{modified centered coordinates} $Y_1,Y_2$
by the identity
\[
    (X_1,X_2)=(x_1,x_2)+(Y_1,Y_2)A.
\]
Here all additions and scalar multiplications
take place in the universal covering. More explicitly,
we have
\[
\begin{aligned}
    X_1&=\alpha_1(x_0+Y_1)+\alpha_1^\sigma Y_2,\\
    X_2&=\alpha_2(x_0+Y_1)+\alpha_2^\sigma Y_2.
\end{aligned}
\]
In particular, both $Y_1$ and $Y_2$ vanish at $x$.
\end{definition}

\begin{definition}[Affinoids associated to CM points]
\label{def:CMWeinsteinAffinoids}
Let $x$ be a CM point with CM field $L/\Qp$
and let $m\geq0$ be an integer. We use the modified
centered coordinates of
Definition~\ref{def:ModifiedCenteredCoordinates}.
We choose a coordinate $T$ on the reference deformation
$G$ such that $[p]_{G_0}(T)=T^{p^2}$ on the special fiber,
see \cite[Remark~2.4.4]{WS16}.
By \cite[Proposition~2.4.2(2)]{WS16}, we have an
isomorphism of formal schemes
\[
    \widetilde G\simeq
    \Spf(W[[T^{1/p^\infty}]]).
\]
Write $[Y]$ for the perfectoid coordinate of $Y$ in this presentation.
For a rank-one point $Y$ we write $|Y|=|[Y]|$. In particular, if
$Y$ is represented by a sequence
$(Y^{(0)},Y^{(1)},\ldots)\in\widetilde G(\OCp)$, then
\[
    |Y|=\lim_{n\to\infty}|T(Y^{(n)})|^{p^{2n}}.
\]

We define the affinoid
\[
    \mathcal Y_{x,m}\subseteq
    \widetilde G_{\eta,C}\times_C
    \widetilde G_{\eta,C}
\]
by the adic inequalities
\[
    |[Y_1](w)|\leq |[x_0]^{s_1}(w)|,
    \qquad
    |[Y_2](w)|\leq |[x_0]^{s_2}(w)|,
\]
where we evaluate the coordinates and the constants in the value
group of the point $w$ itself. The exponents $s_1$ and $s_2$ are given
by the following table.
\[
\begin{array}{c|c|c}
    &s_1&s_2\\ \hline
    L/\Qp\text{ unramified}
        &p^{2m}&p^m\\[2pt]
    L/\Qp\text{ ramified},\ m\text{ even}
        &p^m&p^{m/2}\\[2pt]
    L/\Qp\text{ ramified},\ m\text{ odd}
        &p^m&\displaystyle\frac{p+1}{2}p^{(m-1)/2}
\end{array}
\]
We define the affinoid $Z_{x,m}$ associated to
the CM point $x$ and the linking level $m$ by
\[
    Z_{x,m}
    =\mathcal Y_{x,m}\cap
    \mathcal M_{\infty,\eta,C}^{\circ}.
\]
In terms of the determinant presentation of
Theorem~\ref{thm:WeinsteinDeterminant}, we thus
have
\[
    Z_{x,m}
    =\{(X_1,X_2)\in\mathcal Y_{x,m}:
        \delta(X_1,X_2)=t\}.
\]
\end{definition}

\begin{remark}\label{rem:CorrectedRamifiedBound}
Suppose that $L/\Qp$ is ramified and $m=2a+1$. We use the exponent
\[
    s_2=\frac{p+1}{2}p^a
\]
in place of $\frac{p+1}{2}p^{a+1}$ in \cite[Definition~5.4.2]{WS16}.
This agrees with the calculation of the determinant pairing at the
end of \cite[\S5.5]{WS16}, since
\[
    2ps_2=(p+1)p^{a+1}.
\]
We can also recover our bounds from \cite[\S2.2]{Tokimoto2020} by
taking $n=2$ and $\nu=m$. We choose a uniformizer $\pi_L$ with
$\pi_L^\sigma=-\pi_L$. With respect to the basis $(\pi_L,1)$,
Tokimoto's coordinates satisfy
\[
    Y'_1=\pi_L(Y_1-Y_2),\qquad Y'_2=Y_1+Y_2,
\]
so that
\[
    Z=Y'_1+\pi_LY'_2=2\pi_LY_1.
\]
Since $p\neq2$ and $|\pi_LY|=|Y|^p$, his inequalities give precisely
the bounds in Definition~\ref{def:CMWeinsteinAffinoids}.
\end{remark}

We next recall the linking orders associated to
a CM point. Their unit groups give rise to groups
of automorphisms of the affinoids $Z_{x,m}$.

\begin{definition}[Linking orders and linking groups]
\label{def:LinkingOrders}
Let $x$ be a CM point with CM field $L/\Qp$, ring of integers $\mathcal{O}_{L}$ and maximal ideal $\mathfrak{p}_{L}$.
We use the embeddings $i_1$ and $i_2$ to view
$L$ as a subfield of both $M_2(\Qp)$ and $D$,
and write
\[
    \Delta_x\colon L\longrightarrow M_2(\Qp)\times D,
    \qquad
    a\longmapsto(i_1(a),i_2(a))
\]
for the diagonal embedding.

We identify $\Qp^2$ with $L$ using the basis
$\alpha_1,\alpha_2$ of
Definition~\ref{def:ModifiedCenteredCoordinates}.
Let $\varpi_1\in M_2(\Qp)$ be the matrix of
$\sigma$ under this identification. We denote
the chain order associated to $x$ by
\[
    \mathcal A_x
    =\{g\in M_2(\Qp):
        g\mathfrak p_L^j\subseteq\mathfrak p_L^j
        \text{ for every }j\in\ZZ\}.
\]
We then have
\[
    \mathcal A_x
    =\mathcal O_L\oplus\mathcal O_L\varpi_1.
\]
Similarly, we choose an element $\varpi_2\in\OD$
such that
\[
    \OD=\mathcal O_L\oplus\mathcal O_L\varpi_2,
    \qquad
    \varpi_2a=a^\sigma\varpi_2
    \quad(a\in L),
\]
see \cite[\S~4.2]{WS16}.

For every integer $m\geq0$, we put
\[
    r_1(m)=\left\lceil\frac m2\right\rceil,
    \qquad
    r_2(m)=
    \begin{cases}
        \lfloor m/2\rfloor,
            &L/\Qp\text{ unramified},\\
        \lceil m/2\rceil,
            &L/\Qp\text{ ramified}.
    \end{cases}
\]
Following \cite[Definition~4.2.2]{WS16}, we define
the \emph{linking order} associated to $x$ and $m$
by
\[
\begin{aligned}
    \mathcal L_{x,m}
    ={}&\Delta_x(\mathcal O_L)
    +(\mathfrak p_L^m\times\mathfrak p_L^m)\\
    &+
    (\mathfrak p_L^{r_1(m)}\varpi_1
    \times
    \mathfrak p_L^{r_2(m)}\varpi_2).
\end{aligned}
\]
We define the corresponding \emph{linking groups}
by
\[
    \mathcal K_{x,m}
    =\Delta_x(L^\times)\mathcal L_{x,m}^\times
\]
and
\[
    \mathcal K_{x,m}^1
    =
    \{(g_1,g_2)\in\mathcal K_{x,m}:
        \det(g_1)=\operatorname{Nrd}(g_2)\},
\]
where $\operatorname{Nrd}$ denotes the reduced
norm on $D$, see \cite[Definition~4.2.5]{WS16}.
\end{definition}

\begin{remark}\label{rem:LinkingGroupStability}
Recall that $\mathrm{GL}_2(\Qp)\times D^\times$
acts on the right on the product of the two
universal coverings by
\[
    (X_1,X_2)^{(g_1,g_2)}
    =(g_2^{-1}X_1,g_2^{-1}X_2)g_1.
\]
The group $\mathcal K_{x,m}$ preserves
$\mathcal Y_{x,m}$, and $\mathcal K_{x,m}^1$
preserves $Z_{x,m}$. For the unramified case
and the ramified case with $m$ odd, we refer
to \cite[\S\S~5.5--5.8]{WS16}.

For the ramified case with $m$ even, including $m=0$, see
Proposition~\ref{prop:stability} in the appendix.
\end{remark}

\begin{lemma}\label{lem:WeinsteinIntegralReduction}
Let $x$ be a CM point and let $m\geq0$ be an
integer. Then the canonical reduction of
$Z_{x,m}$ is integral.
\end{lemma}

\begin{proof}
This follows from \cite[Remark~5.1.3 and the proof of Theorem~6.4.4]{WS16},
see also \cite[Lemma~3.26]{Hel24}.
\end{proof}

\begin{corollary}\label{cor:WeinsteinShilovPoint}
For every CM point $x$ and every integer $m\geq0$,
the affinoid $Z_{x,m}$ has a unique Shilov point.
\end{corollary}

\begin{proof}
Let $A_{x,m}$ be the perfectoid algebra of $Z_{x,m}$.
By \cite[Lemmas~6.4.1--6.4.2 and their proofs]{WS16}, the images
of $Z_{x,m}$ at finite level are affinoids, and the pullbacks of
their function algebras have dense union in $A_{x,m}$. These are
reduced strict affinoid algebras since the finite-level spaces are
smooth. The maps onto the images are surjective, also on rank-one
points by passage to maximal generizations. Thus
Lemmas~\ref{lem:WeinsteinIntegralReduction} and~\ref{lem:shilov:dense}
give the assertion.
\end{proof}

\begin{definition}\label{def:WeinsteinShilovPoint}
Let $Z_{x,m}$ be the affinoid defined in
Definition~\ref{def:CMWeinsteinAffinoids}, with affinoid algebra
$A_{x,m}$. We denote the unique Shilov point of $Z_{x,m}$ by
\[
    \xi_{x,m}\in\mathcal M_{\infty,\eta,C}^{\circ}.
\]
We refer to $\xi_{x,m}$ as the \emph{Shilov point
associated to $x$ and the linking level $m$}.
Its seminorm on $A_{x,m}$ is the spectral norm. We write
$v_{x,m}(f)=-\log_p|f(\xi_{x,m})|$, so that $v_{x,m}(p)=1$.
\end{definition}

\begin{remark}
For every $g\in(\mathrm{GL}_2(\Qp)\times D^\times)
^{\det=\operatorname{Nrd}}$, we have
\[
    Z_{x,m}^g=Z_{x^g,m}.
\]
Since each of these affinoids has a unique
Shilov point, we obtain
\[
    \xi_{x,m}^g=\xi_{x^g,m}.
\]
In particular, the linking group
$\mathcal K_{x,m}^1$ fixes $\xi_{x,m}$.
\end{remark}

\begin{definition}\label{def:ShilovPointsLevelZero}
Let
\[
    \pi_0\colon\mathcal M_{\infty,\eta,C}^{\circ}
    \longrightarrow
    \mathcal M_{0,\eta,C}^{\circ}
    :=\mathcal M_{0,\eta,C}^{(0)}
\]
be the projection onto level zero. For a CM point
$x$ and an integer $m\geq0$, we put
\[
    \eta_{x,m}:=\pi_0(\xi_{x,m}).
\]
Since $\xi_{x,m}$ is a point of rank one, so is
$\eta_{x,m}$. We can therefore identify $\eta_{x,m}$
with the corresponding point in the Berkovich
analytification of the deformation disk. We refer
to $\eta_{x,m}$ as the image at level zero of the
Shilov point associated to $x$ and the linking
level $m$.
\end{definition}
The points $\eta_{x,m}$ lie in the open deformation disk. We will determine the combinatorial properties of the local CM tree in Section \ref{sec:CMTree}. In Section \ref{sec:TropicalQuasiLogarithms1}, we will determine the exact locations of the $\eta_{x,m}$ in the CM tree using the tropical quasi-logarithms introduced in this section.   

\section{The CM-tree}\label{sec:CMTree}

In this section, we use deformations of formal groups of height $2$ to find the structure of the CM tree, including the edge lengths and the number of branches at each point. We start by expressing orbits of CM points in terms of the arithmetic of a quaternion algebra, and we show how to determine the edge lengths in the CM tree using Keating's results on endomorphism rings of quasi-canonical lifts.

\subsection{Endomorphisms of formal groups}

We start by recalling several basic facts on endomorphisms of formal groups. A similar treatment can be found in \cite{Gross1986,GZ85,LV15}. We however need a purely quaternionic distance statement that works for arbitrary discriminants. We will see that it also generalizes to one-dimensional groups of higher height.   

For $A\in\mathcal C$, we also use the classical description of
a deformation by a pair $(G,\alpha)$ with
$\alpha\colon G_k\xrightarrow{\sim}G_0$. In the notation of
Definition~\ref{def:DeformationFormalGroup}, we have
$\alpha=\rho_k^{-1}$, since a height-zero quasi-isogeny over $k$
is an isomorphism in this case. Rigidity over the Artinian quotients
of $A$ recovers $\rho$ from $\alpha$, see
\cite[Lemma~3.14 and Proposition~3.18]{AnschutzLT}.
We write $\operatorname{Def}_{G_0}(A)$ for the same set of
isomorphism classes in this description.

\begin{definition}
For the formal group $G_0/k$ fixed above, we put
\[
  \mathcal O_D=\operatorname{End}_k(G_0),\qquad
  D=\mathcal O_D\otimes_{\mathbf Z_p}\mathbf Q_p.
\]
Then $D$ is the quaternion division algebra over $\Qp$ and
$\mathcal O_D$ is its maximal order, see
\cite[Theorem~1.1]{Wewers2007}. We write $\PP$ for the maximal
two-sided ideal of $\mathcal O_D$.
\end{definition}

Let $A\in\mathcal C$ and let $(G,\alpha)$ be a framed deformation
of $G_0$ over $A$. For each endomorphism $f$ of $G$ over $A$, we
write $f_k$ for its reduction to the special fiber. Using $\alpha$, we can transport $f_k$ to an endomorphism of $G_0$.
More explicitly, we do this using the following ring homomorphism: %
\[
    \operatorname{red}_\alpha\colon
    \operatorname{End}_A(G)\longrightarrow
    \operatorname{End}_k(G_0)=\mathcal O_D,\qquad
    f\longmapsto\alpha\circ f_k\circ\alpha^{-1}.
\]

\begin{lemma}\label{lem:InjectiveReductionMap}
For every $A\in\mathcal C$ and every framed deformation
$(G,\alpha)$ over $A$, the map $\operatorname{red}_\alpha$ is
injective.
\end{lemma}

\begin{proof}
Put $A_n=A/\mathfrak m_A^n$. We apply
\cite[Lemma~1.1.3(2)]{SerreTate} to the $p$-divisible group
associated to $G_{A_n}$. Since the kernel of $A_n\to k$ is
nilpotent, the map
\[
    \operatorname{End}_{A_n}(G_{A_n})\longrightarrow
    \operatorname{End}_k(G_k)
\]
is injective for every $n$. An endomorphism in the kernel of
$\operatorname{red}_\alpha$ thus vanishes modulo every
$\mathfrak m_A^n$. It vanishes over $A$ since $A$ is separated.
\end{proof}

\begin{definition}[Embedded endomorphism orders]
For $x=[G,\alpha]\in\operatorname{Def}_{G_0}(A)$, we call
\[
    \mathcal O_x=\operatorname{red}_\alpha
        \bigl(\operatorname{End}_A(G)\bigr)\subseteq\mathcal O_D
\]
the \emph{embedded endomorphism order} of $x$. We write $L_{x}=\mathcal{O}_{x}[1/p]$ for the rational endomorphism algebra. It is a field when $A$ has characteristic zero.  
\end{definition}
\begin{remark}
    We check here that the embedded endomorphism ring is independent of the chosen representative. %
Suppose that $f$ is an isomorphism between two framed
deformations $(G,\alpha)$ and $(G',\alpha')$ over $A$. Thus
we have an $A$-isomorphism
\[
f:G\xrightarrow{\sim}G'
\]
satisfying
\[
\alpha'\circ f_k=\alpha.
\]
We then obtain an isomorphism of endomorphism rings
\[
\operatorname{End}_A(G)\xrightarrow{\sim}\operatorname{End}_A(G'),
\qquad a\longmapsto f\circ a\circ f^{-1}.
\]
This identification respects their maps into \(\mathcal O_D=\operatorname{End}_k(G_0)\). Indeed,
\[
\begin{aligned}
\operatorname{red}_{\alpha'}(faf^{-1})
&=\alpha'\circ f_k\circ a_k\circ f_k^{-1}\circ(\alpha')^{-1}\\
&=\alpha\circ a_k\circ\alpha^{-1}\\
&=\operatorname{red}_{\alpha}(a).
\end{aligned}
\]
In particular, we have
\[
\operatorname{red}_{\alpha'}\bigl(\operatorname{End}_A(G')\bigr)
=
\operatorname{red}_{\alpha}\bigl(\operatorname{End}_A(G)\bigr)
\subset\mathcal O_D.
\]
\end{remark}

\begin{definition}\label{def:CMTreeQuaternionAction}
We now define the action of $\mathcal O_D^\times$ on deformations. For $R\in\mathrm{Nilp}_W$ and
$g\in\mathcal O_D^\times=\operatorname{Aut}_k(G_0)$, we write
$g_{\bar R}$ for the automorphism of $(G_0)_{\bar R}$ obtained
by extending the coefficients of $g$ along $k\to\bar R$.
For $x=[G,\rho]\in\operatorname{Def}^{\mathrm{RZ}}_{G_0}(R)$,
we put
\[
    gx=[G,\rho\circ g_{\bar R}^{-1}].
\]
If $f$ is an isomorphism of RZ-deformations, then
$f_{\bar R}\circ\rho\circ g_{\bar R}^{-1}
=\rho'\circ g_{\bar R}^{-1}$, so the action is well defined. We similarly define the action on $\text{Alg}_{W}$ by taking inverse limits. 

\end{definition}

\begin{remark}\label{rem:CMTreeActionSpecialization}
By Yoneda, for every $g\in\mathcal O_D^\times$ there is a unique
continuous $W$-algebra automorphism $g^*$ of $B=W[[u]]$ such that
\[
    \theta(A)(gx)=\theta(A)(x)\circ g^*
\]
for every $A\in\mathrm{Alg}_W$ and
$x\in\operatorname{Def}^{\mathrm{RZ}}_{G_0}(A)$. In particular,
$(g_1g_2)^*=g_2^*\circ g_1^*$. We have
\[
    g^*(u)=\sum_{n\geq0}a_nu^n,\qquad
    a_0\in pW,\quad a_1\in W^\times,
\]
since $g^*$ induces an automorphism of $k[[u]]$ modulo $p$.

For $x\in\mathbb D(C)$, we thus have $\phi_{gx}=\phi_x\circ g^*$.
If $\phi_x$ factors through $A=\mathcal O_K$ as in
Lemma~\ref{lem:AlgebraicityCMPoints}, then so does $\phi_{gx}$
and we have $(gx)_A=gx_A$. In the classical description $g[G,\alpha]=[G,g\circ\alpha]$.
For a framed deformation over $A$, we have $\operatorname{red}_{g\circ\alpha}(f)
=g\operatorname{red}_\alpha(f)g^{-1}$, so
$\mathcal O_{gx_A}=g\mathcal O_{x_A}g^{-1}$.
\end{remark}

\begin{lemma}\label{lem:CMTreeStabilizer}
Let $A\in\mathcal C$ and let $x=[G,\alpha]\in\operatorname{Def}_{G_0}(A)$.
Then
\[
    \operatorname{Stab}_{\mathcal O_D^\times}(x)=\mathcal O_x^\times.
\]
\end{lemma}

\begin{proof}
By definition, $gx=x$ if and only if there exists an automorphism
$f\colon G\xrightarrow{\sim}G$ over $A$ such that
\[
    \alpha\circ f_k=g\circ\alpha.
\]
In other words, $g=\operatorname{red}_\alpha(f)$.
By Lemma~\ref{lem:InjectiveReductionMap}, we have
\[
    \operatorname{Stab}_{\mathcal O_D^\times}(x)
    =\operatorname{red}_\alpha\bigl(\operatorname{Aut}_A(G)\bigr)
    =\mathcal O_x^\times.
\]
\end{proof}

\begin{corollary}
For $x\in\operatorname{Def}_{G_0}(A)$ the map $g\mapsto gx$
induces a bijection
\[
    \mathcal O_D^\times/\mathcal O_x^\times
    \xrightarrow{\sim}\mathcal O_D^\times x.
\]
\end{corollary}

\subsection{CM points and their fields of definition}

We now study CM points on the formal deformation space. 

\begin{definition}\label{def:CMTreeCMPoint}
Let $\mathbb D=\Spf(W[[u]])^{\ad}_{\eta}$ be the adic open disk over $K_{0}$. 
Let $x\in\mathbb D(C)$ and let $G_x$ be the formal group of
Definition~\ref{def:GrossHopkinsPeriodMap}. We call $x$ a \emph{CM point}
if $\operatorname{End}_{\OCp}(G_x)\otimes_{\Zp}\Qp$ is a quadratic
extension of $\Qp$. We call this extension the \emph{CM field} of $x$.
\end{definition}

\begin{lemma}\label{lem:AlgebraicityCMPoints}
Every CM point $x\in\mathbb D(C)$ is defined over a
finite extension $K/K_0$. Moreover, we can find $K$ such that all of the endomorphisms of $G_x$ are defined over $\mathcal{O}_K$. %
\end{lemma}

\begin{proof}
The point $x\in \mathbb{D}(C)$ corresponds to a continuous local ring homomorphism $\phi_{x}:B=W[[u]]\to \OCp$, with $K_{0}=W[1/p]$. As before, we write $u_{x}=\phi_{x}(u)$. For a finite extension $K/K_{0}$, we then have %
\[
    x\in\mathbb D(K)
    \quad\Longleftrightarrow\quad
    u_x\in\mathfrak m_K.
\]
In particular, it suffices to show that $u_x$ is algebraic
over $K_0$ and that all endomorphisms of $G_x$ are defined
over the ring of integers of a finite extension of
$K_0(u_x)$.

Consider the Gross--Hopkins period map
\[
    \pi_{\mathrm{GH}}\colon\mathbb D
    \longrightarrow\mathbf P^{1,\ad}_{K_0}.
\]
Since $G_x$ has CM, we have
$\pi_{\mathrm{GH}}(x)\in\mathbf P^1(F)$ for some complete
discretely valued subfield $F\subset C$ by
\cite[Corollary~1.6]{Howe2018}. Since $F$ is a valued subfield of $\Cp$, its residue
field $k_F$ is a subfield of $\overline{\mathbf F}_p$
and is therefore perfect. By
\cite[Theorem~A.42(2)]{FontaineOuyang}, the extension
$F/W(k_F)[1/p]$ is finite. Since $W(k_F)\subseteq W(k)$,
we conclude that $\pi_{\mathrm{GH}}(x)$ is defined over
the finite extension $K_0F/K_0$.

By \cite[Theorem~1]{HopkinsGross1994}, the period map
is \'etale. Consequently, $x$ is defined over a finite
extension of $K_0F$, so $u_x$ is algebraic over $K_0$. The formal group law $F_x$ thus has coefficients in
the ring of integers of $K_0(u_x)$. By
\cite[Proposition~2.2]{Keating2009}, all its endomorphisms
are defined over the ring of integers of a finite
extension of $K_0(u_x)$.
\end{proof}

For a CM point $x$, we choose $K$ as in
Lemma~\ref{lem:AlgebraicityCMPoints} and write
$\mathcal O_x=\mathcal O_{x_A}$ and $L_x=L_{x_A}$ for
$A=\mathcal O_K$. These rings are independent of $K$, since
all endomorphisms are defined over $A$ and their reductions
over $k$ are unchanged after a further finite extension.

\begin{definition}
The \emph{conductor exponent} of a CM point $x$ is the unique
integer $s\geq0$ such that
\[
    \mathcal O_x=\Zp+p^s\mathcal O_{L_x},
    \qquad \mathcal O_{L_x}=L_x\cap\mathcal O_D.
\]
For a quadratic extension $L/\Qp$ and $s\geq0$, we put
\[
    \mathcal O_{L,s}=\Zp+p^s\mathcal O_L,\qquad
    C_{L,s}=\{x\in\mathbb D(C): x\text{ is a CM point and }
                 \mathcal O_x\simeq\mathcal O_{L,s}\}.
\]
Here $\mathcal{O}_{x}\to \mathcal{O}_{L,s}$ is an isomorphism of $\Zp$-algebras. Note that the embedded
orders in $\mathcal O_D$ can vary with $x\in C_{L,s}$.
\end{definition}

We fix an embedding $L\hookrightarrow C$ and use the description
of quasi-canonical lifts in \cite[\S~3]{Wewers2007} to determine
the orbits of CM points.

\begin{lemma}\label{lem:TransitiveActionCMConductorExponent}
For every quadratic extension $L/\Qp$ and every $s\geq0$,
the group $\mathcal O_D^\times$ acts transitively on $C_{L,s}$.
\end{lemma}

\begin{proof}
Let $x,y\in C_{L,s}$. By Lemma~\ref{lem:AlgebraicityCMPoints},
we can choose a finite extension $K/K_0$ over which both
points are defined and such that all endomorphisms of
$G_x$ and $G_y$ are defined over $A=\mathcal O_K$.
Since their endomorphism rings are isomorphic to
$\mathcal O_{L,s}$, they are isomorphic over $\OCp$ by
\cite[4.3.2]{Lubin1964} for $s=0$ and
\cite[Corollary~6.4]{Schmitz2006} for $s>0$. See also \cite[Remark~3.3 and the proof of
Theorem~3.2(1)]{Wewers2007}. 
By \cite[Theorem~3.2]{Keating2009}, the coefficients of this
isomorphism lie in the ring of integers of a complete discretely
valued subfield of $C$. As in Lemma~\ref{lem:AlgebraicityCMPoints},
we may therefore enlarge $K$ by a finite extension. We again
write $A$ for its ring of integers and obtain an isomorphism
\[
    f\colon G_{x,A}\xrightarrow{\sim}G_{y,A}.
\]
We put
\[
    g=\alpha_y\circ f_k\circ\alpha_x^{-1}
    \in\mathcal O_D^\times.
\]
Since $\alpha_y\circ f_k=g\circ\alpha_x$, we have
$gx_A=y_A$ as framed deformation classes.
 We conclude
that $gx=y$, see Remark~\ref{rem:CMTreeActionSpecialization}.
\end{proof}
Let $\pi_L\in L$ be a uniformizer and consider the open subgroup %
\[
    \langle\pi_L\rangle\mathcal O_{L,s}^\times
    \subseteq L^\times.
\]
This corresponds to a finite abelian extension $L_{s}/L$ by local class field theory. We write $W_{L,s}$ for the ring of
integers of $K_0L_s$. %

\begin{corollary}\label{cor:CMRingOfDefinition}
Let $x\in C_{L,s}$ and put $R=W_{L,s}$. Then the
corresponding homomorphism $\phi_x\colon B\to\OCp$
factors through $R$. Moreover, all endomorphisms of
$G_x$ are defined over $R$.
\end{corollary}

\begin{proof}
By \cite[Theorem~3.2]{Wewers2007}, we can choose a
quasi-canonical lift $H$ of level $s$ over $R$.
Its endomorphism ring over finite extensions of $R$
is $\mathcal O_{L,s}$, see \cite[(3.2)]{Wewers2007}.
By \cite[Proposition~2.2]{Keating2009}, every
endomorphism of $H_{\OCp}$ is defined over a finite extension as well. %

Let $b$ be an endomorphism of $H_{\OCp}$. By
\cite[Definition~3.1(1)]{Wewers2007}, the action of
$\mathcal O_{L,s}$ on the Lie algebra of $H$ is given
by the canonical inclusion $\mathcal O_{L,s}\subseteq R$.
In particular, $b'(0)\in R$. Since
\[
    b(T)=\log_H^{-1}\bigl(b'(0)\log_H(T)\bigr),
\]
the coefficients of $b$ belong to
$\operatorname{Frac}(R)\cap\OCp=R$.

Choose a framing $\beta\colon H_k\xrightarrow{\sim}G_0$
and let $y\in C_{L,s}$ be the point corresponding to
$[H,\beta]$. By
Lemma~\ref{lem:TransitiveActionCMConductorExponent},
there exists an element $g\in\mathcal O_D^\times$
such that $x=gy$. In other words, $\phi_{x}=\phi_{y}\circ g^{*}$, so $\phi_{x}$ factors through $R$. 
Since the change of framing leaves the underlying
formal group $H$ unchanged, we find that all endomorphisms of
$G_x$ are defined over $R$ as well.
\end{proof}
\subsection{Distances between CM points}

We now fix $x\in C_{L,s}$ and choose an embedding
$L\hookrightarrow D$ so that $\mathcal O_{L,s}$ is identified 
with the embedded endomorphism order $\mathcal O_x$. There are two such embeddings, but we can choose either one here. 

For every $\ell\geq0$, we put
\[
    A_\ell=\mathcal O_x+\PP^\ell,\qquad H_\ell=A_\ell^\times,
    \qquad b_\ell=[H_\ell:H_{\ell+1}].
\]
These groups form a filtration
\[
    \mathcal O_D^\times=H_0\supseteq H_1\supseteq H_2
    \supseteq\cdots,\qquad
    \bigcap_{\ell\geq0}H_\ell=\mathcal O_x^\times.
\]
\begin{lemma}\label{lem:CMTree:units-intersection}
Let $\mathcal O_{x}\subseteq\mathcal O_D$ be the embedded
endomorphism order, and let $\mathfrak P$ be the maximal
two-sided ideal of $\mathcal O_D$.
For $\ell\geq0$, put
\[
H_\ell=(\mathcal O_{x}+\mathfrak P^\ell)^\times.
\]
Then
\[
H_\ell
=(\mathcal O_{x}+\mathfrak P^\ell)
 \cap\mathcal O_D^\times.
\]
\end{lemma}

\begin{proof}
Put $A_\ell=\mathcal O_{x}+\mathfrak P^\ell$.
Since $\mathfrak P^\ell$ is a two-sided ideal of
$\mathcal O_D$, the set $A_\ell$ is a subring of
$\mathcal O_D$ containing $\mathbf Z_p$. Every unit of $A_\ell$ is a unit of $\mathcal O_D$, so
\[
A_\ell^\times\subseteq A_\ell\cap\mathcal O_D^\times.
\]

Conversely, let $a\in A_\ell\cap\mathcal O_D^\times$.
Write $\operatorname{trd}:D\to\mathbf Q_p$ and
$\operatorname{nrd}:D\to\mathbf Q_p$ for the reduced
trace and reduced norm.
Since $a\in\mathcal O_D$, we have
\[
\operatorname{trd}(a),\operatorname{nrd}(a)\in\mathbf Z_p.
\]
Moreover, $a^{-1}\in\mathcal O_D$, so
\[
\operatorname{nrd}(a)\operatorname{nrd}(a^{-1})=1
\]
shows that $\operatorname{nrd}(a)\in\mathbf Z_p^\times$.
The reduced characteristic equation gives
\[
a^2-\operatorname{trd}(a)a+\operatorname{nrd}(a)=0,
\]
and hence
\[
a^{-1}
=\operatorname{nrd}(a)^{-1}
 \bigl(\operatorname{trd}(a)-a\bigr)
\in A_\ell.
\]
Thus $a\in A_\ell^\times$, proving the reverse inclusion.
\end{proof}
We use this to define a proximity function on the quaternion algebra. 

\begin{definition}
For $g\in\mathcal O_D^\times\setminus\mathcal O_x^\times$
we define
\[
    \ell_x(g)=\max\{\ell\geq0:g\in\mathcal O_x+\PP^\ell\}.
\]
We set $\ell_x(g)=\infty$ for $g\in\mathcal O_x^\times$.
For $g_1,g_2\in\mathcal O_D^\times$, we put
\[
    D'_x(g_1,g_2)=\ell_x(g_1^{-1}g_2).
\]
By Lemma~\ref{lem:CMTree:units-intersection}, we have
\[
H_\ell
=(\mathcal O_{x}+\mathfrak P^\ell)
 \cap\mathcal O_D^\times.
\]
Since $g_1^{-1}g_2\in\mathcal O_D^\times$, it follows that
\[
D'_x(g_1,g_2)\geq\ell
\quad\Longleftrightarrow\quad
g_1^{-1}g_2\in H_\ell.
\]
In particular, the function $D'_{x}$ is symmetric. 
Note that for $a,b\in\mathcal O_{x}^\times$, we have that  \[
D'_x(g_1a,g_2b)=D'_x(g_1,g_2).
\]
Thus \(D'_x\) descends to a well-defined function
\[
(\mathcal O_D^\times/\mathcal O_{x}^\times)^2\to \ZZ\cup\{\infty\}.
\]
\end{definition}
\begin{remark}
Note that \[
\bigcap_{\ell\geq0}
(\mathcal O_{x}+\mathfrak P^\ell)=\mathcal O_{x},
\]
so $D'_{x}$ descends to a function that is finite off the diagonal. %
Moreover, we have 
\[
D'_x(g_1,g_3)\geq
\min\{D'_x(g_1,g_2),D'_x(g_2,g_3)\}.
\]
\end{remark}

We now express $v(u_{g_1x}-u_{g_2x})$ in terms of $D'_x(g_1,g_2)$.
For this we use Keating's description of the endomorphism rings
of the successive reductions of a quasi-canonical lift. By Corollary~\ref{cor:CMRingOfDefinition}, we can work over
$R=W_{L,s}$.
Let $\varpi$ be a uniformizer of $R$. Its absolute ramification
index is $e(L/\Qp)[\mathcal O_L^\times:\mathcal O_{L,s}^\times]$
by local class field theory.
In particular, we have
\[
  e_{L,s}:=\operatorname{ord}_{\varpi}(p)
  =
  \begin{cases}
    1,
      &L/\mathbf Q_p\text{ unramified},\quad s=0,\\
    (p+1)p^{s-1},
      &L/\mathbf Q_p\text{ unramified},\quad s\geq1,\\
    2p^s,
      &L/\mathbf Q_p\text{ ramified},\quad s\geq0.
  \end{cases}
\]
Thus, with the normalization $v(p)=1$,
\[
  v(\varpi)=\frac{1}{e_{L,s}}.
\]
The finite values of $\ell_x$ belong to
\[
  \Lambda_{L,s}=
  \begin{cases}
    \mathbf Z_{\geq0},
      &L/\mathbf Q_p\text{ ramified},\\
    \{\ell\in\mathbf Z_{\geq0}:
        \ell<2s\text{ or }\ell\text{ is odd}\},
      &L/\mathbf Q_p\text{ unramified}.
  \end{cases}
\]
Indeed, in the unramified case,
\[
  \mathcal O_x+\mathfrak P^\ell
  =
  \mathcal O_x+\mathfrak P^{\ell+1}
  \qquad
  (\ell\geq2s,\ \ell\text{ even}).
\] In particular,
\[
  \Lambda_{L,0}=\{1,3,5,\ldots\}
  \qquad\text{if }L/\mathbf Q_p\text{ is unramified}.
\]

We write $K=\mathcal O_x^\times$ for the stabilizer of $x$.

For $m\in\mathbf Z_{\geq0}$, write
\[
  A(m)=\frac{(p^m-1)(p+1)}{p-1}.
\]
We define
\[
  N_{L,s}:\Lambda_{L,s}\cup\{+\infty\}
  \longrightarrow
  \mathbf Z_{\geq1}\cup\{+\infty\}
\]
as follows. For $s=0$, the result for canonical lifts recalled
in \cite[p.~234]{Keating88} gives
\[
  N_{L,0}(\ell)=
  \begin{cases}
    (\ell+1)/2,
      &L/\mathbf Q_p\text{ unramified}
        \quad(\ell=1,3,5,\ldots),\\
    \ell+1,
      &L/\mathbf Q_p\text{ ramified}
        \quad(\ell\geq0).
  \end{cases}
\]

For $s\geq1$, \cite[Theorem 5.1]{Keating88} gives
\[
  N_{L,s}(\ell)=
  \begin{cases}
    A(\ell/2)+1,
      &0\leq\ell<2s,\quad \ell\text{ even},\\[1mm]
    A((\ell-1)/2)+p^{(\ell-1)/2}+1,
      &0\leq\ell<2s,\quad \ell\text{ odd},\\[1mm]
    A(s-1)+p^{s-1}
      +\bigl((\ell+1)/2-s\bigr)e_{L,s}+1,
      &\ell\geq2s,\quad \ell\in\Lambda_{L,s}.
  \end{cases}
\]
In every case, set
\[
  N_{L,s}(\infty)=\infty.
\]
We use these integers to define the proximity function on the
orbit of $x$.

\begin{definition}
For $x\in C_{L,s}$ and $g_1,g_2\in\mathcal O_D^\times$, we put
\[
    D_x(g_1,g_2)=\frac{N_{L,s}\bigl(D'_x(g_1,g_2)\bigr)}{e_{L,s}}.
\]
In particular, $D_x(g_1,g_2)=\infty$ if $g_1x=g_2x$.
Since $D'_x$ depends only on $g_1K$ and $g_2K$, the same holds
for $D_x$.
\end{definition}

The following proposition relates $D_x$ to the geometry of the
disk. When $G_0$ is the formal group of a supersingular elliptic
curve with $j$-invariant different from $0$ and $1728$, we may
take $u=j-j_0$.

\begin{proposition}\label{prop:KeatingProposition}
Let $x\in C_{L,s}$ be a CM point with embedded
endomorphism order
\[
  \mathcal O_x=\mathbf Z_p+p^s\mathcal O_L,
  \qquad s\geq0.
\]
Let $u$ be an integral universal deformation parameter as in Theorem \ref{thm:RepresentabilityTheorem} and Definition \ref{def:ParametrizationDeformationFunctor}, and
normalize the valuation by $v(p)=1$. 
Then, for $g_1,g_2\in\mathcal O_D^\times$,
\[
  D_x(g_1,g_2)
  =
  v\bigl(u(g_1x)-u(g_2x)\bigr).
\]
\end{proposition}

\begin{proof}
The proposition is automatically true when $g_{1}x=g_{2}x$, so we will assume that $g_{1}x\neq{g_{2}x}$. 
By Corollary~\ref{cor:CMRingOfDefinition}, we can choose a
canonical or quasi-canonical lift $(G,\alpha)$ over $R=W_{L,s}$
representing $x$. Let $\varpi$ be a uniformizer of $R$ and put
$e=e_{L,s}$, so that
\[
  v(\varpi)=\frac1e.
\]
We write $\phi_{x}:B\to R$ for the homomorphism corresponding to $x$. Note $\phi_{g_{i}x}=\phi_{x}\circ g^{*}_{i}$. We will write $\phi_{i}$ for these two ring homomorphisms. We will also write $u_{i}=u_{g_{i}x}$ for the image of $u$ under these ring homomorphisms. For $M\geq1$, set
\[
  A_M=R/(\varpi^M),
  \qquad
  G_M=G\otimes_R A_M.
\]
Finally, we write $a=g_1^{-1}g_2$. 

By Theorem~\ref{thm:RepresentabilityTheorem} and
\cite[Lemma~3.14 and Proposition~3.18]{AnschutzLT}, we have
\[
\begin{aligned}
  u_1\equiv u_2\pmod{\varpi^M}
  &\quad\Longleftrightarrow\quad
  (G_M,g_1\alpha)\simeq(G_M,g_2\alpha)
  \quad\text{as framed deformations}.
\end{aligned}
\]

Let 
\[
  f_M:(G_M,g_2\alpha)
      \xrightarrow{\sim}(G_M,g_1\alpha)
\]
be such an isomorphism of framed deformations.
Its underlying map is an automorphism of $G_M$.
Compatibility with the framings means
\[
  g_1\alpha\circ(f_M)_k=g_2\alpha,
\]
where $(f_M)_k=f_M\otimes_{A_M}k$. Equivalently,
\[
  \alpha\circ(f_M)_k\circ\alpha^{-1}
  =g_1^{-1}g_2=a.
\]
We have therefore shown that
\[
    u_1\equiv u_2\pmod{\varpi^M}
    \quad\Longleftrightarrow\quad
    \alpha^{-1}a\alpha
    \text{ lifts to an automorphism of }G_M.
\]
Suppose now that $f_M$ is an endomorphism of $G_M$
lifting $\alpha^{-1}a\alpha$. Since
$\alpha^{-1}a\alpha$ is an automorphism of $G_k$,
the linear coefficient of $f_M$ reduces to a nonzero
element of $k$ and is therefore a unit in $A_M$.
By the formal inverse function theorem, $f_M$ is
an automorphism. We thus obtain
\[
    u_1\equiv u_2\pmod{\varpi^M}
    \quad\Longleftrightarrow\quad
    \alpha^{-1}a\alpha
    \text{ lifts to an endomorphism of }G_M.
\]
Now put
\[
  \ell=\ell_x(a)=D'_x(g_1,g_2),
  \qquad
  N=N_{L,s}(\ell).
\]
For $s\geq1$, \cite[Theorem~5.1]{Keating88} states that
$\alpha^{-1}a\alpha$ lifts modulo $\varpi^N$ but does not lift
modulo $\varpi^{N+1}$. For $s=0$, the same assertion follows
from the result for canonical lifts recalled on
p.~234 of \cite{Keating88}.

By the equivalence above, we obtain
\[
  u_1\equiv u_2\pmod{\varpi^N},
  \qquad
  u_1\not\equiv u_2\pmod{\varpi^{N+1}}.
\]
Thus
\[
  \operatorname{ord}_{\varpi}(u_1-u_2)=N.
\]
Since $v(\varpi)=1/e$, it follows that
\[
\begin{aligned}
  v\bigl(u(g_1x)-u(g_2x)\bigr)
  &=\frac{N}{e}\\
  &=\frac{N_{L,s}\bigl(D'_x(g_1,g_2)\bigr)}{e_{L,s}}\\
  &=D_x(g_1,g_2),
\end{aligned}
\]
as required.
\end{proof}

\begin{remark}
Note that in \cite{Keating88}, one uses the notation
\[
  W'_n=R/(\varpi^{n+1}),
\]
so lifting over $W'_{N-1}$ but not over $W'_N$ means
lifting modulo $\varpi^N$ but not modulo
$\varpi^{N+1}$.
\end{remark}

\begin{remark}\label{rem:FormalGroupsLargerHeight}
We remark here how the proposition in principle can be generalized to one-dimensional formal groups of larger height. Let \(F\) be a one-dimensional commutative formal group of finite height \(d\) over \(k=\overline{\mathbb F}_p\). Its endomorphism ring is the maximal order in the central division algebra over \(\mathbb Q_p\) of Hasse invariant \(1/d\). Thus
\[
\operatorname{End}_k(F)\cong \mathcal O_{D_{1/d}}.
\]
More explicitly, let \(W=W(\mathbb F_{p^d})\) be the ring of integers of the unramified extension \(\mathbb Q_{p^d}/\mathbb Q_p\), and let \(\sigma\) denote the Witt-vector Frobenius. Then
\[
\operatorname{End}_k(F)\cong
W\langle \Pi\rangle/
\bigl(\Pi^d-p,\ \Pi a-\sigma(a)\Pi\bigr).
\]
Here the notation means the noncommutative ring generated by \(W\) and \(\Pi\), subject to these relations.
Every element can be written uniquely as
\[
a_0+a_1\Pi+\cdots+a_{d-1}\Pi^{d-1},
\qquad a_i\in W.
\]
Consequently, \(\operatorname{End}_k(F)\) is a free \(\mathbb Z_p\)-module of rank \(d^2\).
Its rational endomorphism algebra is
\[
\operatorname{End}_k(F)\otimes_{\mathbb Z_p}\mathbb Q_p
\cong D_{1/d}.
\] 

In this case, we again have that the framed deformation functor is representable by $W(k)[[u_{1},...,u_{d-1}]]$. In other words, the corresponding formal scheme gives the $(d-1)$-dimensional open unit disk. We can then define $D'_{x}$ as before. For $D_{x}$, we need to know the endomorphism rings of the reductions. For $d=2$, these rings are described in \cite[Theorem 5.1]{Keating88}. For arbitrary $d>1$ and maximal CM, see \cite[Theorem~4, p.~319]{Yu1995}. %
We then have
\[
D_x(g_1,g_2)
=
\min_{1\leq j\leq d-1}
v\!\left(u_j(g_1x)-u_j(g_2x)\right).
\]
For an arbitrary CM point, one can again consider the analogues of the $H_{\ell}$. It would be interesting to construct combinatorial CM complexes from this.

\end{remark}

\subsection{The local CM tree for formal groups}

We now turn this deformation space of formal groups into a combinatorial object using Berkovich spaces. This will in particular allow us to define the local CM tree.  

\begin{definition}\label{def:LocalCMTree}
Let $\mathbb D_C$ be the base change to $C$ of the open unit disk
$\mathbb D$ of Definition~\ref{def:CMTreeCMPoint}. We write $\mathbb D_C^{\an}$
for its rank-one points equipped with the Berkovich topology. Note that every CM point in Definition \ref{def:CMTreeCMPoint} is a point of type $1$ in $\mathbb{D}^{\an}_{C}$. Moreover, it can be defined over a finite extension of $K_{0}=W[1/p]$.  
We choose a maximal unramified CM point $x_0$ as our origin. That is, we use $u'=u-u_{x_{0}}$ as our local parameter. Note that $u_{x_{0}}$ is defined over $K_{0}=W[1/p]$ by Corollary~\ref{cor:CMRingOfDefinition}, and it lies in $pW$. We will again write $u$ for this local parameter $u'$.  

The parameter $u$ gives an embedding of $\mathbb D_C^{\an}$ into
the closed unit disk $\mathbb D^{\an}_{C,\leq1}$. We write
$\zeta_G$ for the Gauss point of the latter. We will consider
the following three subspaces of the closed disk.
\begin{enumerate}
    \item Let $x\in \mathbb{D}^{\an}_{C}\subset \mathbb{D}^{\an}_{C,\leq{1}}$ be a CM point. The tree $\mathcal{T}_{x}$ is the smallest connected subspace in $\mathbb{D}^{\an}_{C,\leq{1}}$ containing $x$ and the Gauss point $\zeta_{G}$.  
    \item For a quadratic extension $L/\Qp$ and $s\geq0$, we
    write $\mathcal T_{L,s}$ for the smallest connected subspace in $\mathbb{D}^{\an}_{C,\leq{1}}$
    containing $C_{L,s}$ and $\zeta_G$.
    \item We write $\mathcal{T}_{CM}$ for the smallest connected subspace in $\mathbb{D}^{\an}_{C,\leq{1}}$ containing all CM points together with $\zeta_{G}$.  
\end{enumerate}

\end{definition}

\begin{remark}
Write $u_{x}\in \OCp$ for the local parameter value associated to the CM point $x$.  
Note that $\mathcal{T}_{x}$ in Definition \ref{def:LocalCMTree} is simply the set of Gauss points $\zeta_{u_{x},p^{-r}}$ for $r\in [0,\infty]$. Here the point for $r=0$ is $\zeta_{G}$, and the point for $r=\infty$ is $x$. In other words, $\mathcal{T}_{x}$ is the unique path or arc between $x$ and $\zeta_{G}$.    
\end{remark}

\begin{remark}
Every connected subspace containing $x$ and $\zeta_G$ contains
$\mathcal T_x$. Since these paths all contain
$\zeta_G$, their union is connected and we have
    \[
    \mathcal{T}_{CM}=\bigcup_{s\geq{0},L}\mathcal{T}_{L,s}=\bigcup_{x\text{ a CM point}}\mathcal{T}_{x}.
    \]
\end{remark}

\begin{definition}\label{def:BranchPoint}
Let $S\subset \mathbb{D}^{\an}_{C,\leq{1}}$ be a connected subspace and let $P\in{S}$. We say that $P$ is a branch point if the number of connected components of $S\backslash\{P\}$ is strictly larger than $2$. The number of branches at $P$ is the number of connected components. We call this the valence at $P$ and denote it by $\text{val}_{S}(P)$. An outward branch is a connected component not containing $\zeta_{G}$. 

If $P\in \mathcal{T}_{CM}$ is a branch point of $\mathcal{T}_{L,s}$ for some $L$ and $s$, then we say that $P$ is a branch point of conductor exponent $s$ and CM type $L$. If the CM type is understood, then we also simply say that this is a branch point of conductor exponent $s$.

\end{definition}

We are now interested in classifying the branch points of this CM tree using Proposition \ref{prop:KeatingProposition}. We first define the canonical line segment, which already contains many of the branch points. 
\begin{definition}
    We define the canonical line segment by
\[
    \mathcal T_{\mathrm{can}}=
    \{\zeta_{0,p^{-r}}:0\leq r\leq p/(p+1)\}.
\]
Since $u=0$ corresponds to a maximal unramified CM point, the
canonical line segment is contained in the CM tree. 
\end{definition}

\begin{remark}
We determine the local CM tree in two steps. First, we determine how the %
subtrees
$\mathcal T_{L,s}$ attach to the canonical line segment.
We then classify the branch points of the individual
subtrees using the arithmetic of the quaternion
division algebra.
\end{remark}

\begin{remark}
Let $x\in C_{L,s}$. 
By \cite[Proposition~4.6 and Corollary~4.7]{Wewers2007},
we have
\[
    v(u_x)=
    \begin{cases}
        \dfrac{1}{p^{s-1}(p+1)}
        & L/\Qp \text{ unramified},\quad s\geq1,\\[6pt]
        \dfrac{1}{2p^s}
        & L/\Qp \text{ ramified},\quad s\geq0.
    \end{cases}
\]
If $L/\Qp$ is unramified and $s=0$, then
$u_x\in pW$ by Corollary~\ref{cor:CMRingOfDefinition},
so $v(u_x)\geq1$.

The remaining subtrees are attached to the canonical line segment at the values displayed above. %
These alternate as follows:  %
\[
    \frac{p}{p+1}>
    \frac12>
    \frac{1}{p+1}>
    \frac{1}{2p}>
    \frac{1}{p(p+1)}>
    \frac{1}{2p^2}>\cdots.
\]
\end{remark}
\begin{remark}
The canonical line segment is independent of the
choice of maximal unramified CM point as origin.
Indeed, any two maximal unramified CM points $x,y$
satisfy
\[
    v(u_x-u_y)\geq1>\frac{p}{p+1}.
\]
In particular, the canonical line segment is fixed
pointwise by the action of $\OD^\times$.
\end{remark}

\subsubsection{Reconstructing the CM tree}

To reconstruct the rest of the CM tree, 
we first show that the two ramified CM trees
$\mathcal{T}_{L_1,s}$ and $\mathcal{T}_{L_2,s}$ leave the
canonical line segment in distinct directions.

\begin{lemma}\label{lem:LocalCMRamifiedSeparation}
Let $L_1,L_2$ be two nonisomorphic ramified quadratic
extensions of $\Qp$. Suppose that
$x\in C_{L_1,s}$ and $y\in C_{L_2,s}$.
Then
\[
    v(u_x-u_y)=\frac{1}{2p^s}.
\]
\end{lemma}

\begin{proof}
The framed isomorphisms associated to $x$ and $y$ embed the endomorphism fields $L_{1}$ and $L_{2}$ into $D$. 
Choose uniformizers $\pi_i\in L_i$ satisfying
$\pi_i^2=d_ip$ for some $d_i\in\Zp^\times$.
Since $L_1$ and $L_2$ are nonisomorphic, the quotient
$d_2/d_1$ is a nonsquare modulo $p$.

Put $g=1+p^s\pi_2\in\OD^\times$. Then $g$ fixes $y$.
With respect to the filtration associated to $x$, we have
\[
    g\in H_{2s+1}\setminus H_{2s+2}.
\]
Indeed, suppose that $g\in H_{2s+2}$. Since
\[
    A_{2s+2}
    =\Zp+p^s\Zp\pi_1+\PP^{2s+2},
\]
there exist $a,c\in\Zp$ such that
\[
    1+p^s\pi_2
    \equiv a+p^sc\pi_1\pmod{\PP^{2s+2}}.
\]
In particular, $a-1\in\PP^{2s+1}\cap\Zp=p^{s+1}\Zp$.
Since $\PP^{2s+2}=p^s\PP^2$, we obtain
\[
    \pi_2\equiv c\pi_1\pmod{\PP^2}.
\]
As $\pi_2\notin\PP^2$, we must have $c\in\Zp^\times$.
Moreover, since both $\pi_1$ and $\pi_2$ belong to $\PP$,
we have
\[
    \pi_2^2-c^2\pi_1^2
    =(\pi_2-c\pi_1)\pi_2
      +c\pi_1(\pi_2-c\pi_1)
    \in\PP^3.
\]
Consequently,
\[
    p(d_2-c^2d_1)\in\PP^3\cap\Zp=p^2\Zp,
\]
so $d_2/d_1\equiv c^2\pmod p$, a contradiction.

We put
\[
    N=2\sum_{j=0}^s p^j,
    \qquad r_s=\frac{1}{2p^s},
\]
and use Proposition~\ref{prop:KeatingProposition} with
$\ell=2s+1$ to obtain
\[
    v(u_{gx}-u_x)=\frac{N}{2p^s}=Nr_s.
\]
For $s=0$, this follows from the corresponding formula
for canonical liftings.

We now exhibit $N$ distinct fixed points of $g$, including $y$.
For every $0\leq j\leq s$, choose a CM point
$z_j\in C_{L_2,j}$. We claim that we can choose
$y_j\in C_{L_2,j}$ whose embedded endomorphism order
is precisely $\mathcal O_{L_2,j}\subseteq\mathcal O_D$.

By the Skolem--Noether theorem, there exists an element
$t_{j}\in D^\times$ such that
\[
    t_{j}\mathcal O_{z_j}t_{j}^{-1}=\mathcal O_{L_2,j}.
\]
Let $v_D$ be the valuation on $D$ normalized by
$v_D(p)=1$. Since $L_2/\Qp$ is ramified, we have
\[
    v_D(\pi_2)=\frac12,\qquad
    v_D(D^\times)=\frac12\ZZ.
\]
We may therefore choose $n\in\ZZ$ such that
$h_{j}=\pi_2^n{t_{j}}\in\mathcal O_D^\times$. Since $\pi_2$
commutes with every element of $L_2$, we still have
\[
    h_{j}\mathcal O_{z_j}h_{j}^{-1}=\mathcal O_{L_2,j}.
\]
We now put $y_j=h_{j}z_j$. Then
\[
    \mathcal O_{y_j}
    =h_{j}\mathcal O_{z_j}h_{j}^{-1}
    =\mathcal O_{L_2,j},
\]
as desired. We take $y_s=y$.

Let $B_2$ be the normalizer of $L_2^\times$ in
$\mathcal O_D^\times$. Every element of $B_2$ induces
an automorphism of $L_2$ by conjugation, so we obtain
a group homomorphism
\[
    B_2\longrightarrow\operatorname{Gal}(L_2/\Qp),
    \qquad g\longmapsto(a\mapsto gag^{-1}).
\]
By the double centralizer theorem, the centralizer
of $L_2$ in $D$ is $L_2$ itself. The kernel of this
homomorphism is therefore
\[
    L_2^\times\cap\mathcal O_D^\times
    =\mathcal O_{L_2}^\times.
\]
By the Skolem--Noether theorem, every automorphism
of $L_2/\Qp$ is induced by conjugation by an element
of $D^\times$. As above, we may multiply this element
by a power of $\pi_2$ to obtain an element of
$\mathcal O_D^\times$ inducing the same automorphism.
The homomorphism is therefore surjective, so
\[
    [B_2:\mathcal O_{L_2}^\times]=2.
\]
Every point in the orbit $B_2y_j$ has the same embedded
endomorphism ring as $y_j$ and is therefore fixed by $g$.
Moreover,
\[
    \#(B_2y_j)
    =[B_2:\mathcal O_{L_2,j}^\times]
    =2[\mathcal O_{L_2}^\times:
        \mathcal O_{L_2,j}^\times]
    =2p^j.
\]
Since the orbits for different conductor exponents are
disjoint, the set
\[
    S=\bigcup_{j=0}^s B_2y_j
\]
consists of $N$ distinct fixed points of $g$.

For $g\in \mathcal{O}^{\times}_{D}$, we write $f_{g}(u)=g^{*}(u)=
\sum_{n\geq0}a_nu^n\in W[[u]]$. Note that we can also apply $f_{g}$ to elements $u_{z}\in \mathfrak{m}_{L,s}\subset W_{L,s}$ this way. Here $\mathfrak{m}_{L,s}$ is the maximal ideal in $W_{L,s}$. 
By Corollary~\ref{cor:CMRingOfDefinition}, each $u_z$ for
$z\in S$ lies in $W_{L_2,s}$, since $W_{L_2,j}\subseteq W_{L_2,s}$
for $j\leq s$. Note that $gz=z$ for every $z\in S$. This implies $f_g(u_z)=u_z$ for every $z\in S$. In other words, $f_{g}(u)-u$ is divisible by $u-u_{z}$.  We can now successively divide 
 $f_g(u)-u$ by the factors $u-u_z$
in $W_{L_2,s}[[u]]$ to obtain 
\[
    f_g(u)-u=Q(u)\prod_{z\in S}(u-u_z)
\]
for some $Q(u)\in W_{L_2,s}[[u]]$.

By \cite[Proposition~4.6]{Wewers2007}, we have
\[
    v(u_z)=\frac{1}{2p^j}\geq r_s
\]
for every $z\in B_2y_j$, and hence
$v(u_x-u_z)\geq r_s$ for every $z\in S$.
We evaluate the factorization of $f_{g}(u)-u$ at $u_x$ and obtain
\[
\begin{aligned}
    Nr_s
    &=v(u_{gx}-u_x)\\
    &=v(Q(u_x))+\sum_{z\in S}v(u_x-u_z)\\
    &\geq\sum_{z\in S}v(u_x-u_z)\\
    &\geq Nr_s.
\end{aligned}
\]
Consequently, every summand is equal to $r_s$.
Since $y\in S$, this gives
\[
    v(u_x-u_y)=r_s=\frac{1}{2p^s},
\]
as desired.
\end{proof}

\begin{corollary}
Let $L_1,L_2$ be the two nonisomorphic ramified quadratic
extensions of $\Qp$. Then
\[
    \mathcal T_{L_1,s}\cap\mathcal T_{L_2,s}
    =
    \left\{
        \zeta_{0,p^{-r}}:
        0\leq r\leq\frac{1}{2p^s}
    \right\}.
\]
In particular, the two ramified CM types give rise to
distinct outgoing branches at their common attachment
point on the canonical line segment.
\end{corollary}

We have determined how the trees $\mathcal T_{L,s}$ attach to
the canonical line segment. We now classify the branch points
of each $\mathcal T_{L,s}$ using the action of $\mathcal O_D^\times$
on $C_{L,s}$.

\begin{proposition}\label{pro:BranchesCMTree}
Let $x$ be a CM point with endomorphism field $L$ and conductor exponent $s$. 
The branch points of $\mathcal T_{L,s}$ that lie on $\mathcal{T}_{x}$ %
correspond bijectively to the integers 
$\ell\geq{0}$ for which $b_\ell>1$.
The corresponding point in $\mathbb{D}^{\an}_{C}$ is
\[
    P_\ell=\zeta_{u_x,p^{-h_\ell}},
    \qquad
    h_\ell=v(u_x-u_{gx}),
    \quad g\in H_\ell\setminus H_{\ell+1}.
\]
Its outward branches in $\mathcal T_{L,s}$ are
indexed by $H_\ell/H_{\ell+1}$. In particular,
\[
    \operatorname{val}_{\mathcal T_{L,s}}(P_\ell)
    =b_\ell+1.
\]
At depth $h_\ell$, the branch points of
$\mathcal T_{L,s}$ are indexed by $\mathcal O_D^\times/H_\ell$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:TransitiveActionCMConductorExponent}, every
point of $C_{L,s}$ has the form $gx$. By
Proposition~\ref{prop:KeatingProposition}, the ray to $gx$ leaves
the ray to $x$ at depth $N_{L,s}(\ell_x(g))/e_{L,s}$ if $gx\ne x$.
These depths are strictly increasing in the finite values of
$\ell_x(g)$. Hence a split occurs at level $\ell$ precisely when
$H_\ell\ne H_{\ell+1}$. The description for the outward branches now follows directly from this. 

\end{proof}
\begin{remark}\label{rem:StackyCMTree}
In this remark, we explain how this also gives the local CM tree at the two  supersingular disks $|j|<1$ and $|j-1728|<1$ in $X(1)^{\an}$. We suppose $p>3$ throughout.   
The
local CM tree in the $j$-line is obtained from the CM
tree in the universal deformation disk by taking the
quotient under the action of
\[
    \Gamma=\operatorname{Aut}(\overline{E})/\{\pm1\},
\]
which has order $d=3$ or $d=2$ for $j=0$ and $1728$, respectively.

As in the proof of \cite[Lemma~3.19]{Hel24},
we may choose $u$ so that the coarse moduli morphism is given by
\[
    j-j_{0}=u^d,
\]
where $j_{0}=0,1728$. Under this morphism, the image of a
point $\zeta_{a,p^{-r}}$ has depth
\[
    \min\{dr,r+(d-1)v(a)\}.
\]
Indeed, this follows by expanding $(a+T)^d-a^d$ and
using the fact that $p\nmid d$.

Consequently, the lengths along the infinite ray from
the Gauss point to the fixed maximal unramified CM lift
are multiplied by $d$, whereas the lengths of all edges
outside this ray remain unchanged. The outgoing branches
at points on the fixed ray are obtained by taking
$\Gamma$-orbits of the corresponding outgoing branches
in the universal deformation disk. Note that these automorphisms can be viewed as elements of $\mathcal{O}^{\times}_{D}$, so we can again express this purely in terms of quaternion algebra arithmetic. 
\end{remark}

We conclude by determining the valences of the branch points lying on the canonical line segment.  %

\begin{corollary}
Write
\[
    a_s=\frac{1}{p^{s-1}(p+1)},\qquad
    r_s=\frac{1}{2p^s}.
\]
The branch points of $\mathcal T_{CM}$ on the
canonical line segment $\mathcal T_{\mathrm{can}}$ and their valences are
given by
\[
\begin{array}{c|c|c}
    P & s & \operatorname{val}_{\mathcal T_{CM}}(P)\\
    \hline
    \zeta_{0,p^{-a_s}} & s\geq1 & p+3\\
    \zeta_{0,p^{-r_s}} & s\geq0 & 2p+4
\end{array}
\]
Every branch point outside the canonical line segment
is a branch point of a unique $\mathcal T_{L,s}$,
and its valence in $\mathcal T_{CM}$ agrees with
its valence in $\mathcal T_{L,s}$.
\end{corollary}

\begin{proof}
For each of the indicated CM orders, reduction
modulo $\PP$ gives
\[
    [H_0:H_1]
    =[\mathbb F_{p^2}^\times:\mathbb F_p^\times]
    =p+1.
\]
At the unramified attachment points, these give
$p+1$ branches outside the canonical line segment.
At the ramified attachment points, the two ramified
CM types give $2(p+1)$ distinct such branches by
Lemma~\ref{lem:LocalCMRamifiedSeparation}.
The two directions along the canonical line segment give the
remaining two branches. Away from the canonical segment, points of
different types or conductors lie in disjoint subtrees. Indeed, this follows from the valuation formulas and %
Lemma~\ref{lem:LocalCMRamifiedSeparation}.
This proves the last assertion.
\end{proof}

\subsection{Calculating the branches}

In the preceding subsection we determined the canonical line segment $\mathcal T_{\mathrm{can}}$ and the way that the $\mathcal{T}_{L,s}$ attach to $\mathcal T_{\mathrm{can}}$ for different $L$ and $s\geq{0}$. We now only need to calculate the structure of the $\mathcal{T}_{L,s}$. By Proposition \ref{pro:BranchesCMTree}, this reduces to calculating 
the indices $b_{\ell}=[H_{\ell}:H_{\ell+1}]$ for all $\ell\geq{0}$. This will be the aim of this section. 
The final result can be found in Proposition \ref{prop:branches}. %

Let $D=\mathcal{O}_{D}\otimes_{\Zp}\Q_{p}$ be the quaternion algebra associated to the fixed formal group. 
We can find an isomorphism 
\begin{equation}\label{eq:presentation}
 D\simeq F\oplus F\Pi,\qquad F=\Qp(i),\qquad
 i^2=d,\qquad \Pi^2=\varepsilon p,\qquad \Pi i=-i\Pi,
\end{equation}
where $d\in\Zp^\times$ is a nonsquare and $\varepsilon\in\Zp^\times$.
In particular, $F/\Qp$ is an unramified extension and $\mathcal O_F=\Zp[i]$. The algebra in Equation 
\eqref{eq:presentation} is a division algebra because
$\varepsilon p$ is not a norm from $F$.

\begin{remark}\label{rem:SkolemNoetherPresentation}
Let $L\subset D$ be the endomorphism field of a CM point
and fix an isomorphism
\[
    \varphi\colon D\xrightarrow{\sim}F\oplus F\Pi
\]
as in \eqref{eq:presentation}. We will modify $\varphi$
using the Skolem--Noether theorem depending on the given CM type. To this end, we first
construct an auxiliary embedding
$\iota\colon L\hookrightarrow F\oplus F\Pi$.

Suppose that $L/\Qp$ is unramified. Since there is a
unique unramified quadratic extension of $\Qp$ up to
isomorphism, we can choose an isomorphism
$L\xrightarrow{\sim}F$. We compose this isomorphism
with the natural inclusion $F\hookrightarrow F\oplus F\Pi$
to obtain $\iota$.

Suppose that $L/\Qp$ is ramified. We choose a uniformizer
$\pi_L$ of $L$ such that $\pi_L^2=\delta p$ for some
$\delta\in\Zp^\times$. Since $F/\Qp$ is unramified,
the norm map
\[
    N_{F/\Qp}\colon\mathcal O_F^\times
    \longrightarrow\Zp^\times
\]
is surjective. We may therefore choose
$a\in\mathcal O_F^\times$ such that
$N_{F/\Qp}(a)=\delta/\varepsilon$. Since
\[
    (a\Pi)^2=N_{F/\Qp}(a)\varepsilon p=\delta p,
\]
we obtain an embedding $\iota$ by sending $\pi_L$
to $a\Pi$.

We now have two embeddings $\varphi|_L$ and $\iota$
of $L$ into $F\oplus F\Pi$. By the Skolem--Noether
theorem, there exists an element
$g\in(F\oplus F\Pi)^\times$ such that
\[
    g\varphi(b)g^{-1}=\iota(b)
    \qquad\text{for every }b\in L.
\]
We replace $\varphi$ by $g\varphi(-)g^{-1}$ and
henceforth identify $D$ with $F\oplus F\Pi$ through
this isomorphism. In particular, we have $L=F$ in
the unramified case and $L=\Qp(a\Pi)$ in the
ramified case.
\end{remark}

We now recall a basic fact on quaternion algebras %
and introduce some useful concepts along the way. 
\begin{lemma}
Let $D=F\oplus F\Pi$ with maximal order $\OD$. Then  
\begin{equation}\label{eq:order}
 \OD=\mathcal O_F\oplus\mathcal O_F\Pi,\qquad
 \PP=p\mathcal O_F\oplus\mathcal O_F\Pi,\qquad
 \PP^2=p\OD.
\end{equation}
\end{lemma}
\begin{proof}
Recall that there is a unique valuation $v_{D}$ on $D$ extending
the normalized valuation $v_p$ on $\Qp$. Explicitly, it is given by the formula  %
\[
    v_D(x)=\frac{1}{2}v_p(\nrd(x)).
\]
For $a,b\in F$, we have
\[
    \nrd(a+b\Pi)
    =N_{F/\Qp}(a)-\varepsilon pN_{F/\Qp}(b).
\]
Since $F/\Qp$ is unramified, the two terms on the
right-hand side have valuations $2v_F(a)$ and
$1+2v_F(b)$, respectively. Whenever both terms are
nonzero, these valuations have opposite parity, so
there is no cancellation. We therefore obtain
\[
    v_D(a+b\Pi)
    =\min\{v_F(a),v_F(b)+\tfrac12\}.
\]

The maximal order $\OD$ consists of the elements of $D$
of nonnegative valuation and $\PP$ consists of
those of strictly positive valuation. Since
$v_F(F^\times)=\Z$, we obtain
\[
\begin{aligned}
    a+b\Pi\in\OD
    &\quad\Longleftrightarrow\quad
    a,b\in\mathcal O_F,\\
    a+b\Pi\in\PP
    &\quad\Longleftrightarrow\quad
    a\in p\mathcal O_F,\quad b\in\mathcal O_F.
\end{aligned}
\]
This proves the first two equalities in \eqref{eq:order}. Finally, since $\Pi\mathcal O_F=\mathcal O_F\Pi$
and $\Pi^2=\varepsilon p$, we have
\[
    \Pi\OD=\OD\Pi
    =p\mathcal O_F\oplus\mathcal O_F\Pi=\PP.
\]
Consequently,
\[
    \PP^2=\Pi^2\OD=\varepsilon p\OD=p\OD,
\]
which proves the remaining equality in \eqref{eq:order}.
\end{proof}

\begin{proposition}\label{prop:lattices}
Let $L\subset D$ be a quadratic extension of $\Qp$ and
let $s\geq0$. For every $\ell\geq0$, we consider the order
\[
    A_\ell=\mathcal O_{L,s}+\PP^\ell,
    \qquad
    \mathcal O_{L,s}=\Zp+p^s\mathcal O_L.
\]
We choose the isomorphism in \eqref{eq:presentation}
such that $L=F$ in the unramified case and
$L=\Qp(\pi)$ with $\pi\in\mathcal O_F^\times\Pi$
in the ramified case. See Remark \ref{rem:SkolemNoetherPresentation}. 

We consider the following $\Zp$-basis of $\OD$:
\[
    (e_0,e_1,e_2,e_3)=
    \begin{cases}
        (1,i,\Pi,i\Pi)
        &\text{if $L/\Qp$ is unramified},\\
        (1,i,\pi,i\pi)
        &\text{if $L/\Qp$ is ramified}.
    \end{cases}
\]
Put $c_\ell=\lceil\ell/2\rceil$ and
$f_\ell=\lfloor\ell/2\rfloor$. Then
\[
    A_\ell=\bigoplus_{j=0}^3 p^{d_j(\ell)}\Zp e_j,
\]
where the exponents are given by
\begin{align}
 (d_0,d_1,d_2,d_3)
  &=(0,\min(s,c_\ell),f_\ell,f_\ell)
    &&\text{if $L/\Qp$ is unramified},\label{eq:ur-lattice}\\
 (d_0,d_1,d_2,d_3)
  &=(0,c_\ell,\min(s,f_\ell),f_\ell)
    &&\text{if $L/\Qp$ is ramified}.\label{eq:r-lattice}
\end{align}
\end{proposition}
\begin{proof}
By \eqref{eq:order}, we have
\[
    \PP^{2m}=p^m\OD,\qquad
    \PP^{2m+1}
    =p^{m+1}\mathcal O_F\oplus p^m\mathcal O_F\Pi.
\]
Since $\mathcal O_F=\Zp\oplus\Zp i$ and
$\pi\in\mathcal O_F^\times\Pi$, we have
$\mathcal O_F{\pi}=\mathcal O_F\Pi$. Thus in both cases
we obtain
\[
    \PP^\ell
    =p^{c_\ell}\Zp e_0\oplus p^{c_\ell}\Zp e_1
    \oplus p^{f_\ell}\Zp e_2\oplus p^{f_\ell}\Zp e_3.
\]

On the other hand, we have $\mathcal O_L=\Zp[i]$
in the unramified case and $\mathcal O_L=\Zp[\pi]$
in the ramified case. Consequently,
\[
    \mathcal O_{L,s}=
    \begin{cases}
        \Zp e_0\oplus p^s\Zp e_1
        &\text{if $L/\Qp$ is unramified},\\
        \Zp e_0\oplus p^s\Zp e_2
        &\text{if $L/\Qp$ is ramified}.
    \end{cases}
\]
Since $A_\ell=\mathcal O_{L,s}+\PP^\ell$, we obtain
\eqref{eq:ur-lattice} and \eqref{eq:r-lattice} from
the equality
\[
    p^m\Zp+p^n\Zp=p^{\min(m,n)}\Zp.
\]
\end{proof}

\begin{remark}\label{rem:SizeResidue}
Let $q_\ell$ denote the size of the image of $A_\ell$ in
$\OD/\PP\simeq\mathbf F_{p^2}$ under $A_{\ell}\subset \mathcal{O}_{D}\to \mathcal{O}_{D}/\PP$. This image is a field, and
\begin{equation}\label{eq:residue-sizes}
 q_0=p^2,\qquad
 q_\ell=
 \begin{cases}
 p,&\ell\geq1\text{ and either }s\geq1\text{ or }L/\Qp\text{ ramified},\\
 p^2,&L/\Qp\text{ unramified and }s=0.
 \end{cases}
\end{equation}
Indeed, for $\ell\geq1$ only the image of $\Os$ contributes.
It is $\Fp$ when $s\geq1$, and also when $L$ is ramified. For an
unramified maximal order it is $\mathbf F_{p^2}$.

\end{remark}

\begin{lemma}\label{lem:counting}
Set $t_\ell=\sum_{j=0}^3d_j(\ell)$, so that
$[\OD:A_\ell]=p^{t_\ell}$. Then
\begin{align}
 [\mathcal O_D^\times:H_\ell]
  &=p^{t_\ell}\frac{1-p^{-2}}{1-q_\ell^{-1}},\label{eq:total-index}\\
 [H_\ell:H_{\ell+1}]
  &=p^{t_{\ell+1}-t_\ell}
     \frac{1-q_\ell^{-1}}{1-q_{\ell+1}^{-1}}.\label{eq:successive-index}
\end{align}
In particular, if $q_\ell=q_{\ell+1}$, then
\[
 [H_\ell:H_{\ell+1}]
 =[A_\ell:A_{\ell+1}]
 =p^{\sum_j(d_j(\ell+1)-d_j(\ell))}.
\]
\end{lemma}

\begin{proof}
We put $I=\PP^{\ell+1}$, which is a two-sided ideal of
$\OD$, $A_\ell$, and $A_{\ell+1}$.
By Lemma~\ref{lem:CMTree:units-intersection}, every
element of $A_j$ whose reduction modulo $\PP$ is
nonzero is a unit in $A_j$. Since $I\subseteq\PP$,
the reduction maps
\[
    \OD^\times\longrightarrow(\OD/I)^\times,
    \qquad
    H_j\longrightarrow(A_j/I)^\times
    \quad(j=\ell,\ell+1)
\]
are surjective and have the common kernel $1+I$.
 Consider the reduction map
\[
    r_j\colon A_j/I\longrightarrow\OD/\PP,
    \qquad a+I\longmapsto a+\PP.
\]
By Remark \ref{rem:SizeResidue}, the image of $r_j$ has cardinality $q_j$.
Since $r_j$ is a homomorphism of finite additive groups,
each nonempty fiber has cardinality $|A_j/I|/q_j$.
It follows that
\[
 |(A_j/I)^\times|=(1-q_j^{-1})|A_j/I|.
\]
Likewise,
\[
 |(\OD/I)^\times|=(1-p^{-2})|\OD/I|.
\]
We take the ratios of these cardinalities and obtain
\eqref{eq:total-index} and \eqref{eq:successive-index}.
\end{proof}

\begin{proposition}\label{prop:branches}
Let $b_\ell=[H_\ell:H_{\ell+1}]$. If $s\geq1$, then
\begin{equation}\label{eq:positive-conductor}
 b_\ell=
 \begin{cases}
 p+1,&\ell=0,\\
 p^2,&1\leq\ell<2s,\quad\ell\text{ odd},\\
 p,&1\leq\ell<2s,\quad\ell\text{ even},\\
 p,&\ell\geq2s,\quad L/\Qp\text{ ramified},\\
 1,&\ell\geq2s,\quad L/\Qp\text{ unramified},\quad\ell\text{ even},\\
 p^2,&\ell\geq2s,\quad L/\Qp\text{ unramified},\quad\ell\text{ odd}.
 \end{cases}
\end{equation}
For $s=0$, the $b_{\ell}$ are as follows: 
\begin{equation}\label{eq:zero-conductor}
 \begin{array}{c|cc}
 &L/\Qp\text{ ramified}&L/\Qp\text{ unramified}\\ \hline
 \ell=0&p+1&1\\
 \ell\geq1,\ \ell\text{ odd}&p&p^2\\
 \ell\geq2,\ \ell\text{ even}&p&1.
 \end{array}
\end{equation}
\end{proposition}

\begin{proof}
Suppose first that $s\geq1$. Both $H_0$ and $H_1$ contain
$1+\PP$, and reduction gives
\[
 H_0/(1+\PP)\simeq\mathbf F_{p^2}^\times,
 \qquad H_1/(1+\PP)\simeq\Fp^\times.
\]
Hence $b_0=(p^2-1)/(p-1)=p+1$.

For $\ell\geq1$, the residue size in
\eqref{eq:residue-sizes} is constant, so Lemma~\ref{lem:counting}
reduces the calculation to the change in coordinate exponents.
If $\ell=2m+1$, then
\[
 c_{\ell+1}=c_\ell=m+1,\qquad
 f_{\ell+1}=f_\ell+1=m+1.
\]
In the unramified case both complementary coordinates increase by one,
so $b_{2m+1}=p^2$. In the ramified case the $i\pi$-coordinate always
increases by one, while the $\pi$-coordinate increases by one precisely
when $m<s$. Thus
\[
 b_{2m+1}=\begin{cases}p^2,&m<s,\\p,&m\geq s\end{cases}
 \qquad(L/\Qp\text{ ramified}).
\]
If $\ell=2m\geq2$, then
\[
 c_{\ell+1}=c_\ell+1=m+1,\qquad
 f_{\ell+1}=f_\ell=m.
\]
In the ramified case the $i$-coordinate increases by one, giving
$b_{2m}=p$. In the unramified case it increases by one precisely when
$m<s$, giving
\[
 b_{2m}=\begin{cases}p,&m<s,\\1,&m\geq s\end{cases}
 \qquad(L/\Qp\text{ unramified}).
\]
This proves \eqref{eq:positive-conductor}.

If $s=0$ and $L$ is ramified, the same reduction argument gives
$b_0=p+1$. For $\ell\geq1$, exactly one exponent increases at each
step, so $b_\ell=p$.
If $s=0$ and $L$ is unramified, the exponent tuple is
$(0,0,f_\ell,f_\ell)$ and $q_\ell=p^2$ for all $\ell$.
Thus Lemma~\ref{lem:counting} gives $b_\ell=1$ for even $\ell$ and
$b_\ell=p^2$ for odd $\ell$, including $b_0=1$.
\end{proof}

In particular, the above completely determines the combinatorial structure of the CM tree. We finish by recording the total number of cosets at every level $\ell$.

\begin{corollary}[Total numbers of cosets]\label{cor:vertices}
Set $c_\ell=\lceil\ell/2\rceil$, $f_\ell=\lfloor\ell/2\rfloor$, and
\[
 t_\ell=
 \begin{cases}
 \min(s,c_\ell)+2f_\ell,&L/\Qp\text{ unramified},\\
 c_\ell+\min(s,f_\ell)+f_\ell,&L/\Qp\text{ ramified}.
 \end{cases}
\]
For $\ell=0$ we have $[\mathcal O_D^\times:H_0]=1$. For $\ell\geq1$, if $s\geq1$ or $L$ is ramified,
\[
 [\mathcal O_D^\times:H_\ell]=(p+1)p^{t_\ell-1}.
\]
If $L$ is unramified and $s=0$, then for every $\ell\geq0$,
\[
 [\mathcal O_D^\times:H_\ell]=p^{2\lfloor\ell/2\rfloor}.
\]
\end{corollary}

\begin{proof}
Substitute \eqref{eq:residue-sizes} into
\eqref{eq:total-index}. In the first case,
$(1-p^{-2})/(1-p^{-1})=(p+1)/p$. In the second case the residue factors
cancel and $t_\ell=2\lfloor\ell/2\rfloor$.
\end{proof}

\section{Tropical quasi-logarithms}\label{sec:TropicalQuasiLogarithms1}

This section contains the main new ingredient in determining the stable model of any modular curve. Namely, it shows how the metric structure on $X^{\an}_{\Gamma}$ can be deduced purely from tropical quasi-logarithms on the infinite-Lubin Tate space.

\subsection{Tropicalizing Lubin-Tate modules}\label{sec:TropicalQuasiLogarithms}

We start by tropicalizing the Lubin-Tate action on the Berkovich open disk. 

\begin{definition}\label{def:FormalOLModule}
Let $L/\mathbb{Q}_{p}$ be a finite extension with valuation ring $\mathcal{O}_{L}$, uniformizer $\pi$ and residue field $\kappa_{L}$ of order $q=p^{f}$. 
Let $h=v(\pi)$, where the valuation on $L$ is normalized so that $v(p)=1$. 
Let $F$ be the formal Lubin--Tate $\mathcal O_L$-module
with 
\[
[\pi]_F(T)=\pi T+T^q. %
\]
Let $\mathbb D_C$ be the Berkovich open unit disk over
$C$, with coordinate $T$. For a point $x\in\mathbb D_C$,
we write
\[
v_x(f)=-\log_p|f(x)|
\]
for the valuation associated with its multiplicative
seminorm, with the convention $v_x(f)=+\infty$
if $|f(x)|=0$. In particular, we have $v_{x}(p)=1$, since we are using the logarithm with base $p$. 

Let \[
P(A)=\min\{h+A,qA\}
\]
for $A>0$. This is the tropicalization of $[\pi]_{F}$. 
Its unique breakpoint is
\[
c=\frac{h}{q-1}.
\]
See Figure \ref{fig:TropicalLTLaw} for its graph. 

For a point $x\in\mathbb D_C$ with $v_{x}(T)\neq \infty$, write $A=v_{x}(T)$. We distinguish three cases:
\begin{enumerate}
    \item If $A>c$, then the linear term $\pi T$
    dominates, and
    \[
    v_x([\pi]_F(T))=h+A=P(A).
    \]

    \item If $A<c$, then the monomial $T^q$
    dominates, and
    \[
    v_x([\pi]_F(T))=qA=P(A).
    \]

    \item If $v_x(T)=c$, then both monomials $\pi T$
    and $T^q$ occur in the initial form. In particular,
    \[
    v_x([\pi]_F(T))\geq qc=h+c=P(A).
    \]
    We thus always have $v_{x}([\pi]_{F}(T))\geq P(A)$ for $A=v_{x}(T)$, with equality whenever $A\neq c$. 
\end{enumerate}
\end{definition}

\begin{figure}[ht]
\begin{center}
\begin{tikzpicture}[x=1.5cm,y=0.85cm,>=stealth,font=\small]
  \def\qval{3}
  \pgfmathsetmacro{\hval}{\qval-1} %
  \pgfmathsetmacro{\xmax}{3.8}
  \pgfmathsetmacro{\ymax}{\hval+\xmax+0.65}
  \draw[->] (0,0)--(\xmax+0.25,0) node[right] {$A$};
  \draw[->] (0,0)--(0,\ymax) node[above] {$P(A)$};
  \draw[gray,dashed] (0,\hval)--(\xmax,{\hval+\xmax});
  \draw[gray,dashed] (0,0)--({\ymax/\qval},\ymax);
  \draw[gray,densely dotted] (0,\qval)--(1,\qval)--(1,0);
  \draw[teal!75!black,very thick] (0,0)--(1,\qval)--(\xmax,{\hval+\xmax});
  \fill[teal!75!black] (1,\qval) circle (2pt);
  \node[below left] at (0,0) {$0$};
  \node[left] at (0,\hval) {$h$};
  \node[left] at (0,\qval) {$qc$};
  \node[below] at (1,0) {$c$};
  \node[below right] at (1,\qval) {$(c,qc)$};
  \node[align=center,font=\scriptsize] at (0.46,-0.75) {$T^{q}$};
  \node[font=\scriptsize] at (2.65,-0.75) {$\pi{T}$};
  \node[gray,above right] at ({\ymax/\qval},\ymax) {$qA$};
  \node[gray,right] at (\xmax,{\hval+\xmax}) {$h+A$};
\end{tikzpicture}
\end{center}
\caption{\label{fig:TropicalLTLaw}The tropicalization of the endomorphism $[\pi]_{F}(T)$ over the Berkovich open unit disk $\mathbb{D}_{C}$ with parameter $T$ and %
$v_{x}(T)=A$. Here $v_{x}$ is a rank-$1$ valuation. For $A>c$, we have that the linear term $\pi{T}$ is dominant. For $A<c$, the power $T^{q}$ is dominant. The first line has slope $q$, the second has slope $1$. }
\end{figure}

\begin{definition}
    Let $F$ be a Lubin--Tate formal group over
    $\mathcal O_L$ with uniformizer $\pi$.
    The logarithm of $F$ is defined by
    \[
    \log_F(t)=\lim_{n\to\infty}
    \frac{[\pi^n]_F(t)}{\pi^n}.
    \]
    This is independent of the chosen uniformizer $\pi$. 
    This limit converges for every
    $t\in\mathfrak m_{\mathbb C_p}$. %
    For every $a\in\mathcal O_L$, we have
    \[
    \log_F([a]_F(t))=a\log_F(t).
    \]
\end{definition}

We first recall the notion of a  universal covering in the case of a formal $\mathcal O_{L}$ module. 

\begin{definition}
Let $F$ be a formal $\mathcal O_L$-module over $\mathcal O_L$.
We define the universal covering $\widetilde F$ of $F$ by
\[
    \widetilde F
    =\varprojlim_{[\pi]_F} F.
\]
More explicitly, for a complete separated adic
$\mathcal O_L$-algebra $A$ with continuous structure morphism,
we have
\[
    \widetilde F(A)
    =\left\{
        (x_n)_{n\geq0}\in\prod_{n\geq0}F(A):
        [\pi]_F(x_{n+1})=x_n
        \text{ for every }n\geq0
    \right\}.
\]
The group structure and the $\mathcal O_L$-module structure
on $\widetilde F(A)$ are defined componentwise.
Note that multiplication by $\pi$ is invertible on $\widetilde{F}(A)$. Indeed, the inverse is given by %
\[
    (x_0,x_1,x_2,\ldots)\longmapsto(x_1,x_2,x_3,\ldots),
\]
The $\mathcal O_L$-module structure on $\tilde{F}$ thus extends to an
$L$-vector space structure.

For every $n\geq0$, we have a projection
\[
    \operatorname{pr}_n\colon\widetilde F(A)\longrightarrow F(A),
    \qquad (x_i)_{i\geq0}\longmapsto x_n.
\]
\end{definition}
\begin{remark}
Fix an embedding $\mathcal O_L\hookrightarrow\OCp$.
After choosing a Lubin--Tate coordinate $T$ on $F$,
we can identify $F(\OCp)$ with $\mathfrak m_{\Cp}$.
Since
\[
    [\pi]_F(T)\equiv T^q\pmod{\pi},
\]
we obtain a map
\[
    \widetilde F(\OCp)
    \longrightarrow
    \varprojlim_{z\mapsto z^q}\OCp/\pi\OCp,
    \qquad
    (x_n)_{n\geq0}\longmapsto
    (T(x_n)\bmod\pi)_{n\geq0}.
\]
The inverse limit on the right is canonically
isomorphic to $\mathcal O_{\Cp^\flat}$.
Under this isomorphism, the above map gives a bijection
\[
    \widetilde F(\OCp)
    \xrightarrow{\sim}\mathfrak m_{\Cp^\flat}.
\]
\end{remark}

\begin{remark}
    We will often refer to an element of $\tilde{F}$. By this, we mean an element of $\tilde{F}(A)$ for some test algebra $A$. We will often think of the algebra  $\OCp$ here. %
\end{remark}

\begin{definition}
    Let $F$ be the formal Lubin-Tate $\mathcal{O}_{L}$-module from Definition \ref{def:FormalOLModule} with universal covering $\tilde{F}$. For an element $Y=(t_{0},t_{1},...)\in \tilde{F}$, we write $y=\lim_{n\to\infty}t_n^{q^n}$ for the corresponding perfectoid coordinate.
    For $r\geq 0$, the shifted sequence $(t_{n+r})_{n\geq 0}$ gives the
    compatible root $y^{q^{-r}}=\lim_{n\to\infty}t_{n+r}^{q^n}$.
    The Hodge quasi-logarithm on $\tilde{F}$ is
    \[
    \lambda_{F}(Y)=\text{log}_{F}(t_{0}). 
    \]
    We view it as a function on the universal covering $\tilde{F}$. This universal covering can be identified with the %
    open perfectoid disk. 
    
\end{definition}

\begin{remark}\label{rem:QLOGEquivariance}
We record two useful properties of the above maps
that we will use throughout, see
\cite[\S~2.6]{BoyarchenkoWeinstein2016}.
For every $Y\in\widetilde F(A)$, we have
\[
    y([\pi]Y)=y(Y)^q
\]
and
\[
    \lambda_F([\pi]Y)=\pi\lambda_F(Y).
\]
The first identity follows from the congruence
$[\pi]_F(T)\equiv T^q\pmod{\pi}$, whereas the second
follows from $\log_F([\pi]_F(t_0))=\pi\log_F(t_0)$.
\end{remark}

Our main result in this section is a determination of the initial forms of the Hodge quasi-logarithm $\lambda_{F}(Y)$ in terms of the perfectoid coordinate $y$. Before we can state the final result, we first define the corresponding combinatorial quasi-logarithm. This will be stated in terms of $B=v(y)$. %

\begin{definition}
    [Tropical Hodge quasi-logarithm]
    Let $h=v(\pi)$ with respect to the normalization $v(p)=1$ and let $q$ be the order of the residue field of $L$. 
    We define the function $L:\RR_{>0}\to \RR$ by 
    \[
    L(B)=\min_{j\in\mathbb Z}
    \left\{jh+q^{-j}B\right\},
    \qquad B>0.
    \]
    The function $L$ is continuous, strictly increasing, and 
    piecewise-linear with breakpoints
    $B=cq^j$, for $j\in\mathbb Z$. 
    More precisely, on the interval
    $[cq^j,cq^{j+1}]$, we have
    \[
    L(B)=jh+q^{-j}B.
    \]
    In particular, the slope on this interval is
    $q^{-j}$, and
    \[
    L(cq^j)=jh+c.
    \]
    We call $L$ the valuation profile of the Hodge
    quasi-logarithm $\lambda_F$. It gives the generic value of
    the tropical Hodge quasi-logarithm at a fixed $B$.
\end{definition}

\begin{corollary}
    For every $B>0$ and $m\in\mathbb Z$, we have
    \[
    L(q^mB)=L(B)+mh.
    \]
\end{corollary}

\begin{proof}
    By the definition of $L$, we have
    \[
    \begin{aligned}
    L(q^mB)
    &=\min_{j\in\mathbb Z}
    \left\{jh+q^{m-j}B\right\}\\
    &=mh+\min_{i\in\mathbb Z}
    \left\{ih+q^{-i}B\right\}\\
    &=mh+L(B).
    \end{aligned}
    \]
\end{proof}

In other words, the tropical quasi-logarithm
$L:\mathbb R_{>0}\to\mathbb R$ is $\mathbb Z$-equivariant
with respect to the multiplicative action
$(m,B)\mapsto q^mB$ on $\mathbb R_{>0}$ and the
additive action $(m,D)\mapsto D+mh$ on $\mathbb R$.

\begin{corollary}
    For every \(B_1,B_2>0\) and \(m\in\mathbb Z\), we have
\[
L(q^mB_2)-L(q^mB_1)
=L(B_2)-L(B_1).
\]
\end{corollary}
\begin{proof}
    This is immediate from the previous corollary. 
\end{proof}
\begin{lemma}
Consider the function $f:\RR_{>0}\to \RR$ defined by  
    \[
f(B)=L(B)-h\log_q(B/c),
\]
where $h=v(\pi)$ and $c=h/(q-1)$. Then $f(qB)=f(B)$. 
\end{lemma}
\begin{proof}
    Using the scaling identity for $L$, we obtain
    \[
    \begin{aligned}
    f(qB)
    &=L(qB)-h\log_q(qB/c)\\
    &=L(B)+h-h\log_q(B/c)-h\\
    &=L(B)-h\log_q(B/c)\\
    &=f(B).
    \end{aligned}
    \]
\end{proof}
\begin{corollary}
    We have
    \[
    L(B)=h\log_q(B/c)+O(1).
    \]
\end{corollary}
\begin{proof}
    By the previous lemma, the continuous function $f$
    descends to a continuous function
    \[
    \overline f:\RR_{>0}/q^{\ZZ}\longrightarrow\RR.
    \]
    Since the quotient is compact, the function
    $\overline f$ is bounded. It follows that $f$ is
    bounded.
\end{proof}
 In other words, the tropical quasi-logarithm is a
    piecewise-linear approximation of the usual logarithm
    with base $q$, with error term $O(1)$, see Figure~\ref{fig:TropicalQLOGIntro}. One can also make this error term explicit, but we will not need this.

Returning to the universal covering of the formal Lubin-Tate module $F$, we can now state the final approximation result as follows:

\begin{proposition}\label{pro:MainQLOGProposition}
Let $F$ be the Lubin--Tate module of Definition~\ref{def:FormalOLModule} with universal covering $\widetilde{F}$. %
    Let $Y=(t_{0},t_{1},...)$ be a nonzero point of the universal
    covering, and put
    $y=\lim_{n\to\infty}t_n^{q^n}$ and $B=v(y)$.
    Then
    \[
    v(\lambda_F(Y))\geq L(B).
    \]
    More precisely, we have the following:
    \begin{enumerate}
        \item If $cq^j<B<cq^{j+1}$, then
        \[
        v\left(
        \lambda_F(Y)-\pi^j y^{q^{-j}}
        \right)>L(B).
        \]
        In particular,
        \[
        v(\lambda_F(Y))=L(B).
        \]

        \item If $B=cq^j$, then
        \[
        v\left(
        \lambda_F(Y)
        -\pi^j y^{q^{-j}}
        -\pi^{j-1}y^{q^{1-j}}
        \right)>L(B).
        \]
        In particular,
        \[
        v(\lambda_F(Y))>L(B)
        \]
        if and only if the initial form of $\pi^j y^{q^{-j}}
        +\pi^{j-1}y^{q^{1-j}}$ cancels.
    \end{enumerate}
\end{proposition}

The idea of the proof is to first prove this in a base case, namely when $c\leq B< qc$. See Lemmas \ref{lem:ValuationPCoordinateBaseCase}, \ref{lem:InitialFormEquality} and \ref{lem:LogarithmInitialForm}. In the boundary case where $B=c$, we obtain a contribution of both terms, so that we obtain the initial form $y+y^{q}/\pi$, see Corollary~\ref{cor:InitialFormQLOGBoundaryCase} and Lemma~\ref{lem:InitialFormBoundaryCase}. Note that this can also be obtained from the original Lubin-Tate formal group by simply plugging in $y=T$. After this, we use %
equivariance of the quasi-logarithm with respect to $[\pi]_{F}$ to propagate this to the other regions $cq^{j}<B<cq^{j+1}$. See Lemma \ref{lem:PropagateEquivarianceQLOG}.

Let
\[
Y=(t_0,t_1,t_2,\ldots)\in\widetilde F.
\]
Recall that the perfectoid coordinate on the universal covering is 
\[
y=\lim_{n\to\infty}t_n^{q^n}.
\]
We write $v(y)=B$ and $A_n=v(t_n)$ for every $n\geq0$.
We first show that we can relate the valuation of $y$ to the valuations of the $t_n$ in a fundamental domain.  %
\begin{lemma}\label{lem:ValuationPCoordinateBaseCase}
    Suppose $c\leq B<qc$. Then
    \[
    A_n=q^{-n}B
    \]
    for all $n\geq 0$.
\end{lemma}

\begin{proof}
First note that $A_{n}=q^{-n}B$ for all sufficiently large $n$ since the sequence $t^{q^{n}}_{n}$ converges to $y$. 
    We now proceed by descending induction on $n$.
    Suppose that $A_n=q^{-n}B$ for some $n\geq 1$.
    Since $B<qc$, we have
    \[
    A_n=q^{-n}B\leq q^{-1}B<c.
    \]
    Thus $A_n$ lies in the region where $T^{q}$ dominates the tropicalization of $[\pi]_F$.
    Using the division relation
    \[
    [\pi]_F(t_n)=t_{n-1},
    \]
    we therefore obtain
    \[
    A_{n-1}=qA_n=q^{-(n-1)}B.
    \]
    This completes the induction step.
    Since the desired equality holds for all
    sufficiently large $n$, it follows that it
    holds for every $n\geq 0$.
\end{proof}

In particular, under the assumptions of the lemma,
we have
\[
v(t_0)=v(y)=B.
\]
We now prove a strengthening of this statement, showing that $t_{0}$ has the same initial form as $y$. 

\begin{lemma}\label{lem:InitialFormEquality}
    Suppose $c\leq B<qc$. Then
    \[
    v(t_0-y)>B.
    \]
    In particular, $t_0$ and $y$ have the same initial form.
\end{lemma}

\begin{proof}
    By the previous lemma, we have
    \[
    A_n=q^{-n}B
    \]
    for all $n\geq 0$. For $n\geq 1$, the division
    relation
    \[
    t_{n-1}=\pi t_n+t_n^q
    \]
    gives
    \[
    \frac{t_{n-1}}{t_n^q}
    =1+\pi t_n^{1-q},
    \]
    and thus 
    \[
    \begin{aligned}
    v\left(\frac{t_{n-1}}{t_n^q}-1\right)
    &=h-(q-1)A_n\\
    &=h-(q-1)q^{-n}B\\
    &\geq h-\frac{q-1}{q}B.
    \end{aligned}
    \]
    Put
    \[
    \delta=h-\frac{q-1}{q}B.
    \]
    Since $B<qc$, we have $\delta>0$.

    Raising the quotient to the power $q^{n-1}$
    preserves this lower bound on the relative error.
    Thus
    \[
    v\left(
    \frac{t_{n-1}^{q^{n-1}}}{t_n^{q^n}}-1
    \right)\geq\delta.
    \]
    Since $v(t_n^{q^n})=B$, it follows that
    \[
    v\left(
    t_{n-1}^{q^{n-1}}-t_n^{q^n}
    \right)\geq B+\delta.
    \]

    By telescoping and using the ultrametric inequality,
    we obtain
    \[
    v\left(t_0-t_n^{q^n}\right)\geq B+\delta
    \]
    for every $n\geq 1$. Taking the limit as
    $n\to\infty$ and using
    \[
    y=\lim_{N\to\infty}t_N^{q^N},
    \]
    we obtain
    \[
    v(t_0-y)\geq B+\delta>B.
    \]
\end{proof}

\begin{lemma}\label{lem:LogarithmInitialForm}
    Suppose that $c<v(z)<\infty$. Then
    \[
    v(\log_F(z)-z)>v(z).
    \]
    In particular, $\log_F(z)$ and $z$ have the same
    initial form.
\end{lemma}

\begin{proof}
    We write
    \[
    s_n=[\pi^n]_F(z).
    \]
    Since $v(z)>c$, all $s_{n}$ lie in the region of $\mathbb{D}_{C}$ where the linear term $\pi{T}$ is dominant in the tropicalization of %
     $[\pi]_F$. Consequently,
    \[
    v(s_n)=v(z)+nh.
    \]
    The logarithm is given by
    \[
    \log_F(z)=\lim_{n\to\infty}\pi^{-n}s_n.
    \]
    We write $b_n=\pi^{-n}s_n$. From the relation
    \[
    s_{n+1}=\pi s_n+s_n^q,
    \]
    we obtain
    \[
    b_{n+1}-b_n
    =\pi^{-n-1}s_n^q.
    \]
    Taking valuations gives
    \[
    \begin{aligned}
    v(b_{n+1}-b_n)
    &=qv(s_n)-(n+1)h\\
    &=qv(z)-h+n(q-1)h\\
    &\geq qv(z)-h>v(z).
    \end{aligned}
    \]
    The last inequality follows from
    $v(z)>c=h/(q-1)$.

    By telescoping and using the ultrametric inequality,
    we obtain
    \[
    v(b_N-z)\geq qv(z)-h>v(z)
    \]
    for every $N\geq 1$. Taking the limit as
    $N\to\infty$, we obtain
    \[
    v(\log_F(z)-z)\geq qv(z)-h>v(z).
    \]
\end{proof}

Combining the previous two lemmas, we obtain the
initial form of the Hodge quasi-logarithm on the
interior of the fundamental interval.

\begin{corollary}\label{cor:InitialFormQLOGBoundaryCase}
    Suppose $c<B<qc$. Then
    \[
    v(\lambda_F(Y)-y)>B.
    \]
    In particular, we have
    \[
    v(\lambda_F(Y))=B.
    \]
\end{corollary}

\begin{proof}
    By the previous lemmas, we have
    \[
    v(t_0)=B>c
    \]
    and
    \[
    v(t_0-y)>B.
    \]
    By Lemma~\ref{lem:LogarithmInitialForm} applied to $z=t_0$, we obtain
    \[
    v(\log_F(t_0)-t_0)>B.
    \]
    Since $\lambda_F(Y)=\log_F(t_0)$, we obtain
    \[
    \begin{aligned}
    v(\lambda_F(Y)-y)
    &\geq\min\{v(\log_F(t_0)-t_0),v(t_0-y)\}\\
    &>B.
    \end{aligned}
    \]
    The valuation equality follows from $v(y)=B$.
\end{proof}

We now determine the initial forms for $v(y)=B=c$.
\begin{lemma}\label{lem:InitialFormBoundaryCase}
    Suppose $B=c$. Then
    \[
    v\left(\lambda_F(Y)-y-\pi^{-1}y^q\right)>c.
    \]
    In particular, we have
    \[
    v(\lambda_F(Y))\geq c,
    \]
    with strict inequality if and only if the initial
    forms of $y$ and $\pi^{-1}y^q$ cancel.
\end{lemma}

\begin{proof}
    By the previous lemmas, we have
    \[
    v(t_0)=v(y)=c
    \]
    and
    \[
    v(t_0-y)>c.
    \]

    Since $c=h/(q-1)$, we have
    \[
    v(\pi t_0)=h+c=qc=v(t_0^q).
    \]
    Thus both monomials of $[\pi]_F$ contribute at
    the breakpoint.

    Put
    \[
    s=[\pi]_F(t_0)=\pi t_0+t_0^q.
    \]
    By the ultrametric inequality, we have
    \[
    v(s)\geq qc>c.
    \]
    If $s\neq0$, we apply Lemma~\ref{lem:LogarithmInitialForm} to $z=s$ and obtain
    \[
    v(\log_F(s)-s)>v(s)\geq qc.
    \]
    If $s=0$, the inequality $v(\log_F(s)-s)>qc$ holds trivially.

    Using the functional equation
    \[
    \log_F([\pi]_F(t_0))=\pi\log_F(t_0),
    \]
    we obtain
    \[
    \begin{aligned}
    v\left(\log_F(t_0)-t_0-\pi^{-1}t_0^q\right)
    &=v\left(\pi^{-1}(\log_F(s)-s)\right)\\
    &>qc-h\\
    &=c.
    \end{aligned}
    \]

We now show that $t_{0}$ can be replaced by $y$ in the above valuation inequality. 
    Since
    \[
    t_0^q-y^q
    =(t_0-y)\sum_{i=0}^{q-1}t_0^{q-1-i}y^i,
    \]
    and $v(t_0)=v(y)=c$, we obtain
    \[
    v(t_0^q-y^q)
    \geq v(t_0-y)+(q-1)c.
    \]
    Consequently,
    \[
    \begin{aligned}
    v\left(\pi^{-1}(t_0^q-y^q)\right)
    &\geq v(t_0-y)+(q-1)c-h\\
    &=v(t_0-y)\\
    &>c.
    \end{aligned}
    \]

    Combining these estimates and using
    $\lambda_F(Y)=\log_F(t_0)$, we obtain
    \[
    v\left(\lambda_F(Y)-y-\pi^{-1}y^q\right)>c.
    \]
    Since both $y$ and $\pi^{-1}y^q$ have valuation
    $c$, the remaining assertions follow.
\end{proof}

We now use equivariance of the formal group law to establish the initial forms of the Hodge quasi-logarithm. 

\begin{lemma}\label{lem:PropagateEquivarianceQLOG}
    Let $j\in\mathbb Z$ and $B=v(y)$, where $y$ is the perfectoid coordinate on the universal covering of the formal group $F$. 
    \begin{enumerate}
        \item Suppose $cq^j<B<cq^{j+1}$. Then
        \[
        v\left(\lambda_F(Y)-\pi^j y^{q^{-j}}\right)
        >jh+q^{-j}B.
        \]
        In particular,
        \[
        v(\lambda_F(Y))=jh+q^{-j}B.
        \]

        \item Suppose $B=cq^j$. Then
        \[
        v\left(
        \lambda_F(Y)
        -\pi^j y^{q^{-j}}
        -\pi^{j-1}y^{q^{1-j}}
        \right)>jh+c.
        \]
        In particular,
        \[
        v(\lambda_F(Y))\geq jh+c,
        \]
        with strict inequality if and only if the
        two leading terms cancel in the initial form.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Recall that the action of $\pi$ on the universal
    covering satisfies
    \[
    y([\pi]Y)=y(Y)^q
    \]
    and
    \[
    \lambda_F([\pi]Y)=\pi\lambda_F(Y).
    \]
    Since multiplication by $\pi$ is invertible on
    the universal covering, these identities extend
    to all integral powers of $\pi$.

    Put
    \[
    Y'=[\pi^{-j}]Y.
    \]
    We then have
    \[
    y(Y')=y(Y)^{q^{-j}}
    \]
    and
    \[
    \lambda_F(Y')=\pi^{-j}\lambda_F(Y).
    \]
    In particular,
    \[
    v(y(Y'))=q^{-j}B.
    \]

    Suppose first that $cq^j<B<cq^{j+1}$.
    Then
    \[
    c<v(y(Y'))<qc.
    \]
    We can therefore apply the initial-form calculation
    on the interior of the fundamental interval to
    obtain
    \[
    v(\lambda_F(Y')-y(Y'))>q^{-j}B.
    \]
    Substituting the above identities gives
    \[
    v\left(
    \pi^{-j}\lambda_F(Y)-y^{q^{-j}}
    \right)>q^{-j}B.
    \]
    Multiplying by $\pi^j$, we obtain
    \[
    v\left(
    \lambda_F(Y)-\pi^j y^{q^{-j}}
    \right)>jh+q^{-j}B.
    \]
    Since
    \[
    v(\pi^j y^{q^{-j}})=jh+q^{-j}B,
    \]
    the first assertion follows.

    Suppose now that $B=cq^j$. Then
    \[
    v(y(Y'))=c.
    \]
    Applying the initial-form calculation at the
    breakpoint gives
    \[
    v\left(
    \lambda_F(Y')-y(Y')-\pi^{-1}y(Y')^q
    \right)>c.
    \]
    Substituting the above identities, we obtain
    \[
    v\left(
    \pi^{-j}\lambda_F(Y)
    -y^{q^{-j}}
    -\pi^{-1}y^{q^{1-j}}
    \right)>c.
    \]
    Multiplying by $\pi^j$ gives
    \[
    v\left(
    \lambda_F(Y)
    -\pi^j y^{q^{-j}}
    -\pi^{j-1}y^{q^{1-j}}
    \right)>jh+c.
    \]
    Since both leading terms have valuation $jh+c$,
    the second assertion follows.
\end{proof}

\subsection{Period coordinates at CM points}

We now combine our results on tropical quasi-logarithms with the
local description of the Gross--Hopkins period map. We will compute
the valuation of a period coordinate $\psi$ associated to a CM
point $x$ in two ways. At infinite level, we use the quasi-logarithms
to evaluate its pullback
at the Shilov point $\xi_{x,m}$.
On the deformation disk, we compute the valuation of $\psi$ by determining its zeros and poles in terms of quasi-canonical lifts. The latter yields a piecewise-linear representation of $-\log(|\psi|)$ on the Berkovich open unit disk. We then compare these two results to uniquely reconstruct the location of $\eta_{x,m}$ in the local CM tree.

Let $x\in\mathcal M_{\infty,\eta,C}^{\circ}(C)$ be a CM point
with quadratic CM field $L/\Qp$, and put $z=\pi_0(x)$.
We use the Honda lift $G$ as our reference deformation, see
Definition~\ref{def:UnramifiedCMQuasiLogarithms}. We use the notation
of Definition~\ref{def:ModifiedCenteredCoordinates}.
In particular, we write $x_i=X_i(x)$ and use the same generator
$x_0$ of $V_x$ in the expressions $x_i=\alpha_i x_0$ and in the
definition of the modified centered coordinates $Y_1,Y_2$.

We identify $L$ with its image under $i_2$. Let $\sigma$ be
the nontrivial automorphism of $L/\Qp$ and let
$\iota_0\colon L\hookrightarrow C$ be the character through
which $L$ acts on $\operatorname{Lie}(G_z)_C$. We put
$\iota_1=\iota_0\circ\sigma$.

\begin{definition}[Quasi-logarithms at a ramified CM point]
\label{def:RamifiedCMQuasiLogarithms}
Suppose that $L/\Qp$ is ramified. We choose a uniformizer
$\varpi\in L$ such that $\varpi^\sigma=-\varpi$ and a
Lubin--Tate formal $\mathcal O_L$-module $F$ with coordinate
$T$ such that
\[
    [\varpi]_F(T)=\varpi T+T^p.
\]
For $i=0,1$, let $F_i$ be the base change of $F$ through
$\iota_i$, so that
\[
    [\varpi]_{F_i}(T)=\iota_i(\varpi)T+T^p.
\]
Since both embeddings induce the same map on residue fields,
the two lifts have the same special fiber $\overline F$ over $k$.
We regard $G_0$ as a formal $\mathcal O_L$-module through $i_2$.
Since $G_0$ and $\overline F$ both have height one as formal
$\mathcal O_L$-modules, we can choose an isomorphism
\[
    \rho_k\colon G_0\xrightarrow{\sim}\overline F
\]
of formal $\mathcal O_L$-modules.

We first consider both lifts over $R=\mathcal O_{K_0L}$, where
$K_0=W[1/p]$. Since the kernel of $R/pR\to k$ is nilpotent,
$\rho_k$ lifts uniquely to a quasi-isogeny
\[
    \rho_i\colon (G_0)_{R/pR}\dashrightarrow (F_i)_{R/pR}
\]
for each $i$, see \cite[Lemma~3.14]{AnschutzLT}.
Both quasi-isogenies have height zero since they reduce to
$\rho_k$. We use these framings to identify the two universal coverings
with $\widetilde G_{\eta,C}$ as in
Remark~\ref{rem:UniversalCoveringComparison}, see also
\cite[\S~2.5]{BoyarchenkoWeinstein2016}.

For $i=0,1$, let
\[
    \theta_{F_i}\colon N_C
    \longrightarrow\operatorname{Lie}(F_i)_C
\]
be the Hodge quotient associated to $(F_i,\rho_i)$.
The coordinate $T$ identifies $\operatorname{Lie}(F_i)_C$
with $C$ through $dT$. As in
Definition~\ref{def:HodgeQuasiLogarithm}, we put
\[
    \ell_i=dT\circ\theta_{F_i},
    \qquad
    \lambda_i=\lambda_{\ell_i},
    \qquad i=0,1.
\]
\end{definition}

\begin{definition}[Quasi-logarithms at an unramified CM point]
\label{def:UnramifiedCMQuasiLogarithms}
Suppose that $L/\Qp$ is unramified. We consider the Honda
formal group $H$ with coordinate $T$ and logarithm
\[
    \log_H(T)=\sum_{n\geq0}\frac{T^{p^{2n}}}{p^n}.
\]
Let $\operatorname{Fr}$ denote the endomorphism of $\overline H$
given by $T\mapsto T^p$. We choose an isomorphism
\[
    \rho_{\mathrm{can}}\colon G_0\xrightarrow{\sim}\overline H
\]
which identifies $i_2(L)$ with the unramified quadratic field
acting on the Honda model. Indeed, by the Skolem--Noether theorem
we can first choose a quasi-isogeny identifying these fields.
Since $\operatorname{Fr}$ has height one and normalizes the
latter field, we can compose with a power of $\operatorname{Fr}$
to obtain an isomorphism.

We write $z_{\mathrm{can}}$ for the point of the deformation disk
corresponding to $(H,\rho_{\mathrm{can}})$ and
$\iota_{\mathrm{can}}$ for the character through which $L$ acts
on $\operatorname{Lie}(H)_C$ under this identification. We put
\[
    \Pi=\rho_{\mathrm{can}}^{-1}\circ\operatorname{Fr}
          \circ\rho_{\mathrm{can}}\in D.
\]
This element acts on the universal covering and on $N_C$, and
satisfies
\[
    \Pi^2=p,\qquad
    \Pi a=a^\sigma\Pi,\qquad a\in L.
\]
For all CM points with the same embedding $i_2\colon L\hookrightarrow D$,
we fix the same Honda coordinate $T$, framing $\rho_{\mathrm{can}}$
and element $\Pi$.

Let $\theta_H\colon N_C\to\operatorname{Lie}(H)_C$ be the
Hodge quotient associated to $(H,\rho_{\mathrm{can}})$.
We use the coordinate $T$ to define
\[
    \ell_{0,\mathrm{can}}=dT\circ\theta_H,
    \qquad
    \ell_{1,\mathrm{can}}=p^{-1}\ell_{0,\mathrm{can}}\circ\Pi.
\]
We put $\epsilon=0$ if $\iota_0=\iota_{\mathrm{can}}$ and
$\epsilon=1$ if $\iota_0=\iota_{\mathrm{can}}\circ\sigma$.
For $i=0,1$, we define the linear forms and the corresponding
scalar quasi-logarithms by
\[
    \ell_i=\ell_{i,\mathrm{can}}\circ\Pi^\epsilon,
    \qquad
    \lambda_i=\lambda_{\ell_i}.
\]
In particular, we have $\ell_1=p^{-1}\ell_0\circ\Pi$ in both cases.
\end{definition}

\begin{remark}
We use the comparison induced by $\rho_{\mathrm{can}}$ to
identify $\widetilde G_{\eta,C}$ with $\widetilde H_{\eta,C}$,
see Remark~\ref{rem:UniversalCoveringComparison} and
\cite[\S~2.5]{BoyarchenkoWeinstein2016}.
Let $t_0(Y)$ denote the $T$-coordinate of the zeroth projection
of $Y$ under this identification.
By Lemma~\ref{lem:HodgeQuasiLogarithm1} and
\cite[Lemma~3.2.5]{ScholzeWeinstein2013}, we have
\[
    \lambda_0(Y)=\log_H(t_0(\Pi^\epsilon Y)),
    \qquad
    \lambda_1(Y)=p^{-1}\log_H(t_0(\Pi^{\epsilon+1}Y)).
\]
\end{remark}

\begin{lemma}
\label{lem:RamifiedCMEigencharacters}
\label{lem:UnramifiedCMEigencharacters}
In both the ramified and the unramified case, the linear forms
$\ell_0,\ell_1$ form a basis of $N_C^\vee$. For every $a\in L$,
we have
\[
    \lambda_i(aY)=\iota_i(a)\lambda_i(Y),
    \qquad i=0,1.
\]
For the generator $x_0$ of $V_x$, we have
\[
    \lambda_0(x_0)=0,\qquad\lambda_1(x_0)\neq0.
\]
In the unramified case, the quasi-logarithms also satisfy
\[
    \lambda_0(\Pi Y)=p\lambda_1(Y),
    \qquad
    \lambda_1(\Pi Y)=\lambda_0(Y).
\]
\end{lemma}

\begin{proof}
In the ramified case, $L$ acts on $\operatorname{Lie}(F_i)_C$
through $\iota_i$. Since $\theta_{F_i}$ is $L$-equivariant, we have
\[
    \ell_i(av)=\iota_i(a)\ell_i(v)
\]
for every $a\in L$ and $v\in N_C$. In the unramified case, we
have $\ell_{0,\mathrm{can}}(av)=\iota_{\mathrm{can}}(a)
\ell_{0,\mathrm{can}}(v)$. Since $\Pi a=a^\sigma\Pi$, we obtain
\[
\begin{aligned}
    \ell_0(av)
    &=\iota_{\mathrm{can}}(\sigma^\epsilon a)\ell_0(v)
      =\iota_0(a)\ell_0(v),\\
    \ell_1(av)
    &=p^{-1}\ell_0(a^\sigma\Pi v)
      =\iota_1(a)\ell_1(v).
\end{aligned}
\]
In either case, the two nonzero linear forms have distinct
eigencharacters and hence form a basis of $N_C^\vee$.
By the $D$-equivariance of the quasi-logarithm, we have
\[
    \lambda_i(aY)=\ell_i(a\operatorname{qlog}(Y))
    =\iota_i(a)\lambda_i(Y).
\]
In the unramified case, the identities for $\Pi$ follow from
$\ell_1=p^{-1}\ell_0\circ\Pi$ and $\Pi^2=p$.

By our choice of $\iota_0$, the Hodge quotient $\theta_{G_z}$
has target character $\iota_0$. Since the $\iota_0$-eigenspace
in $N_C^\vee$ is one-dimensional, we obtain
\[
    \Phi_\infty(x)=\Phi_0(z)=\ker(\theta_{G_z})=\ker(\ell_0),
\]
where the first equality follows from
Remark~\ref{rem:GrossHopkinsCompatibility}.
By the definition of $\Phi_\infty$, the vectors
$\operatorname{qlog}(x_1)$ and $\operatorname{qlog}(x_2)$
span this line. Since $x_0\in V_x$, we have $\lambda_0(x_0)=0$.
If $\operatorname{qlog}(x_0)=0$, then both vectors would vanish
because $x_i=\alpha_i x_0$. We conclude that
$\lambda_1(x_0)\neq0$.
\end{proof}

\begin{definition}\label{def:CMPeriodCoordinate}
Let $x$ be a CM point and let $\ell_0,\ell_1$ be
the basis of $N_C^\vee$ given in either
Definition~\ref{def:RamifiedCMQuasiLogarithms} or
Definition~\ref{def:UnramifiedCMQuasiLogarithms}.
We define the \emph{period coordinate associated to $x$}
to be the meromorphic function
\[
    \psi_x=\frac{\ell_0}{\ell_1}\circ\Phi_0
\]
on the deformation disk $\mathbb D_C$. Here
$\ell_0/\ell_1$ sends the line spanned by $v$ to
$\ell_0(v)/\ell_1(v)$. By
Remark~\ref{rem:GrossHopkinsCompatibility},
its pullback to infinite level is
\[
    \psi_{x,\infty}=\pi_0^*\psi_x
    =\frac{\ell_0}{\ell_1}\circ\Phi_\infty.
\]
In terms of the corresponding scalar quasi-logarithms
$\lambda_0,\lambda_1$, we have
\[
    \psi_{x,\infty}
    =\frac{\lambda_0(X_j)}{\lambda_1(X_j)}
\]
on the locus where $\lambda_1(X_j)\neq0$, for
$j=1,2$. The two expressions agree wherever
both are defined.
\end{definition}

\begin{lemma}\label{lem:CMPeriodParity}
Let $x$ be a CM point with unramified CM field
$L/\Qp$ and suppose that $z=\pi_0(x)$ has conductor
exponent $s$. Let $x'$ be a CM point of conductor
exponent zero with the same embedding $i_2:L\hookrightarrow D$.
Then
\[
    \psi_x=
    \begin{cases}
        \psi_{x'},&s\text{ even},\\[2pt]
        p/\psi_{x'},&s\text{ odd}.
    \end{cases}
\]
\end{lemma}

\begin{proof}
We first compare the deformation $(G_z,\rho_z)$ at $z$ with
$(H,\rho_{\mathrm{can}})$ of Definition~\ref{def:UnramifiedCMQuasiLogarithms}.
By the construction in \cite[proof of Theorem~3.2(1)]{Wewers2007}
and the transitivity in Lemma~\ref{lem:TransitiveActionCMConductorExponent},
we can choose an isogeny
\[
    f\colon H\longrightarrow G_z
\]
of degree $p^s$. On the special fiber, we obtain
an element
\[
    b=\rho_{z,k}^{-1}\circ f_k\circ\rho_{\mathrm{can},k}
    \in D^\times.
\]
Since $f$ induces an isomorphism between the rational
endomorphism algebras of $H$ and $G_z$, and both have
image $i_2(L)$ in $D$, the element $b$ normalizes
$i_2(L)$.

Since $b$ has height $s$ and $\Pi$ has height one,
we can write $b=g\Pi^s$ for some $g\in\OD^\times$.
As $\Pi$ normalizes $i_2(L)$, so does $g$.
Conjugation by $g$ acts trivially on the residue
field $\OD/\PP$, whereas the nontrivial automorphism
$\sigma$ of $L/\Qp$ acts nontrivially on
$\mathcal O_L/p\mathcal O_L\simeq\OD/\PP$.
It follows that $g$ centralizes $i_2(L)$ and hence
\[
    b i_2(a)b^{-1}=i_2(\sigma^s(a))
\]
for every $a\in L$. Since $f$ induces an isomorphism
on rational Lie algebras, we have
$\iota_0\circ\sigma^s=\iota_{\mathrm{can}}$.
The same argument at $x'$ with $s=0$ shows that its
Lie character is $\iota_{\mathrm{can}}$.

Let $\ell_0,\ell_1$ be the basis of $N_C^\vee$
associated to $x'$ in
Definition~\ref{def:UnramifiedCMQuasiLogarithms}.
For even $s$, we use the same basis for $x$.
For odd $s$, we use the basis
\[
    \ell_0\circ\Pi=p\ell_1,
    \qquad
    p^{-1}\ell_0\circ\Pi^2=\ell_0.
\]
The desired formulas now follow from
Definition~\ref{def:CMPeriodCoordinate}.
\end{proof}
\begin{lemma}\label{lem:ZerosPolesCMPeriods}
Fix a CM point $x$ and the associated embedding
$i_2\colon L\hookrightarrow D$.
The zeros of $\psi_x$ are precisely the quasi-canonical lifts
compatible with this embedding and with Lie character $\iota_0$.
Its poles are precisely those compatible with this embedding
and with Lie character $\iota_1$.
Here we include the canonical lifts as lifts of level zero.
These zeros and poles are simple, and the zero locus of
$\psi_{x,\infty}$ is the inverse image of the zero locus of
$\psi_x$ under $\pi_0$.
\end{lemma}

\begin{proof}
Put $z=\pi_0(x)$ and let $(G_z,\rho_z)$ be the
corresponding deformation. For $w\in\mathbb D_C(C)$
with deformation $(G_w,\rho_w)$, we have
\[
    \psi_x(w)=0
    \quad\Longleftrightarrow\quad
    \Phi_0(w)=\ker(\ell_0)=\Phi_0(z).
\]
By \cite[Proposition~6.1.3]{ScholzeWeinstein2013}, the two periods are equal
if and only if there exists a quasi-isogeny
\[
    \varphi\colon G_z\dashrightarrow G_w
\]
such that $\overline\varphi\circ\rho_z=\rho_w$ modulo $p$.
We use $\varphi$ to define an embedding
\[
    L\hookrightarrow\operatorname{End}^0(G_w),
    \qquad
    a\longmapsto\varphi\circ[a]_{G_z}\circ\varphi^{-1}.
\]
By the compatibility of $\varphi$ with the framings,
we recover $i_2$ upon reduction to the special fiber.
Since $\varphi$ induces an $L$-equivariant isomorphism
on rational Lie algebras, the Lie character of $G_w$
is $\iota_0$.

Under this identification, the endomorphism ring of $G_w$
is an order
\[
    \mathcal O_{L,j}=\Zp+p^j\mathcal O_L
\]
for some $j\geq0$. Thus $w$ is a quasi-canonical lift
with the specified embedding and Lie character.

Conversely, suppose that $w$ is such a quasi-canonical lift.
Its Hodge quotient
\[
    \theta_{G_w}\colon N_C
    \longrightarrow\operatorname{Lie}(G_w)_C
\]
is $L$-equivariant with target character $\iota_0$.
It therefore vanishes on the $\iota_1$-eigenline.
Since its kernel is one-dimensional, we obtain
\[
    \ker(\theta_{G_w})=\ker(\ell_0),
\]
and hence $\psi_x(w)=0$.

For the poles, we need a lift with the same embedding $i_2$
and the opposite Lie character $\iota_1$. In the ramified case
we use $(F_1,\rho_1)$ of Definition~\ref{def:RamifiedCMQuasiLogarithms}.
In the unramified case the canonical lift has character
$\iota_{\mathrm{can}}$. We choose a degree-$p$ isogeny
$f\colon H\to H_1$ to a quasi-canonical lift of conductor
exponent one, as in \cite[proof of Theorem~3.2(1)]{Wewers2007}.
We equip $H_1$ with the framing
\[
    \rho_1=\bar f\circ\rho_{\mathrm{can}}\circ\Pi^{-1},
\]
where $\bar f$ denotes reduction modulo $p$. Its height is
$1+0-1=0$. Under this framing the rational endomorphism
$f[a]_H f^{-1}$ reduces to
$\Pi i_2(a)\Pi^{-1}=i_2(a^\sigma)$, while its action on the
rational Lie algebra is through $\iota_{\mathrm{can}}(a)$.
Thus the character for the fixed embedding is
$\iota_{\mathrm{can}}\circ\sigma$. By Lemma~\ref{lem:CMPeriodParity},
we use the canonical lift if the conductor exponent of $z$ is odd
and the conductor-one lift if it is even.
In either case the Hodge kernel of the chosen lift is $\ker(\ell_1)$.
The argument for the zeros now applies with the two linear forms
interchanged.

Since the Gross--Hopkins period map is \'etale,
the pullbacks of local parameters at the two period
points have simple zeros. The assertion at infinite
level follows from the identity
$\psi_{x,\infty}=\pi_0^*\psi_x$.
\end{proof}
\subsection{Valuations of period coordinates at Shilov points}

We first express $\psi_{x,\infty}$ in the modified centered
coordinates of Definition~\ref{def:ModifiedCenteredCoordinates}.
We then use the defining inequalities of $Z_{x,m}$ to compute
its valuation at $\xi_{x,m}$.

\begin{lemma}\label{lem:CMCenteredPeriodCoordinate}
On the locus where $\lambda_1(x_0)+\lambda_1(Y_1)\neq0$,
we have
\[
    \psi_{x,\infty}
    =\frac{\lambda_0(Y_2)}
           {\lambda_1(x_0)+\lambda_1(Y_1)}.
\]
\end{lemma}

\begin{proof}
Put $U=x_0+Y_1$. By the definition of $Y_1,Y_2$, we have
$X_i=\alpha_i U+\alpha_i^\sigma Y_2$ for $i=1,2$.
By Lemma~\ref{lem:RamifiedCMEigencharacters}, we obtain
\[
    \begin{pmatrix}
        \lambda_0(X_1)&\lambda_0(X_2)\\
        \lambda_1(X_1)&\lambda_1(X_2)
    \end{pmatrix}
    =
    \begin{pmatrix}
        \lambda_0(U)&\lambda_0(Y_2)\\
        \lambda_1(Y_2)&\lambda_1(U)
    \end{pmatrix}
    \iota_0(A),
\]
where we apply $\iota_0$ to each entry of $A$. Since
$\iota_0(A)$ is invertible, the two matrices have the same
column space. By the definition of $\Phi_\infty$, this space
is a line. Wherever $\lambda_1(U)\neq0$, the second column
of the matrix on the right spans this line, so
\[
    \psi_{x,\infty}
    =\frac{\lambda_0(Y_2)}{\lambda_1(U)}
    =\frac{\lambda_0(Y_2)}{\lambda_1(x_0)+\lambda_1(Y_1)}.
\]
\end{proof}

\begin{proposition}
\label{prop:period-valuations-infinite-level}\label{lem:ramified-even-shilov-value}
Let $x$ be a CM point and let $m\geq1$. Then
\[
v_{\xi_{x,m}}(\psi_{x,\infty})=
\begin{cases}
\dfrac m4,
    &x\text{ ramified},\\[6pt]
\dfrac{m+1}{2},
    &x\text{ unramified},\quad m\text{ odd},\\[6pt]
\dfrac m2+\dfrac{p}{p+1},
    &x\text{ unramified},\quad m\text{ even}.
\end{cases}
\]
\end{proposition}

\begin{proof}
We use the same parameters as in the calculation of the
tropical quasi-logarithms. We put
\[
(q,h)=
\begin{cases}
(p,\tfrac12),&x\text{ ramified},\\
(p^2,1),&x\text{ unramified},
\end{cases}
\qquad
c=\frac{h}{q-1}.
\]
In the ramified case, we write $y(Y)$ for the perfectoid
coordinate of $Y$ under the comparison with $\widetilde{F_0}_{\eta,C}$
associated to $\rho_0$. In the unramified case, we take the
Honda coordinate of $\Pi^\epsilon Y$ under the comparison
associated to $\rho_{\mathrm{can}}$. Thus in both cases we use
the coordinate associated to $\lambda_0$. We put $b_x=v(y(x_0))$.

We explain how Proposition~\ref{pro:MainQLOGProposition} applies
to the two lifts. In the ramified case, the framings $\rho_0$
and $\rho_1$ both reduce to $\rho_k$ modulo $\varpi$.
For a given $Y$, the two comparisons therefore give the same
sequence of $\varpi$-division points modulo $\varpi$. This sequence
determines the perfectoid coordinate and all its compatible roots.

In the unramified case, the Honda group $H$ of
Definition~\ref{def:UnramifiedCMQuasiLogarithms} satisfies
$[p]_H(T)\equiv T^{p^2}\pmod p$. Hence there is a strict
Lubin--Tate isomorphism $f\colon F\to H$, where
$[p]_F(T)=pT+T^{p^2}$, see
\cite[Lemma~1.17 and Theorem~1.18]{AnschutzLT}.
We have $\log_H\circ f=\log_F$. On the tilt the change of
coordinate is given by $\bar f(T)=T+O(T^2)$. For $0<v(t)<\infty$ we
have $v(\bar f(t)-t)>v(t)$, so $t$ and $\bar f(t)$ have the
same initial form, as do their compatible roots. Thus the formulas of
Proposition~\ref{pro:MainQLOGProposition} hold in the Honda
coordinate as well.

Since $\lambda_0(x_0)=0$ and $x_0\neq0$, we must have
$b_x=cq^j$ for some $j\in\ZZ$. Put $t=y(x_0)^{q^{-j}}$ and take
$\pi=\iota_0(\varpi)$ in the ramified case and $\pi=p$ in the
unramified case. The initial forms of $\pi^jt$ and
$\pi^{j-1}t^q$ cancel for $\lambda_0(x_0)$. Thus
$\overline{t^{q-1}/\pi}=-1$.

In the ramified case, to compute $\lambda_1(x_0)$ we replace
$\pi$ by $-\pi$, so their sum becomes
$(-1)^j(\pi^jt-\pi^{j-1}t^p)$. Its initial form is that of
$2(-1)^j\pi^jt$, which is nonzero since $p>2$.
In the unramified case, $\lambda_1=p^{-1}\lambda_0\circ\Pi$
and $y(\Pi x_0)=y(x_0)^p$. Since $cq^j<pb_x<cq^{j+1}$,
we obtain $v(\lambda_1(x_0))=L(pb_x)-1$. Thus
\[
b_x=cq^j,\qquad
v(\lambda_1(x_0))=
\begin{cases}
\dfrac j2+c,&x\text{ ramified},\\[4pt]
j-1+pc,&x\text{ unramified}.
\end{cases}
\]
By Definition~\ref{def:CMWeinsteinAffinoids}, we have
\[
v_w(y(Y_1))\geq q^m b_x,\qquad
v_w(y(Y_2))\geq
\begin{cases}
q^n b_x,&m=2n,\\[2pt]
\dfrac{p+1}{2}p^n b_x,&x\text{ ramified},\quad m=2n+1,\\[4pt]
p^{2n+1}b_x,&x\text{ unramified},\quad m=2n+1
\end{cases}
\]
at every rank-one point $w\in Z_{x,m}$. Indeed, an isomorphism
of the special fibers changes the coordinate by a power series
with invertible linear coefficient and hence preserves its
valuation. In the unramified case, the additional factor
$\Pi^\epsilon$ raises the Honda coordinate to the power
$p^\epsilon$, so it multiplies the valuations on both sides
of each inequality by the same factor.

The valuation profile of $\lambda_1$ is $L(B)$ in the ramified
case and $L(pB)-1$ in the unramified case. In both cases it gives
the exact value at $B=b_x$. By the first bound and the identity
$L(q^mB)=L(B)+mh$, we have
\[
v_w(\lambda_1(Y_1))
\geq v(\lambda_1(x_0))+mh.
\]
Thus $\lambda_1(Y_1)/\lambda_1(x_0)$ has spectral norm at
most $p^{-mh}<1$. The denominator
$\lambda_1(x_0)+\lambda_1(Y_1)$ is therefore invertible
and has constant valuation $v(\lambda_1(x_0))$.
By Lemma~\ref{lem:CMCenteredPeriodCoordinate}, we obtain
\[
v_{\xi_{x,m}}(\psi_{x,\infty})
=v_{\xi_{x,m}}(\lambda_0(Y_2))-v(\lambda_1(x_0)).
\]

We write $\xi=\xi_{x,m}$ and $d=v(\lambda_1(x_0))$.
We first record the calculation at a breakpoint. Suppose that
for $Y=Y_1$ or $Y_2$ and some integer $r\geq0$, the function
$y(Y)/y(x_0)^{q^r}$ has absolute value one at $\xi$ and
transcendental reduction over $k$. Then $v_\xi(y(Y))=cq^{j+r}$ and
\[
    T=\overline{\frac{y(Y)^{q^{-(j+r)}}}{t}}
\]
is transcendental, since it is a Frobenius power or root of this
reduction. The two terms in Proposition~\ref{pro:MainQLOGProposition}
have valuation $(j+r)h+c$. We divide by $\pi^{j+r}t$ and reduce
at $\xi$ to obtain
\[
    \overline{\frac{\lambda_0(Y)}{\pi^{j+r}t}}
    =T+\overline{t^{q-1}/\pi}\,T^q=T-T^q\neq0.
\]
Thus $v_\xi(\lambda_0(Y))=(j+r)h+c$.

Suppose first that $x$ is ramified and $m=2n$. By
Corollary~\ref{cor:WeinsteinShilovPoint}, the uniqueness hypothesis
of Lemma~\ref{lem:ramified-even-transverse-reduction} holds.
That lemma gives the required absolute value and transcendence
for $Y=Y_2$ and $r=n$, since the change of coordinate above
multiplies the normalized reduction by a nonzero scalar.
The calculation of $T-T^q$ therefore gives
\[
    v_\xi(\psi_{x,\infty})=\frac{j+n}{2}+c-d=\frac m4.
\]

In the remaining cases we first determine the valuation of
$\lambda_0(Y_1)$. We will then use the rank-one condition of
Lemma~\ref{lem:CMCenteredPeriodCoordinate} to determine the
valuation of $\lambda_0(Y_2)$. We consider the function
\[
    f=\frac{y(Y_1)}{y(x_0)^{q^m}}.
\]
By the defining inequalities of $Z_{x,m}$, we have $|f|\leq 1$
on $Z_{x,m}$. Since $f(x)=0$, it suffices to find a second
point $x'\in Z_{x,m}$ at which $|f(x')|=1$. Indeed, the
reductions of $f$ at these two points will then be distinct.
We will see that this forces the reduction of $f$ at $\xi$
to be transcendental over $k$.

We look for $x'$ of the form $x\cdot(i_1(a),1)$ with
$a\in L^\times$. Since $(x_1,x_2)i_1(a)=a(x_1,x_2)$, the
centered coordinates of $x'$ are
\[
    Y_1(x')=(a-1)x_0,\qquad Y_2(x')=0.
\]
We therefore seek an element $a$ satisfying
\[
    N_{L/\Qp}(a)=1,\qquad v_L(a-1)=m.
\]
The first condition ensures that $x'$ has the same determinant
as $x$. The second gives $v(y(Y_1(x')))=q^m b_x$, so that
$x'\in Z_{x,m}$ and $|f(x')|=1$. Indeed, a unit acts on the
special fiber by a power series with invertible linear
coefficient, whereas a uniformizer multiplies the coordinate
valuation by $q$ by Remark~\ref{rem:QLOGEquivariance}.
In the unramified case conjugation by $\Pi^\epsilon$ preserves
the unit group of $\mathcal O_L$.

If $x$ is unramified, we take $\beta=p^m\theta$ with
$\theta\in\mathcal O_L^\times$ of trace zero. If $x$ is
ramified and $m$ is odd, we take $\beta=\varpi^m$.
In both cases $v_L(\beta)=m$ and $\beta^\sigma=-\beta$.
We put
\[
    a=\frac{1+\beta}{1-\beta}.
\]
Then $a^\sigma=a^{-1}$ and $a-1=2\beta/(1-\beta)$.
Since $p>2$ and $m\geq1$, both conditions hold.

By Corollary~\ref{cor:WeinsteinShilovPoint}, $\xi$ is the
unique Shilov point of $Z_{x,m}$. Thus $|f(\xi)|=1$.
As for the coordinate on the closed unit disk at its Gauss
point, we can test whether the reduction of $f$ at $\xi$
is constant by subtracting scalars. For every $b\in\mathcal O_C$
we have
\[
    |f-b|_\xi=\|f-b\|_{\mathrm{sp}}
       \geq \max\{|b|,|f(x')-b|\}=1,
\]
where we used $f(x)=0$ and $|f(x')|=1$. Hence the reduction
of $f$ at $\xi$ cannot belong to $k$. Since $k$ is algebraically
closed, this reduction is transcendental over $k$. In particular,
the two terms of least valuation cannot cancel. The breakpoint
calculation with $Y=Y_1$ and $r=m$ now gives
\[
    v_\xi(\lambda_0(Y_1))=(j+m)h+c.
\]

The matrix of centered quasi-logarithms in the proof of
Lemma~\ref{lem:CMCenteredPeriodCoordinate} has rank one.
Since $\lambda_0(x_0)=0$, its determinant gives
\[
    \lambda_0(Y_1)\lambda_1(x_0+Y_1)
    =\lambda_0(Y_2)\lambda_1(Y_2).
\]
The left side has valuation $(j+m)h+c+d$ at $\xi$.
We write $B_2=v_\xi(y(Y_2))$. By
Proposition~\ref{pro:MainQLOGProposition}, the two factors on
the right have valuations bounded below by $L(B_2)$ and
$L(pB_2)-1$ in the unramified case, and by $L(B_2)$ for both
factors in the ramified case. Since $L$ is increasing, we may
substitute the lower bound for $B_2$ obtained above. In the
unramified case this bound is $cq^{j+n}$ for $m=2n$ and
$pcq^{j+n}$ for $m=2n+1$. We use $q=p^2$ and
$L(q^iB)=ih+L(B)$, with $L(c)=c$ and $L(pc)=pc$.
In the ramified case with $m=2n+1$, we obtain
\[
    L(B_2)\geq L\left(\frac{p+1}{2}cp^{j+n}\right)
    =\frac{j+n}{2}+\frac{p+1}{2}c=d+\frac m4.
\]
We thus obtain the following lower bounds.
\[
\begin{array}{c|cc}
   &v_\xi(\lambda_0(Y_2))&v_\xi(\lambda_1(Y_2))\\ \hline
   x\text{ unramified},\ m=2n
        &j+n+c&j+n-1+pc\\
   x\text{ unramified},\ m=2n+1
        &j+n+pc&j+n+c\\
   x\text{ ramified},\ m=2n+1
        &d+m/4&d+m/4
\end{array}
\]
In each row the bounds sum to $(j+m)h+c+d$, so both are
equalities. We subtract $d$ from the first column of values
and obtain $n+1-(p-1)c=n+p/(p+1)$ and $n+1$ in the two
unramified cases, respectively, and $m/4$ in the ramified case.
\end{proof}

\subsection{The period map on the deformation disk}\label{sec:PeriodsDeformationDisk}

We now compute the valuations of the period coordinate purely on
the deformation disk. We use the description of the CM tree in
Section~\ref{sec:CMTree}, together with the description of the zeros
and poles of $\psi_x$ in Lemma~\ref{lem:ZerosPolesCMPeriods}.

Let $x$ be a CM point and suppose that $z=\pi_0(x)$ has
conductor exponent $s$. We identify $L$ with its image
under $i_2$, so that
\[
    \mathcal O_z=\mathcal O_{L,s}=\Zp+p^s\mathcal O_L.
\]
We use the integral parameter $u$ of
Definition~\ref{def:LocalCMTree}.

In the unramified case, let $x'$ be a CM point of conductor
exponent zero with the same embedding $i_2$, as in
Lemma~\ref{lem:CMPeriodParity}. We take $\pi_0(x')$ as our
origin. By Corollary~\ref{cor:CMRingOfDefinition}, this amounts
to translating $u$ by an element of $pW$.

We put
\[
    h_s=\frac{1}{e_{L,s}}=
    \begin{cases}
        \displaystyle\frac{1}{2p^s},
            &L/\Qp\text{ ramified},\quad s\geq0,\\[6pt]
        \displaystyle\frac{1}{(p+1)p^{s-1}},
            &L/\Qp\text{ unramified},\quad s\geq1.
    \end{cases}
\]
In these cases, we have $v(u_z)=h_s$ by
Section~\ref{sec:CMTree}. In the unramified case with $s=0$,
we have $z=\pi_0(x')$ and $u_z=0$. In this case we put
$h_0=1/(p+1)$.
We consider the centered open disk
\[
    \mathbb D_s
    =\{w\in\mathbb D_C^{\an}:v_w(u-u_z)>h_s\}
\]
with boundary point
\[
    \zeta_{u_z,p^{-h_s}}=\zeta_{0,p^{-h_s}}.
\]
For $j\geq0$, we write $S_j=(p^j-1)/(p-1)$, so that $S_0=0$.

\begin{lemma}\label{lem:CMPeriodOrbit}
Consider the subset
\[
    \mathcal C_s=\{w\in C_{L,s}:\psi_x(w)=0\}.
\]
Then
\[
    \mathcal C_s=\mathcal O_L^\times z
    \simeq\mathcal O_L^\times/\mathcal O_{L,s}^\times.
\]
The disk $\mathbb D_s$ contains no poles of $\psi_x$ and its
zeros are precisely the points of
\[
    \mathcal C_s^{\mathrm{in}}=\mathcal C_s\cap\mathbb D_s.
\]
Their number is
\[
    \#\mathcal C_s^{\mathrm{in}}=
    \begin{cases}
        p^s,& L/\Qp\text{ ramified},\quad s\geq0,\\
        p^{s-1},& L/\Qp\text{ unramified},\quad s\geq1,\\
        1,& L/\Qp\text{ unramified},\quad s=0.
    \end{cases}
\]
For $w\in\mathcal C_s^{\mathrm{in}}\setminus\{z\}$, the values
of $v(u_z-u_w)$ and their multiplicities are given by
\[
\begin{array}{c|c|c|c}
    L/\Qp & v(u_z-u_w) & \text{multiplicity} & \text{range}\\ \hline
    \text{ramified}
        &\dfrac{S_j}{p^s}&(p-1)p^{s-j}&1\leq j\leq s\\[6pt]
    \text{unramified}
        &\dfrac{(p+1)S_j+1}{(p+1)p^{s-1}}
        &(p-1)p^{s-j-1}&1\leq j<s .
\end{array}
\]
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:ZerosPolesCMPeriods} and
\ref{lem:TransitiveActionCMConductorExponent}, every zero or pole
of conductor exponent $s$ is of the form $gz$ for some
$g\in\OD^\times$ normalizing $L$. Since the change of framing
conjugates the embedded endomorphisms by $g$, the Lie character
at $gz$ sends $a\in L$ to $\iota_0(g^{-1}ag)$. It agrees with
$\iota_0$ precisely when $g$ centralizes $L$. The centralizer of
$L$ in $D$ is $L$ itself, so the zeros form the orbit
$\mathcal O_L^\times z$. By Lemma~\ref{lem:CMTreeStabilizer},
the stabilizer of $z$ in this group is $\mathcal O_{L,s}^\times$.

In the unramified case, every unit normalizing $L$ centralizes
it, as in the proof of Lemma~\ref{lem:CMPeriodParity}.
In the ramified case, suppose that $g$ induces $\sigma$ on $L$.
Then $g\varpi=-\varpi g$. If $g$ were congruent to a scalar
modulo $\PP$, we would have $2g\varpi\in\PP^2$, which is
impossible since $p>2$ and $\varpi\in\PP\setminus\PP^2$.
As $\mathcal O_{L,s}$ has scalar image modulo $\PP$, we have
$\ell_z(g)=0$. By Proposition~\ref{prop:KeatingProposition},
\[
    v(u_z-u_{gz})=\frac{1}{e_{L,s}}=h_s.
\]
Thus the poles of conductor exponent $s$ lie outside the
open disk. If $v(u_z)=h_s$, then every $w\in\mathbb D_s$
satisfies $v(u_w)=h_s$. The formulas in Section~\ref{sec:CMTree}
therefore exclude zeros and poles of any other conductor exponent.
At the canonical unramified center, the same conclusion follows
from $v(u_w)\leq1/(p+1)$ for every unramified CM point $w$ of
positive conductor exponent.

It remains to determine which points of the orbit lie in the
open disk. For $s=0$, the orbit consists of $z$ alone.
Suppose that $s\geq1$ and let
$g\in\mathcal O_L^\times\setminus\mathcal O_{L,s}^\times$.
We choose the largest $a<s$ for which $g\in\mathcal O_{L,a}^\times$.
Since
\[
    \PP^\ell\cap L=
    \begin{cases}
        \varpi^\ell\mathcal O_L,&L/\Qp\text{ ramified},\\
        p^{\lceil\ell/2\rceil}\mathcal O_L,
            &L/\Qp\text{ unramified},
    \end{cases}
\]
we have $\ell_z(g)=2a+1$ in the ramified case and
$\ell_z(g)=2a$ in the unramified case.
By Proposition~\ref{prop:KeatingProposition}, we obtain
\[
    v(u_z-u_{gz})
    =\frac{N_{L,s}(\ell_z(g))}{e_{L,s}}
    =
    \begin{cases}
        \dfrac{S_{a+1}}{p^s},&L/\Qp\text{ ramified},\\[6pt]
        \dfrac{(p+1)S_a+1}{(p+1)p^{s-1}},
            &L/\Qp\text{ unramified}.
    \end{cases}
\]
The number of points for a given $a$ is
\[
    [\mathcal O_{L,a}^\times:\mathcal O_{L,s}^\times]
    -[\mathcal O_{L,a+1}^\times:\mathcal O_{L,s}^\times].
\]
In the ramified case, this difference is $(p-1)p^{s-a-1}$
and all $p^s$ points of the orbit lie in $\mathbb D_s$.
We obtain the first row of the table by putting $j=a+1$.

In the unramified case, the $p^s$ points with $a=0$ satisfy
$v(u_z-u_{gz})=h_s$. Of the $(p+1)p^{s-1}$ points in the
orbit, precisely $p^{s-1}$ therefore lie in $\mathbb D_s$.
For $a\geq1$, the difference of indices is $(p-1)p^{s-a-1}$,
which gives the second row with $j=a$.
\end{proof}

\begin{proposition}
\label{prop:period-finite-product}
On $\mathbb D_s$, the period coordinate admits a factorization
\[
    \psi_x(u)
    =
    U_s(u)
    \prod_{w\in\mathcal C_s^{\mathrm{in}}}
        (u-u_w),
    \qquad
    U_s\in\mathcal O(\mathbb D_s)^\times.
\]
Moreover, $U_s$ has constant absolute value on $\mathbb D_s$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:CMPeriodOrbit}, the disk contains precisely
the indicated zeros and no poles. Since each zero is simple by
Lemma~\ref{lem:ZerosPolesCMPeriods}, the quotient of $\psi_x$
by the displayed product extends to an analytic unit $U_s$
on $\mathbb D_s$.

On every smaller closed disk centered at $z$ with radius in
$|C^\times|$, the constant coefficient of the expansion of
$U_s$ in $u-u_z$ strictly dominates the remaining terms by the
unit criterion for the Tate algebra. Thus $|U_s|$ has the
constant value $|U_s(u_z)|$ on each such disk and hence
on $\mathbb D_s$.
\end{proof}

\begin{lemma}[Normalization in the ramified case]
\label{lem:period-normalization-ramified}
Suppose that $L/\Qp$ is ramified. For the normalized
period coordinate fixed above, the unit in
Proposition~\ref{prop:period-finite-product} satisfies
\[
    v(U_s)=-\frac12
    \qquad(s\geq0).
\]
\end{lemma}

\begin{proof}
Let $\tau$ be the nontrivial automorphism of $K_0L/K_0$.
The two normalized Hodge forms $\ell_0$ and $\ell_1$ arise
from the two conjugate Lubin--Tate lifts with the same formal
coordinate. Since the framings lift the same isomorphism over
$k$ and these lifts are unique as quasi-isogenies, $\tau$
exchanges the framings as well. Thus
\[
    {}^\tau\ell_0=\ell_1,
    \qquad
    {}^\tau\ell_1=\ell_0.
\]
Since the period map and the deformation parameter $u$ are
defined over $K_0$, it follows that
\[
    {}^\tau\psi_x=\psi_x^{-1}.
\]
The Gauss seminorm at $\zeta_{0,p^{-h_s}}$ is invariant under
conjugation of the coefficients. We therefore have
\[
    v_{\zeta_{0,p^{-h_s}}}(\psi_x)
    =
    v_{\zeta_{0,p^{-h_s}}}({}^\tau\psi_x)
    =
    -v_{\zeta_{0,p^{-h_s}}}(\psi_x),
\]
so the valuation at the boundary is zero.

For $r>h_s$, the product formula gives
\[
    v_{\zeta_{u_z,p^{-r}}}(\psi_x)
    =
    v(U_s)
    +
    \sum_{w\in\mathcal C_s^{\mathrm{in}}}
        \min\{r,v(u_z-u_w)\},
\]
where we use the convention $v(0)=+\infty$.
Since every zero in $\mathcal C_s^{\mathrm{in}}$ lies strictly
inside $\mathbb D_s$, each of the $p^s$ factors contributes
$h_s$ in the limit as $r$ decreases to $h_s$.
By continuity at $\zeta_{u_z,p^{-h_s}}=\zeta_{0,p^{-h_s}}$,
we obtain
\[
    0=v(U_s)+p^s h_s=v(U_s)+\frac12,
\]
as required.
\end{proof}

\begin{lemma}[Normalization in the unramified case]
\label{lem:period-normalization-unramified}
Suppose that $L/\Qp$ is unramified. For the normalized
period coordinates fixed above, the units in
Proposition~\ref{prop:period-finite-product} satisfy
\[
    v(U_0)=0,
    \qquad
    v(U_s)=\frac{p-1}{p+1}
    \quad(s\geq1).
\]
\end{lemma}

\begin{proof}
Let $\ell_0,\ell_1$ be the basis of $N_C^\vee$ associated
to $x'$ in Definition~\ref{def:UnramifiedCMQuasiLogarithms}.
At the canonical center $\pi_0(x')$, the product formula reads
\[
    \psi_{x'}(u)=uU_0(u)
\]
on $\mathbb D_0$, and $U_0$ has constant valuation there.
We choose a classical point $w=[G_w,\rho_w]$ with
$v(u_w)=1/2$. By
\cite[Propositions~4.4(1)--(2) and~4.5(1b)]{Wewers2007},
the canonical subgroup exists, and the quotient isogeny
\[
    f\colon G_w\longrightarrow G'=G_w/H_{\mathrm{can}}
\]
has a target of deformation depth $1/2$.
We write $\overline f$ for the reduction of $f$ modulo $p$
and choose the framing $\rho'$ of $G'$ so that
\[
    \overline f\circ\rho_w=\rho'\circ\Pi.
\]
Since $f$ and $\Pi$ both have height one, $\rho'$ has height
zero. We put $w'=[G',\rho']$. The depth is independent of the
choice of framing, so $v(u_{w'})=1/2$ as well.

By functoriality of the Hodge quotient, we have
$\theta_{G'}\circ\Pi=df\circ\theta_{G_w}$.
Since $df$ is an isomorphism over $C$, we obtain
\[
    \Phi_0(w')=\Pi\Phi_0(w).
\]
Since
\[
    \ell_1=p^{-1}\ell_0\circ\Pi,
    \qquad
    \Pi^2=p,
\]
we obtain
\[
    \psi_{x'}(w')=\frac{p}{\psi_{x'}(w)}.
\]
Both points lie in $\mathbb D_0$. Since $U_0$ has constant
valuation there, we find that
\[
    \frac12+v(U_0)
    =
    v(\psi_{x'}(w'))
    =
    1-v(\psi_{x'}(w))
    =
    \frac12-v(U_0).
\]
Thus $v(U_0)=0$, and consequently
\[
    v_{\zeta_{0,p^{-h}}}(\psi_{x'})=h
    \qquad\left(h>\frac{1}{p+1}\right).
\]

We next determine the boundary value at conductor exponent
$s\geq1$. For every $j\geq1$, we put
\[
    \mathcal C_j
    =\{w\in C_{L,j}:\mathcal O_w=\mathcal O_{L,j}\},
\]
where we take the equality of orders inside $\OD$ using
the fixed embedding $i_2$. By Lemma~\ref{lem:CMPeriodParity},
all points with this embedded order have the same Lie character.
For $j=s$, this is the Lie character of $z$, so the definition
agrees with that of $\mathcal C_s$ in Lemma~\ref{lem:CMPeriodOrbit}.

By Lemmas~\ref{lem:CMPeriodParity} and
\ref{lem:ZerosPolesCMPeriods}, the divisor of $\psi_{x'}$
consists of the canonical zero together with the points of
$\mathcal C_j$ for $j\geq1$, which are zeros for even $j$ and
poles for odd $j$. By Lemma~\ref{lem:CMPeriodOrbit}, there
are $e_{L,j}=(p+1)p^{j-1}$ points in $\mathcal C_j$, each
at depth $h_j=1/e_{L,j}$ from the Gauss point.

We choose a closed disk centered at the origin whose radius lies
strictly between $p^{-h_s}$ and $p^{-h_{s+1}}$. On this disk,
the divisor consists of the canonical zero and the sets
$\mathcal C_1,\ldots,\mathcal C_s$. We divide
$\psi_{x'}$ by
\[
    u\prod_{j=1}^s\prod_{w\in\mathcal C_j}
       (u-u_w)^{(-1)^j}
\]
to obtain an analytic unit of constant absolute value.
On $\mathbb D_0$, we have $v(\psi_{x'}/u)=0$ and
each factor $u-u_w$ with $w\in\mathcal C_j$ has valuation $h_j$.
At $\zeta_{0,p^{-h_s}}$, the same factor has valuation
$\min\{h_s,h_j\}$. We therefore obtain
\[
    v_{\zeta_{0,p^{-h_s}}}(\psi_{x'})
    =
    h_s+\sum_{j=1}^{s-1}(-1)^j e_{L,j}(h_s-h_j).
\]
The terms with $j=s$ make no contribution because their depth
is exactly $h_s$. Since $e_{L,j}h_j=1$, the finite geometric
sum gives
\[
    \begin{aligned}
    v_{\zeta_{0,p^{-h_s}}}(\psi_{x'})
    &=
    (-p)^{s-1}h_s
    +\frac{1-(-1)^{s-1}}{2}\\
    &=
    \begin{cases}
        \displaystyle\frac{1}{p+1},&s\text{ odd},\\[6pt]
        \displaystyle\frac{p}{p+1},&s\text{ even}.
    \end{cases}
    \end{aligned}
\]
By Lemma~\ref{lem:CMPeriodParity}, both cases give
\[
    v_{\zeta_{0,p^{-h_s}}}(\psi_x)=\frac{p}{p+1}.
\]

Finally, the centered disk $\mathbb D_s$ contains $p^{s-1}$
zeros. In the product formula, we let $\zeta_{u_z,p^{-r}}$
approach $\zeta_{0,p^{-h_s}}$ as $r$ decreases to $h_s$.
Each zero factor then contributes $h_s$, and continuity gives
\[
    \frac{p}{p+1}=v(U_s)+p^{s-1}h_s.
\]
We conclude that
\[
    v(U_s)=\frac{p}{p+1}-\frac{1}{p+1}=\frac{p-1}{p+1},
\]
as required.
\end{proof}

\begin{corollary}
\label{cor:period-valuation-profile}
For a centered Gauss point $\zeta_{u_z,p^{-r}}$ in
$\mathbb D_s$, we write
\[
    P_s(r)=v_{\zeta_{u_z,p^{-r}}}(\psi_x).
\]
Recall that $S_j=(p^j-1)/(p-1)$. If $L/\Qp$ is ramified, then
for every $s\geq0$ and $r>h_s$ we have
\[
    P_s(r)
    =
    r-\frac12
    +
    \sum_{j=1}^{s}
        (p-1)p^{s-j}
        \min\left\{
            r,\frac{S_j}{p^s}
        \right\}.
\]
In particular, at a ramified canonical center,
\[
    P_0(r)=r-\frac12
    \qquad\left(r>\frac12\right).
\]

If $L/\Qp$ is unramified and $s\geq1$, then for $r>h_s$ we have
\[
    P_s(r)
    =
    r+\frac{p-1}{p+1}
    +
    \sum_{j=1}^{s-1}
        (p-1)p^{s-j-1}
        \min\left\{
            r,
            \frac{(p+1)S_j+1}{(p+1)p^{s-1}}
        \right\}.
\]
At the unramified canonical center, the formula is
\[
    P_0(r)=r
    \qquad\left(r>\frac{1}{p+1}\right).
\]

These functions are continuous, strictly increasing and
unbounded on the indicated intervals. They extend continuously
to the boundary, with
\[
    P_s(h_s)=
    \begin{cases}
        0,& L/\Qp\text{ ramified},\quad s\geq0,\\[2pt]
        \displaystyle\frac{p}{p+1},
            & L/\Qp\text{ unramified},\quad s\geq1,\\[6pt]
        \displaystyle\frac{1}{p+1},
            & L/\Qp\text{ unramified},\quad s=0.
    \end{cases}
\]
After the last breakpoint, each profile has slope one.
\end{corollary}

\begin{proof}
At $\zeta_{u_z,p^{-r}}$, every linear factor in
Proposition~\ref{prop:period-finite-product} satisfies
\[
    v_{\zeta_{u_z,p^{-r}}}(u-u_w)
    =
    \min\{r,v(u_z-u_w)\}.
\]
The factor corresponding to the center contributes $r$.
For the remaining factors, we substitute the distances and
multiplicities of Lemma~\ref{lem:CMPeriodOrbit}. Together with
the values of $v(U_s)$ in Lemmas~\ref{lem:period-normalization-ramified}
and~\ref{lem:period-normalization-unramified}, this gives the
stated formulas.

Each summand involving a minimum is continuous and nondecreasing,
while the initial term $r$ is strictly increasing. This proves
continuity and strict increase. Once $r$ exceeds all the displayed
distance depths, every minimum is constant, so the profile has
slope one and tends to $+\infty$. The boundary values are those
computed in the two normalization lemmas.
\end{proof}

\subsection{Projection of the Shilov points}
\label{sec:projection-shilov-cm-tree}

We now determine the locations of the points $\eta_{x,m}$
in the local CM tree. To this end, we combine the period
valuations at infinite level in
Proposition~\ref{prop:period-valuations-infinite-level}
with the valuation profiles on the deformation disk in
Corollary~\ref{cor:period-valuation-profile}.
Throughout this section, we assume that $p>3$ and
normalize the valuation by $v(p)=1$.

\begin{theorem}
\label{thm:projection-shilov-cm-tree}
Let $x\in\mathcal M_{\infty,\eta,C}^{\circ}(C)$ be a CM
point with CM field $L/\Qp$. Put $z=\pi_0(x)$ and suppose
that $z\in C_{L,s}$. For every $\ell\in\Lambda_{L,s}$,
we put
\[
    d_{s,\ell}=\frac{N_{L,s}(\ell)}{e_{L,s}}.
\]
By Propositions~\ref{prop:KeatingProposition}
and~\ref{pro:BranchesCMTree}, the branch points of
$\mathcal T_{L,s}$ on the ray $\mathcal T_z$ are
precisely the points
\[
    \zeta_{u_z,p^{-d_{s,\ell}}},
    \qquad \ell\in\Lambda_{L,s}.
\]
For every $m\geq1$, we have
\[
    \eta_{x,m}=\zeta_{u_z,p^{-r_{s,m}}},
\]
where the depth $r_{s,m}$ is given as follows.

\begin{enumerate}
\item Suppose that $L/\Qp$ is unramified. Then
\[
    r_{s,m}
    =
    \begin{cases}
        d_{s,m},
            &m\text{ odd or }m<2s,\\[6pt]
        \displaystyle
        \frac{d_{s,m-1}+p\,d_{s,m+1}}{p+1},
            &m\text{ even and }m\geq2s.
    \end{cases}
\]
Thus every positive odd linking level and every positive
linking level below $2s$ projects to a branch point of
the CM tree.

For an even linking level $m=2n$ with $1\leq n<s$,
the projected point is a branch point and is the
midpoint between the neighboring odd-level vertices.
More precisely, we have
\[
    r_{s,2n}-r_{s,2n-1}
    =r_{s,2n+1}-r_{s,2n}
    =\frac{p^n}{(p+1)p^{s-1}}.
\]
For an even linking level $m=2n\geq2s$, with $n\geq1$,
the projected point lies in the interior of the edge
between the neighboring odd-level vertices, and
\[
    r_{s,2n}-r_{s,2n-1}=\frac{p}{p+1},
    \qquad
    r_{s,2n+1}-r_{s,2n}=\frac{1}{p+1}.
\]
It therefore divides this edge in the ratio $p:1$,
measured from the shallower vertex toward the deeper
vertex.

In particular, at an unramified canonical lift, where
$s=0$ and $u_z=0$, we have
\[
    r_{0,2n+1}=n+1\quad(n\geq0),
    \qquad
    r_{0,2n}=n+\frac{p}{p+1}\quad(n\geq1).
\]

\item Suppose that $L/\Qp$ is ramified. Then
\[
    r_{s,m}
    =
    \begin{cases}
        d_{s,\ell},
            &m=2\ell\geq2,\\[6pt]
        \displaystyle
        \frac{d_{s,\ell}+d_{s,\ell+1}}{2},
            &m=2\ell+1\geq1.
    \end{cases}
\]
Thus every positive even linking level projects to a
branch point of the CM tree, and every odd linking
level projects to the midpoint of the edge between
the neighboring branch points. More precisely, we have
\[
    r_{s,2\ell+1}-d_{s,\ell}
    =d_{s,\ell+1}-r_{s,2\ell+1}
    =\frac{1}{4p^{\max\{s-\lceil\ell/2\rceil,0\}}}.
\]
In particular, at a ramified canonical lift, we have
\[
    r_{0,m}=\frac{m+2}{4}
    \qquad(m\geq1).
\]
\end{enumerate}
All lengths are measured in the deformation disk,
with $v(p)=1$.
\end{theorem}

\begin{proof}
Write $\xi=\xi_{x,m}$ and $\eta=\eta_{x,m}$.
Since $x\in Z_{x,m}$ and $\xi$ is its unique Shilov
point, we have
\[
    |u-b|_\eta
    =\bigl\|(u-b)\circ\pi_0\bigr\|_{\mathrm{sp}}
    \geq |u_z-b|
\]
for every $b\in C$. Put $R=|u-u_z|_\eta$.
By the ultrametric inequality, we have
\[
    R\leq\max\{|u-b|_\eta,|u_z-b|\}
    =|u-b|_\eta.
\]
Another application of the ultrametric inequality
now gives
\[
    |u-b|_\eta=\max\{R,|u_z-b|\}.
\]
Since every polynomial over $C$ factors into linear
factors, we conclude that
\[
    \eta=\zeta_{u_z,R}.
\]

By Proposition~\ref{prop:period-valuations-infinite-level},
we have
\[
    v_\xi(\psi_{x,\infty})
    =
    \begin{cases}
        n+1,
            &L/\Qp\text{ unramified},\quad m=2n+1,\\[4pt]
        \displaystyle n+\frac{p}{p+1},
            &L/\Qp\text{ unramified},\quad m=2n\geq2,\\[6pt]
        \displaystyle\frac{m}{4},
            &L/\Qp\text{ ramified},\quad m\geq1.
    \end{cases}
\]
These valuations are finite. In particular, $R\neq0$,
since otherwise $\eta=z$ and $\psi_x(z)=0$.
Moreover, $R<1$ since the image lies in the open
deformation disk. We write $R=p^{-r}$ with $r>0$.

We first show that $r>h_s$, so that we can apply
Corollary~\ref{cor:period-valuation-profile}.
Since the spectral norm of the affinoid algebra of
$Z_{x,m}$ is multiplicative, this algebra has no
nontrivial idempotents. Its Berkovich spectrum is
therefore connected by
\cite[Theorem~7.4.1]{Berkovich1990}.
In particular, its image under $\pi_0$ contains
the entire segment from $z$ to $\eta$.

By the proof of
Proposition~\ref{prop:period-valuations-infinite-level},
the function $\psi_{x,\infty}$ is analytic on
$Z_{x,m}$. Since $\xi$ is its unique Shilov point
and $\psi_{x,\infty}=\pi_0^*\psi_x$, we have
\[
    v_{\pi_0(w)}(\psi_x)
    =v_w(\psi_{x,\infty})
    \geq v_\xi(\psi_{x,\infty})
    >P_s(h_s)
\]
for every rank-one point $w\in Z_{x,m}$.
Here the last inequality follows from the displayed
period valuations and the boundary values in
Corollary~\ref{cor:period-valuation-profile}.
Thus the segment from $z$ to $\eta$ cannot contain
the boundary point $\zeta_{u_z,p^{-h_s}}$ of
$\mathbb D_s$. We conclude that $r>h_s$.

We can now apply
Corollary~\ref{cor:period-valuation-profile}
to obtain
\[
    P_s(r)
    =v_\eta(\psi_x)
    =v_\xi(\psi_{x,\infty}).
\]
Since $P_s$ is strictly increasing, this determines
$r$ uniquely.

Suppose first that $L/\Qp$ is unramified and that
$s\geq1$. By Proposition~\ref{prop:KeatingProposition},
we have
\[
    d_{s,2n}-d_{s,2n-1}
    =d_{s,2n+1}-d_{s,2n}
    =\frac{p^n}{e_{L,s}}
    \qquad(1\leq n<s),
\]
and
\[
    d_{s,1}-d_{s,0}=\frac{1}{e_{L,s}}.
\]
On the other hand, the breakpoints of $P_s$ in
the interval $(h_s,\infty)$ are precisely the
depths $d_{s,2n}$ for $1\leq n<s$.
By Corollary~\ref{cor:period-valuation-profile},
the slopes on the intervals
\[
    (d_{s,2n-1},d_{s,2n})
    \qquad\text{and}\qquad
    (d_{s,2n},d_{s,2n+1})
\]
are $p^{s-n}$ and $p^{s-n-1}$, respectively.
The latter formula also holds for $n=0$.

Since $e_{L,s}=(p+1)p^{s-1}$, we obtain
\[
\begin{aligned}
    P_s(d_{s,2n})-P_s(d_{s,2n-1})
    &=\frac{p}{p+1}
        &&(1\leq n<s),\\[4pt]
    P_s(d_{s,2n+1})-P_s(d_{s,2n})
    &=\frac{1}{p+1}
        &&(0\leq n<s).
\end{aligned}
\]
We have $d_{s,0}=h_s$ and
$P_s(h_s)=p/(p+1)$. For $n\geq s$, the successive
odd-level depths satisfy
\[
    d_{s,2n+1}-d_{s,2n-1}=1,
\]
and the profile has slope one on each of these
intervals. We conclude that
\[
    P_s(d_{s,2n+1})=n+1
    \qquad(n\geq0)
\]
and
\[
    P_s(d_{s,2n})=n+\frac{p}{p+1}
    \qquad(0\leq n<s).
\]
These values agree with the period valuations at
infinite level, so $r_{s,m}=d_{s,m}$ whenever
$m$ is odd or $1\leq m<2s$.
In particular, for $1\leq n<s$, the point
$\eta_{x,2n}$ is the midpoint between
$\eta_{x,2n-1}$ and $\eta_{x,2n+1}$.

For $m=2n\geq2s$, with $n\geq1$, the neighboring
odd-level vertices have period valuations $n$
and $n+1$. Since the profile has slope one on
the edge between them, we obtain
\[
    r_{s,2n}
    =d_{s,2n-1}+\frac{p}{p+1}
    =\frac{d_{s,2n-1}+p\,d_{s,2n+1}}{p+1}.
\]
This proves the asserted subdivision of the edge
in the ratio $p:1$.

If $s=0$, we have $P_0(r)=r$ for $r>1/(p+1)$
by Corollary~\ref{cor:period-valuation-profile}.
We thus obtain directly
\[
    r_{0,2n+1}=n+1,
    \qquad
    r_{0,2n}=n+\frac{p}{p+1}
\]
for the indicated ranges of $n$. Since
$d_{0,2n+1}=n+1$, these formulas also give the
asserted subdivision in this case.

Finally, suppose that $L/\Qp$ is ramified.
For every $\ell\geq0$, put
\[
    a=\max\{s-\lceil\ell/2\rceil,0\}.
\]
By Proposition~\ref{prop:KeatingProposition},
we have
\[
    d_{s,\ell+1}-d_{s,\ell}=\frac{1}{2p^a}.
\]
The breakpoints of $P_s$ in $(h_s,\infty)$ are
precisely the depths $d_{s,2j-1}$ for
$1\leq j\leq s$. By
Corollary~\ref{cor:period-valuation-profile},
the slope of $P_s$ on the interval
$(d_{s,\ell},d_{s,\ell+1})$ is $p^a$.
We therefore obtain
\[
    P_s(d_{s,\ell+1})-P_s(d_{s,\ell})
    =\frac12.
\]
Since $d_{s,0}=h_s$ and $P_s(h_s)=0$, we conclude
that
\[
    P_s(d_{s,\ell})=\frac{\ell}{2}
    \qquad(\ell\geq0).
\]

If $m=2\ell\geq2$, then
\[
    P_s(r)=\frac{\ell}{2}=P_s(d_{s,\ell}),
\]
so $r=d_{s,\ell}$ and $\eta_{x,m}$ is a branch
point of the CM tree. If $m=2\ell+1$, then
\[
    P_s(r)
    =\frac{2\ell+1}{4}
    =\frac12\left(
        P_s(d_{s,\ell})+P_s(d_{s,\ell+1})
    \right).
\]
Since $P_s$ is affine and strictly increasing on
this interval, we have
\[
    r=\frac{d_{s,\ell}+d_{s,\ell+1}}{2}.
\]
The formula for $d_{s,\ell+1}-d_{s,\ell}$ now
gives the stated distances from the endpoints.

By the description of the canonical line segment
in Section~\ref{sec:CMTree} and
Lemma~\ref{lem:LocalCMRamifiedSeparation}, the
open edges considered above contain no additional
branch points arising from other CM fields or
conductor exponents. They are therefore also
open edges of the full CM tree.

When $s=0$, we have $d_{0,\ell}=(\ell+1)/2$.
We substitute this into the even and odd formulas
to obtain $r_{0,m}=(m+2)/4$ for every $m\geq1$,
as required.
\end{proof}

For example, if $p=5$, $L/\Qp$ is unramified and $s=2$, then
\[
    P_2(r)=r+\frac23+4\min\left\{r,\frac7{30}\right\}
    \qquad\left(r>\frac1{30}\right).
\]
Figure~\ref{fig:projected-cm-ray} shows this profile above the
projections of the first five positive linking levels, as computed
in Theorem~\ref{thm:projection-shilov-cm-tree}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.29cm,y=.255cm,font=\small,line cap=round]
    \draw[->,thick] (-1,0) -- (43,0) node[right] {$z$};
    \foreach \xx/\yy/\mm/\dd in
        {0/4/1/2,5/9/2/7,10/10/3/12,35/15/4/37,40/16/5/42}{
        \draw[Ocolor,densely dashed] (\xx,.3) -- (\xx,\yy);
        \node at (\xx,-1.35) {$\mm$};
        \node at (\xx,-3.4) {$\frac{\dd}{30}$};
    }
    \node[anchor=east] at (-2,-1.35) {$m$};
    \node[anchor=east] at (-2,-3.4) {$r_{2,m}$};
    \foreach \xx in {0,5,10,40}{
        \fill[Ucolor] (\xx,0) circle[radius=2.6pt];
    }
    \draw[thick,Ucolor,fill=white] (35,0) circle[radius=2.6pt];
    \draw[->,>=stealth,Ucolor,very thick] (0,4) -- (5,9) -- (43.5,16.7);
    \foreach \xx/\yy in {0/4,5/9,10/10,35/15,40/16}{
        \fill[Ucolor] (\xx,\yy) circle[radius=1.8pt];
    }
    \node[anchor=east] at (-2,4) {$P_2(r)$};
    \node[above left] at (0,4) {$1$};
    \node[above] at (5,9) {$\frac{11}{6}$};
    \node[above] at (10,10) {$2$};
    \node[above] at (35,15) {$\frac{17}{6}$};
    \node[above] at (40,16) {$3$};
    \node[anchor=east] at (1.6,7.7) {slope $5$};
    \node[above] at (22.5,12.5) {slope $1$};
\end{tikzpicture}
\caption{The unramified CM ray for $p=5$ and conductor exponent
$s=2$. The filled points on the ray are branch points. These
include all odd levels and level $2$, the midpoint between
levels $1$ and $3$. The slope of $P_2$ changes from $5$ to
$1$ at $r_{2,2}=7/30$ and remains $1$ thereafter. Level $4$
divides the edge from level $3$ to level $5$ in the ratio $5:1$.}
\label{fig:projected-cm-ray}
\end{figure}

\begin{remark}\label{rem:projection-zero}
For linking level $m=0$, the points $\eta_{x,0}$
lie on the canonical line segment
$\mathcal T_{\mathrm{can}}$. More precisely, if
$z=\pi_0(x)\in C_{L,s}$, then
\[
    \eta_{x,0}=\zeta_{0,p^{-r_{s,0}}},
    \qquad
    r_{s,0}=
    \begin{cases}
        \displaystyle\frac{p^{1-s}}{p+1},
            &L/\Qp\text{ unramified},\\[6pt]
        \displaystyle\frac{1}{2p^s},
            &L/\Qp\text{ ramified}.
    \end{cases}
\]
These formulas follow from the description of
the canonical supersingular tree in
\cite[Definition~3.15 and Lemmas~3.41 and~3.46]{Hel24},
where the lengths are measured on the $j$-line
and include the factor $b(j)$.

For a fixed lattice chain, the two ramified quadratic extensions
give rise to the same affinoid at linking level zero by
\eqref{eq:common-ramified-box}, and hence to the same Shilov point.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:MainTheorem}}\label{sec:main-proof}

\begin{proof}
We choose a sufficiently divisible level $N=p^aM$ with $p\nmid M$
such that $X(N)$ dominates $X_\Gamma$. We write $G$ for the Galois
group of $X(N)\to X(1)$ and $H\subseteq G$ for the subgroup
corresponding to $X_\Gamma$.

By \cite[\S\S6--7]{WS16}, we obtain a semistable model of $X(N)$
whose vertices are the Igusa vertices and the images of the Shilov
points $\xi_{x,m}$. Theorem~\ref{thm:projection-shilov-cm-tree} and
Remark~\ref{rem:projection-zero} determine the projections of the
latter onto $X(1)^{\an}$. We denote the tree spanned by the images
of all these vertices by $T$. Its metric structure is determined by
Section~\ref{sec:CMTree}.

As in the proof of \cite[Theorem~3.52]{Hel24}, the inverse image
of $T$ in $X_\Gamma^{\an}$ is a skeleton of a semistable model of
$X_\Gamma$. The decomposition group $D_e$ of a lift of an edge $e$
of $T$ is determined by the linking orders as in \cite[\S3.7]{Hel24}.
By \cite[Theorem~2.17]{Hel24}, the length of an edge $e'$ above $e$
corresponding to $D_egH\in D_e\backslash G/H$ is
\[
    \ell(e')=\frac{\ell(e)}{[D_e:D_e\cap gHg^{-1}]}.\qedhere
\]
\end{proof}

\section{The dual intersection graph for \texorpdfstring{$X_{0}(N)$}{X0(N)}}\label{sec:GraphForX0N}

In this section, we apply the methods from the previous sections to explicitly find the weighted or polarized metric graphs associated to the modular curves $X_{0}(N)$ over $\Cp$, for $p$ not equal to $2$ or $3$. The main group-theoretic computations using \cite{WS16} are given in \cite[\S\S4.1--4.7]{DHMgraphs}. We use these graphs in the next section to find the asymptotics of the stable Faltings height and the self-intersection of the Arakelov canonical divisor.

\begin{remark}
    Throughout the remainder of this paper, we write $N=p^{n}M$, where $M$ is not divisible by $p$. We assume that $p\notin\{2,3\}$. 
\end{remark}

\subsection{A deformation retract of \texorpdfstring{$X_{0}(N)$}{X0(N)}}

We start by recalling the deformation retract of $X_{0}(N)^{\an}/\Cp$ studied in \cite{Hel24}. This will form the base graph to which we attach auxiliary CM graphs.  
\begin{definition}\label{def:x0-stack-index}
    Let $\mathcal{T}_{can,M}\subset X_{0}(M)^{\an}$ be the canonical tree of $X_{0}(M)^{\an}$. For a geometric supersingular point $P=(\overline E,\overline H_M)$ of $X_0(M)$ in characteristic $p$, put
    \[
        a_P=\frac{|\Aut(\overline E,\overline H_M)|}{2}\in\{1,2,3\}.
    \]
    The length of the line segment corresponding to $P$ is $a_{P}\cdot p/(p+1)$. We call such a line segment a line segment of automorphism type $a_{P}$. %
\end{definition}
\begin{remark}
    For most supersingular points $P$, we will have $a_{P}=1$. For instance, this is the case whenever the $j$-invariants of the corresponding elliptic curves do not reduce to $0$ or $1728$. %
\end{remark}

\begin{definition}
    Suppose that $n\geq1$. We denote the two ordinary vertices corresponding to the cusps $0$ and $\infty$ by $c_0$ and $c_\infty$, respectively. We call the path between $c_0$ and $c_\infty$ over $P$ the \emph{canonical path} and denote it by $e_{can}$. Its automorphism type is $a_P$.

    We use the double coset representatives of \cite[\S4.2, Table~2]{Hel24}, as in \cite[\S4.2]{DHMgraphs}. The vertices $c_0$ and $c_\infty$ correspond to $[0:1]$ and $[1:0]$, respectively.

    We write $d_i=p^{1-i}/(p+1)$ for $i\geq0$. The canonical path folds over the supersingular line segment at the vertex $\sigma_{0,U}$ of framed depth $d_0$. On the segment from $\sigma_{0,U}$ to $c_\infty$, we denote the vertex above depth $d_k$ by $\sigma_{k,U}$ for $1\leq k<n$. Similarly, we denote the vertex between $\sigma_{k,U}$ and $\sigma_{k+1,U}$ above depth
    \[
        \frac{d_k+d_{k+1}}{2}=\frac{1}{2p^k}
    \]
    by $\sigma_{k,R}$ for $1\leq k\leq n-2$. When we wish to specify $P$, we write $\sigma_{k,U,P}$ and $\sigma_{k,R,P}$.

    For the choice of CM points $x_k$ of conductor exponent $k$ in \cite[\S\S2.3 and 4.3]{DHMgraphs}, the image of the Shilov point $\xi_{x_k,0}$ in $X_0(N)^{\an}$ is $\sigma_{k,U}$ in the unramified case and $\sigma_{k,R}$ in the ramified case.
\end{definition}

\begin{remark}
    The metric structure on $e_{\mathrm{can}}$, together with the exact locations of the $\sigma_{k,R}$ and $\sigma_{k,U}$, can be recovered from the formulas in \cite[\S4]{Hel24}.
\end{remark}

By \cite[Theorem~4.1]{DHMgraphs}, we only have to attach trees to the $\sigma_{k,R}$ and $\sigma_{k,U}$ on $e_{can}$. The other ordinary components are the Igusa curves coming from the Katz--Mazur model.

\subsection{The ramified attaching graphs}\label{sec:x0-ramified-graphs}

We now describe which graph to attach to $\sigma_{k,R}$ for every $k$ and $n$. The curve for $\sigma_{k,R}$ has genus $0$ for all $k$ and $n$. 
For $1\leq k\leq n-2$, put
\[
 h_R=h_{R,k}=\min(k,n-k-1).
\]
We will only attach a non-trivial graph at the $\sigma_{k,R}$ for $k$ satisfying $1\leq k\leq{n-2}$.  
We start with $2(p+1)/a_P$ branches. There are $(p+1)/a_P$ for each ramified quadratic field type. More specifically, these are $\mathbb{Q}_p(\sqrt{-p})$ and $\mathbb{Q}_p(\sqrt{-up})$, where $u\in\ZZ$ is not a square mod $p$. For each of the two fields, the projection $X_0(N)\to X_0(M)$ induces a bijection between the initial tangent directions of these branches at $\sigma_{k,R}$ and the corresponding level-zero CM directions, see \cite[\S\S4.5--4.6]{DHMgraphs}. The two sets of CM directions are disjoint by Lemma~\ref{lem:LocalCMRamifiedSeparation}.

The basic idea now is to alternate between a curve of genus $(p-1)/2$ and a curve of genus zero. The first curve attaching to each of the $2(p+1)/a_P$ branches emanating from $\sigma_{k,R}$ has genus $(p-1)/2$. These are the images of the points $\xi_{x,1}$ at linking level $1$. After each Shilov point $\xi_{x,m}$ of depth $m<2h_R-1$, we split the given branch into \emph{new forward branches}. The Shilov point at the end of the branch will be $\xi_{x,m+1}$. The last column of the following table applies only when $m<2h_R-1$. 

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Depth & Range & Total vertices & Genus & New forward branches\\
\midrule
$2s+1$ & $0\leq s\leq h_R-1$ & $\frac{2(p+1)}{a_P}p^{2s}$ & $(p-1)/2$ & $p$\\[3pt]
$2s+2$ & $0\leq s\leq h_R-2$ & $\frac{2(p+1)}{a_P}p^{2s+1}$ & $0$ & $p$\\
\bottomrule
\end{tabular}
\end{center}
The last relevant depth for us is $2s+1$ with $s=h_{R}-1$. After this, there are no further branches. The third column in the table above gives the total number of vertices at the given depth.

\subsection{The unramified attaching graphs}\label{sec:x0-unramified-graphs}

In the unramified case, we attach a graph to every $\sigma_{k,U}$ for suitable $k$. For $1\leq k\leq n-1$, put
\[
 h_{U,k}=\min(k,n-k).
\]
The component at $\sigma_{k,U}$ has genus $(p+1)/(2a_P)-1$ for $k$ satisfying $1\leq k\leq n-1$. If $k>n-1$, then its genus is zero. If $h_{U,k}=1$, then we do not attach any additional branches. If $h_{U,k}\geq2$, we start by adding $(p+1)/a_P$ initial branches. The projection $X_0(N)\to X_0(M)$ induces a bijection between the initial tangent directions of these branches at $\sigma_{k,U}$ and the unramified level-zero CM directions in the supersingular residue disk of $X_0(M)$, see \cite[\S\S4.4 and 4.6]{DHMgraphs}. For a given $k$ and $n$, we now attach new branches according to the pattern in the following table. %
Here the linking depth $m$ satisfies $1\leq m \leq h_{U,k}-1$. We only add the forward branches when $m<h_{U,k}-1$. 
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Depth $m$ & Total vertices & Genus of each & New forward branches\\
\midrule
Odd & $\frac{p+1}{a_P}p^{2m-2}$ & $p(p-1)/2$ & $p^3$\\[3pt]
Even & $\frac{p+1}{a_P}p^{2m-1}$ & $(p-1)/2$ & $p$\\
\bottomrule
\end{tabular}
\end{center}

The branches map to the CM tree as follows, see \cite[\S\S4.4 and 4.6]{DHMgraphs}. If $m$ is odd, then the $p^3$ forward branches group as $p$ branches for each of the $p^2$ CM directions.

Similarly, if $m$ is even, then we obtain $p$ new forward branches, but they all map to one CM branch. Indeed, in the notation of \cite[\S4.4]{DHMgraphs}, these branches admit representatives $(0,\gamma)$, where $\operatorname{Tr}(\gamma)=0$. After forgetting the cyclic subgroup, the lower unipotent matrices with lower left entry in $p^m\ZZ_p$ act transitively on these representatives. Since there are $p$ CM branches at this depth, we thus obtain a \emph{distinguished CM branch}.

\subsection{The expansion factors and edge lengths}\label{sec:x0-expansion-factors}

We now discuss the edge lengths for the graphs we introduced above. For a vertex of depth $m$ corresponding to a Shilov point $\xi_{x,m}$, we write $e_{k,m}$ for the unique edge that connects to a vertex of lower depth, for $m\geq{1}$. Let $\pi\colon X_0(p^nM)^{\an}\to X(1)^{\an}$ be the forgetful map. The expansion factor $E_{k,m}$ is defined by
\[
\ell\bigl(\pi(e_{k,m})\bigr)=E_{k,m}\ell(e_{k,m}).
\]
These expansion factors are given by the following table. We have also added the corresponding edge length in $X_{0}(p^{n}M)$.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Attachment and depth & $E_{k,m}$ & $\ell(e_{k,m})$ on $X_0(p^nM)$\\
\midrule
Unramified, $m$ & $p^{n-k-m}$ & $\displaystyle\frac{p^{m+\lfloor m/2\rfloor-n+1}}{p+1}$\\[7pt]
Ramified, $2s+1$ & $p^{n-k-s-1}$ & $\displaystyle\frac{p^{s+\lceil s/2\rceil-n+1}}4$\\[7pt]
Ramified, $2s+2$ & $p^{n-k-s-2}$ & $\displaystyle\frac{p^{s+\lceil s/2\rceil-n+2}}4$\\
\bottomrule
\end{tabular}
\end{center}
The lengths of these attached edges are independent of $k$ and $a_P$. The lengths in the pruned skeleton above $P$ are multiplied by $a_P$.

\begin{remark}
    As in \cite[Theorem~2.17]{Hel24}, we obtain the edge lengths in the table by dividing the corresponding edge lengths in $X(1)^{\an}$, computed using Theorem~\ref{thm:projection-shilov-cm-tree} and Remark~\ref{rem:projection-zero}, by the expansion factors computed in \cite[(4.4) and \S4.6]{DHMgraphs} for the map to $X_0(M)$. The map $X_0(M)\to X(1)$ has expansion factor one on the attached edges by the proof of \cite[Theorem~3.52, p.~34]{Hel24}, see also Remark~\ref{rem:StackyCMTree}.
\end{remark}

\subsection{Two examples}

We now give two examples that go beyond the graphs in the current literature. Namely, we treat $p=37$ and $n=5,6$. In the figures we write $U_k=\sigma_{k,U}$ and $R_k=\sigma_{k,R}$. The gray vertices are the ordinary components and AS stands for Artin--Schreier. 

\begin{example}
    We give the dual intersection graph of the stable models of $X_{0}(37^{n})$ for $n=5$ here. The graphs will map down to the ones known by Tsushima, Coleman-McMurdy, Edixhoven and Deligne-Rapoport.

    We start with a general remark. We have $3$ supersingular $j$-invariants, and these are not equal to $0$ or $1728$. We thus have to glue $3$ copies of the same graph at the ten corresponding ordinary vertices determined by the Katz--Mazur model. We will only focus on the model over one supersingular $j$-invariant, since the behavior is the same for all $3$.    

    We now focus on the case where $n=5$. On the ramified side, we have $h_{R,1}=1$, $h_{R,2}=2$ and $h_{R,3}=1$. The CM graphs will thus branch up to depth $1$ for the two outer points $\sigma_{1,R}$ and $\sigma_{3,R}$, and up to depth $2h_{R,2}-1=3$ for the inner point $\sigma_{2,R}$. Similarly, we have $h_{U,1}=1$, $h_{U,2}=2$, $h_{U,3}=2$, $h_{U,4}=1$. In the unramified case, there is branching up to depth $0$ when $h_{U,i}=1$, and branching up to depth $1$ when $h_{U,i}=2$. 

    The graph is now as in Figure \ref{fig:GraphForp37n5}. 
    Calculating its genus, we find $g=5{,}933{,}474$.
    \begin{figure}[htbp]
    \centering
    \resizebox{\linewidth}{!}{%
    \begin{tikzpicture}[x=1.75cm,y=1.5cm,
  every node/.style={align=center,font=\small},
  vertex/.style={draw,rounded corners=2pt,thick,minimum height=9mm},
  ordinary/.style={vertex,draw=Ocolor,fill=Ocolor!7,minimum width=18mm},
  unramified/.style={vertex,draw=Ucolor,fill=Ucolor!8,minimum width=15mm},
  ramified/.style={vertex,draw=Rcolor,fill=Rcolor!10,minimum width=15mm},
  AS/.style={vertex,draw=AScolor,fill=AScolor!7,minimum width=32mm},
  H/.style={vertex,draw=Hcolor,fill=Hcolor!8,minimum width=34mm},
  count/.style={fill=white,inner sep=2pt,font=\footnotesize}]
\foreach \k/\x/\j/\g in
  {1/1/4/19,2/5/3/{37{,}657},3/9/2/{37{,}657},4/13/1/19}{
  \node[unramified] (U\k) at (\x,6) {$U_{\k}$\\$g=18$};
  \node[ordinary] (P\k) at (\x-.65,8) {$O^+_{\k,\j}$\\$g=\g$};
  \node[ordinary] (N\k) at (\x+.65,8) {$O^-_{\k,\j}$\\$g=\g$};
  \draw[Ocolor,thick] (U\k)--(P\k) (U\k)--(N\k);
}
\foreach \k/\x in {1/3,2/7,3/11}
  \node[ramified] (R\k) at (\x,6) {$R_{\k}$\\$g=0$};
\node[ordinary] (L) at (-.3,6) {$O_{0,5}$\\$g=0$};
\node[ordinary] (E) at (14.3,6) {$O_{5,0}$\\$g=0$};
\foreach \a/\b in {L/U1,U1/R1,R1/U2,U2/R2,R2/U3,U3/R3,R3/U4,U4/E}
  \draw[thick] (\a)--(\b);
\foreach \k/\x in {2/5,3/9}{
  \node[H] (H\k) at (\x,4.35)
    {$38$ Hermitian vertices\\$m=1,\quad g=666$};
  \draw[Hcolor,thick] (U\k)--node[count,text=Hcolor]{38 branches}(H\k);
}
\foreach \k/\x in {1/3,3/11}{
  \node[AS] (A\k) at (\x,2.7)
    {$76$ AS vertices\\$m=1,\quad g=18$};
  \draw[AScolor,thick] (R\k)--node[count,text=AScolor]{76 branches}(A\k);
}
\node[AS] (A2) at (7,3.3) {$76$ AS vertices\\$m=1,\quad g=18$};
\node[ramified,minimum width=40mm] (B2) at (7,1.65)
  {$2{,}812$ rational vertices\\$m=2,\quad g=0$};
\node[AS,minimum width=40mm] (C2) at (7,0)
  {$104{,}044$ AS vertices\\$m=3,\quad g=18$};
\draw[AScolor,thick] (R2)--node[count,text=AScolor]{76 branches}(A2);
\draw[AScolor,thick] (A2)--node[count,right,text=AScolor]{37 branches per parent}(B2);
\draw[AScolor,thick] (B2)--node[count,right,text=AScolor]{37 branches per parent}(C2);
\node[anchor=west,align=left] at (0,.5)
  {\textbf{Over one supersingular point}\\
   Component-genus sum: $1{,}927{,}584$\\
   $107{,}167$ supersingular vertices};
\node[anchor=west,align=left] at (10.4,.5)
  {\textbf{Global graph}\\Glue three copies at the ten\\
   matching gray ordinary vertices.\\$b_1=18$};
\end{tikzpicture}%
}
\caption{\label{fig:GraphForp37n5}
Part of the dual intersection graph for $X_{0}(37^{5})$. One has to glue three copies of this graph at the ten corresponding ordinary vertices.  
}
\end{figure}
\end{example}

\begin{example}
    We now consider the case where $n=6$. In this case, we obtain new branching at the unramified $\sigma_{3,U}$. Note that this did not have the additional branching for $n=5$. Also, note that the branching we saw for $\sigma_{2,R}$ is now doubled. We have the same branching pattern for $\sigma_{3,R}$ when $n=6$. This can be seen as being related to the theory of oldforms. The final result is as in Figure \ref{fig:Graphp37n6}. 
    \definecolor{Ucolor}{HTML}{157E85}
\definecolor{Rcolor}{HTML}{B67527}
\definecolor{AScolor}{HTML}{356AA0}
\definecolor{Hcolor}{HTML}{7554A4}
    \begin{figure}[htbp]
    \centering
    \resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=1.35cm,y=1cm,thick]
\foreach \k/\x/\g in
 {1/1/19,2/5/{37{,}657},3/9/{51{,}995{,}647},4/13/{37{,}657},5/17/19}{
 \pgfmathtruncatemacro{\b}{6-\k}
 \node[U] (U\k) at (\x,7.65) {$U_{\k}$\\$g=18$};
 \foreach \tag/\sign/\dx in {p/+/-0.85,m/-/0.85}{
  \node[ordinary] (O\k\tag) at (\x+\dx,9.7)
    {$O_{\k,\b}^{\sign}$\\$g=\g$};
  \draw[gray] (U\k)--(O\k\tag);
 }}
\foreach \k/\x in {1/3,2/7,3/11,4/15}
 \node[R] (R\k) at (\x,7.65) {$R_{\k}$\\$g=0$};
\node[ordinary] (L) at (-.3,7.65) {$O_{0,6}$\\$g=0$};
\node[ordinary] (E) at (18.3,7.65) {$O_{6,0}$\\$g=0$};
\foreach \a/\b in {L/U1,U1/R1,R1/U2,U2/R2,R2/U3,
 U3/R3,R3/U4,U4/R4,R4/U5,U5/E}
 \draw (\a)--(\b);
\foreach \k/\x in {2/5,3/9,4/13}{
 \node[H] (H\k) at (\x,6.1)
   {38 Hermitian vertices\\$m=1,\quad g=666$};
 \draw[Hcolor] (U\k)--node[count]{38 branches}(H\k);
}
\node[U,minimum width=32mm] (T) at (9,1.05)
 {1,924,814 vertices\\$m=2,\quad g=18$};
\draw[Ucolor] (H3)--node[count]{50,653 branches\\per parent}(T);
\foreach \k/\x in {1/3,4/15}{
 \node[AS] (A\k) at (\x,4.55)
   {76 AS vertices\\$m=1,\quad g=18$};
 \draw[AScolor] (R\k)--node[count]{76 branches}(A\k);
}
\foreach \k/\x in {2/6,3/12}{
 \node[AS] (A\k) at (\x,4.55)
   {76 AS vertices\\$m=1,\quad g=18$};
 \node[R,minimum width=32mm] (B\k) at (\x,2.8)
   {2,812 rational vertices\\$m=2,\quad g=0$};
 \node[AS,minimum width=32mm] (C\k) at (\x,1.05)
   {104,044 AS vertices\\$m=3,\quad g=18$};
 \draw[AScolor] (R\k)--node[count,pos=.85]{76 branches}(A\k);
 \draw[AScolor] (A\k)--node[count]{37 per parent}(B\k);
 \draw[AScolor] (B\k)--node[count]{37 per parent}(C\k);
}
\end{tikzpicture}%
}
\caption{\label{fig:Graphp37n6}The dual intersection graph for a semistable model of $X_{0}(37^{6})$ over $\mathbf{C}_{37}$. One again has to glue three copies of this graph at the twelve corresponding ordinary vertices.}
\end{figure}
\end{example}
\begin{remark}
More generally, we proceed by adding new branches for the new unramified point for $n$ even, and new branches for the new ramified point for $n$ odd. This is completely in line with the prediction from the theory of supercuspidal forms and Casselman's theorem.
\end{remark}

\begin{remark}
    The Atkin--Lehner involution reflects the graph about its central axis. This also meshes well with the theory of newforms. 
\end{remark}

\subsection{The genera and the attached CM trees}

We collect the geometric data used in Section~\ref{sec:x0-heights}.
Let $\mathcal S$ be the set of geometric supersingular points of
$X_0(M)$ in characteristic $p$. Put $S=\#\mathcal S$ and
$W=\sum_{P\in\mathcal S}1/a_P$. We write $g_M$ and $c(M)$ for
the genus and the number of cusps of $X_0(M)$, respectively.

\begin{proposition}\label{prop:x0-geometry}
Suppose that $n\geq2$.
Let $c_0,c_\infty$ be the two ordinary vertices met by the cusps
$0,\infty$ and let $O_k^\pm$ be the two ordinary vertices attached
to $\sigma_{k,U,P}$ for each $P$. Contract each attached CM tree to its
root and add the genera of its components to the genus of the root.

To describe the genera we put $h_U(k)=\min(k,n-k)$ and
$h_R(k)=\min(k,n-1-k)$. The genera on the pruned graph are
\begin{align}
 g(c_0)=g(c_\infty)&=g_M,\qquad
 g(O_k^\pm)=I_{h_U(k)},\notag\\
 I_h&=1+\frac{W(p^{2h-1}+1)-c(M)(p-1)p^{h-1}-2S}{4},
 \label{eq:x0-igusa}\\
 g(\sigma_{k,U,P})&=\frac{p^{2h_U(k)-1}+1}{2a_P}-1,\qquad
 g(\sigma_{k,R,P})=\frac{p^{2h_R(k)}-1}{a_P}.\notag
\end{align}

We now consider the graph before contraction. At $\sigma_{k,U,P}$ we take $h=h_U(k)$, and at $\sigma_{k,R,P}$ we take
$h=h_R(k)$. At depth $m$ from a root over $P$ let $b_m/a_P$ be
the number of edges, $l_m$ their length and $G_m$ the genus beyond
any one of them. The first two rows below have $1\leq m\leq h-1$.
For the last two rows we take $0\leq j\leq h-1$ and
$0\leq j\leq h-2$, respectively. The counts at a ramified root
include both ramified families.
\begin{equation}\label{eq:x0-attachment-data}
\renewcommand{\arraystretch}{1.65}
\begin{array}{c|c|ccc}
 \text{root}&m&b_m&l_m&2G_m\\ \hline
 U&\text{odd}&(p+1)p^{2m-2}
 &\dfrac{p^{m+\lfloor m/2\rfloor-n+1}}{p+1}
 &\dfrac{p(p^{2(h-m)}-1)}{p+1}\\
 U&\text{even}&(p+1)p^{2m-1}
 &\dfrac{p^{m+\lfloor m/2\rfloor-n+1}}{p+1}
 &\dfrac{p^{2(h-m)}-1}{p+1}\\
 R&2j+1&2(p+1)p^{2j}
 &\dfrac{p^{j+\lceil j/2\rceil-n+1}}4
 &\dfrac{p^{2(h-j)}-1}{p+1}\\
 R&2j+2&2(p+1)p^{2j+1}
 &\dfrac{p^{j+\lceil j/2\rceil-n+2}}4
 &\dfrac{p(p^{2(h-j-1)}-1)}{p+1}
\end{array}
\end{equation}
\end{proposition}

\begin{proof}
The Igusa genera in \eqref{eq:x0-igusa} and the counts and lengths in the first four columns of \eqref{eq:x0-attachment-data} follow from \cite[Theorem~4.1, (4.2)--(4.4)]{DHMgraphs}. We explain how the remaining genera follow from
Sections~\ref{sec:x0-ramified-graphs} and~\ref{sec:x0-unramified-graphs}.

At an unramified root with $h\geq2$ the first branching number
is $(p+1)/a_P$. The subsequent branching numbers alternate between
$p^3$ and $p$. At an odd depth we have
$2G_m=p(p-1)+p^3(2G_{m+1})$, and at an even depth we have
$2G_m=p-1+p(2G_{m+1})$, with $G_h=0$. At a ramified root the first branching
number is $2(p+1)/a_P$ and each subsequent one is $p$. The odd and even recursions
are $2G_m=p-1+p(2G_{m+1})$ and $2G_m=p(2G_{m+1})$, respectively,
with $G_{2h}=0$. These relations give the last column.
To obtain the two root genera in \eqref{eq:x0-igusa}, we add
$(b_1/a_P)G_1$ to the genus of the original component whenever
there is an attached tree. For $h_U(k)=1$ the genus is unchanged.
\end{proof}

\section[Arakelov invariants of X0(N)]{Arakelov invariants of $X_0(N)$}\label{sec:x0-heights}

Let $N$ be prime to $6$ and suppose that $X=X_0(N)$ has genus
$g\geq 2$. We put $J=J_0(N)$ and
\[
  N_1=\prod_{p\parallel N}p,\qquad D=2g-2.
\]
We will see why $N_1$ enters the main terms of the stable
self-intersection and the stable Faltings height. At a prime dividing
$N$ exactly once, the two cusp functions have opposite slopes. At
higher powers the integral of the product of the two derivatives is small,
even though the integral of the square of either derivative can be large.

\subsection{From graphs to self-intersections via the Laplacian}
\label{sec:x0-graph-intersections}

We start by explaining how to compute the intersection of two vertical
divisors by integrating the slopes of two piecewise linear functions.
For $X_0(N)$ we will apply this calculation to the vertical divisors
associated to the cusps $0$ and $\infty$. Away from the two cusp vertices, the Laplacian of each function
is the canonical divisor of the graph.

\begin{definition}
A \emph{finite metric graph} $\Sigma$ is a connected finite graph with
positive edge lengths, endowed with the path metric. We allow loops
and multiple edges. We write $\mu$ for the measure that agrees with
Lebesgue measure in an arclength parameter on each edge.

We call a point $v\in\Sigma$ \emph{essential} if its valence is
different from two. A \emph{genus function} on $\Sigma$ is a function
$v\mapsto g(v)\in\mathbb Z_{\geq 0}$ with finite support. We choose a
finite nonempty vertex set $V(\Sigma)$ containing all essential points
and all points of positive genus. We write $E(\Sigma)$ for the set of
components of $\Sigma\setminus V(\Sigma)$ and $\ell_e$ for the length
of an edge $e\in E(\Sigma)$.
\end{definition}

\begin{definition}
We say that a continuous function $\phi\colon\Sigma\to\mathbb R$ is
\emph{piecewise linear} if we can choose a vertex set such that $\phi$
is affine linear on each edge. We call such a vertex set
\emph{compatible} with $\phi$. We write $\mathrm{PL}(\Sigma)$ for the
group of these functions with rational slopes and
$\mathrm{PL}_{\mathbb R}(\Sigma)$ when we allow real slopes.

For an oriented edge $e=vw$ we write
$\delta_e(\phi)=(\phi(w)-\phi(v))/\ell_e$. For two piecewise linear
functions we choose a common compatible vertex set and put
\[
  \langle\phi_1,\phi_2\rangle_\Sigma
  =-\int_\Sigma\phi_1'\phi_2'\,d\mu
  =-\sum_{e\in E(\Sigma)}
     \ell_e\,\delta_e(\phi_1)\delta_e(\phi_2).
\]
If we reverse an orientation, both slopes change sign. If we subdivide
an edge, the slopes remain the same and the lengths add up to the
original length. The pairing is therefore independent of both choices.
\end{definition}

We write $\operatorname{Div}_{\mathbb Q}(\Sigma)$ for the space of
finite sums $\sum_v b_v[v]$ with $b_v\in\mathbb Q$. The degree is
$\sum_v b_v$, and we denote the kernel of the degree map by
$\operatorname{Div}_{\mathbb Q}^0(\Sigma)$. We use the same notation
with $\mathbb R$ in place of $\mathbb Q$ for real divisors.

For $v\in\Sigma$ let $T_v(\Sigma)$ be the set of outgoing directions
at $v$. We use the convention
\[
  \Delta\phi=\sum_v\left(\sum_{\nu\in T_v(\Sigma)}
                           \partial_\nu\phi(v)\right)[v],
\]
where $\partial_\nu\phi(v)$ is the outgoing slope in the direction
$\nu$. Each edge contributes opposite slopes at its endpoints, so
$\Delta\phi$ is a divisor of degree zero.

\begin{lemma}\label{lem:x0-laplacian}
For any two piecewise linear functions we have
\[
  \langle\phi_1,\phi_2\rangle_\Sigma
  =\sum_v\phi_1(v)(\Delta\phi_2)(v).
\]
For every real divisor $D$ of degree zero on $\Sigma$ there is a
solution of $\Delta\phi=D$ in $\mathrm{PL}_{\mathbb R}(\Sigma)$, unique
up to a constant. If the coefficients of $D$ and the edge lengths
after subdivision at its support are rational, we can take
$\phi\in\mathrm{PL}(\Sigma)$.
\end{lemma}

\begin{proof}
On the right an edge $e=vw$ contributes
$(\phi_1(v)-\phi_1(w))\delta_e(\phi_2)$, which is its contribution
to the integral on the left. In particular, if $\Delta\phi=0$, then
$\int_\Sigma(\phi')^2\,d\mu=0$, so $\phi$ is constant.

We include the support of $D$ in the vertex set and extend functions
on the vertices linearly over the edges. The matrix of $\Delta$ is
symmetric and its kernel consists of the constants. Its image is
therefore the space of vectors with coordinate sum zero. In the
rational case we obtain rational vertex values by fixing the value
zero at one vertex and solving the resulting linear system over
$\mathbb Q$.
\end{proof}

\begin{definition}
We write $g=g(\Sigma)=\beta_1(\Sigma)+\sum_v g(v)$ and put $D=2g-2$.
The \emph{canonical divisor} and the \emph{$P$-modified canonical
divisor} of $\Sigma$ are given by
\[
  \mathcal K=\sum_v(2g(v)-2+\operatorname{val}(v))[v],
  \qquad \mathcal K_P=\mathcal K-D[P].
\]
Since $\sum_{v\in V(\Sigma)}\operatorname{val}(v)=2\#E(\Sigma)$, we have
$\deg\mathcal K=D$. For each $P\in\Sigma$ we choose a solution
$\phi_P$ of $\Delta\phi_P=\mathcal K_P$. We call
$\langle\phi_P,\phi_Q\rangle_\Sigma$ the \emph{combinatorial volume}
of $\Sigma$ with respect to $P$ and $Q$.

We will also use the effective resistance $r(P,Q)$. If
$\Delta f=[P]-[Q]$, then Lemma~\ref{lem:x0-laplacian} gives
\begin{equation}\label{eq:x0-resistance}
  r(P,Q):=f(Q)-f(P)=\int_\Sigma(f')^2\,d\mu.
\end{equation}
Both quantities are independent of the constants in the solutions.
\end{definition}

We now relate these definitions to intersection theory. Let $K$ be a
finite extension of $\mathbb Q_p$ of ramification index $e_K$, with
uniformizer $\pi_K$. Let $\mathcal X$ be a regular split semistable
model of a smooth proper geometrically connected curve $X/K$. We
write $\Gamma_v$ for the component corresponding to a vertex $v$ and
$g(v)$ for the genus of its normalization. We give the dual graph
$\Sigma$ the metric associated to $v(p)=1$. A node with local equation
$xy=\pi_K^m$ has length $m/e_K$, so every edge of the regular model
has length $1/e_K$. The resolution of a node of thickness $m$
subdivides its edge into $m$ such edges.

\begin{definition}\label{def:FromDivisorsToFunctions}
For a vertical $\mathbb Q$-divisor $V=\sum_v a_v\Gamma_v$ we define
$\phi_V$ by setting $\phi_V(v)=a_v/e_K$ at each vertex and interpolating
linearly on every edge. With this normalization the slope along $vw$
is $a_w-a_v$.
\end{definition}

\begin{proposition}\label{prop:x0-vertical}
For any two vertical $\mathbb Q$-divisors $V_1,V_2$ on $\mathcal X$
we have
\[
  (V_1\cdot\Gamma_v)=(\Delta\phi_{V_1})(v),
  \qquad
  (V_1\cdot V_2)=e_K\langle\phi_{V_1},\phi_{V_2}\rangle_\Sigma .
\]
Here the local intersection numbers are degrees over the residue field.
Under the identification $\Gamma_v\leftrightarrow[v]$, the first
identity says that the intersection matrix sends the coefficient
vector of $V_1$ to the divisor $\Delta\phi_{V_1}$.
\end{proposition}

\begin{proof}
The special fiber $\sum_w\Gamma_w$ is principal. If
$V_i=\sum_w a_{i,w}\Gamma_w$, we therefore have
\[
  (V_i\cdot\Gamma_v)
   =\sum_{w\ne v}(a_{i,w}-a_{i,v})(\Gamma_w\cdot\Gamma_v).
\]
For $w\ne v$ the last factor counts the edges between $w$ and $v$,
so the sum gives precisely the outgoing slopes at $v$. We multiply
by $a_{2,v}$ for $i=1$ and sum over $v$. Each unoriented edge then
contributes once to
\begin{equation}\label{eq:IntersectionProduct}
  (V_1\cdot V_2)
   =-\sum_{e=vw}(a_{1,w}-a_{1,v})(a_{2,w}-a_{2,v})
   =-e_K\int_\Sigma\phi_{V_1}'\phi_{V_2}'\,d\mu .
\end{equation}
\end{proof}

\begin{corollary}\label{cor:x0-correction}
Let $H_i$ be a section meeting the component indexed by $c_i$, and
write $\omega$ for the relative dualizing class. We can choose a
vertical $\mathbb Q$-divisor $V_i$, unique up to a multiple of the
special fiber, such that $\omega-DH_i+V_i$ is orthogonal to every
component. For two such sections we have
\[
  \phi_{V_i}=-\phi_{c_i}+\mathrm{constant},
  \qquad
  (V_i\cdot V_j)=-e_K\int_\Sigma\phi_{c_i}'\phi_{c_j}'\,d\mu .
\]
\end{corollary}

\begin{proof}
The restriction of $\omega$ to the normalization of $\Gamma_v$ has
degree $2g(v)-2+\operatorname{val}(v)$, since each branch of a node
contributes one point. The orthogonality equations are consequently
$\Delta\phi_{V_i}=-\mathcal K_{c_i}$. We now apply
Lemma~\ref{lem:x0-laplacian} and Proposition~\ref{prop:x0-vertical}.
\end{proof}

\subsection{The two cusps and the Arakelov canonical divisor}

We choose a number field $F$ over which $X$ has split semistable
reduction. We work on a regular semistable model retaining the
components met by the two cusps, with disjoint sections $H_0$ and
$H_\infty$. At primes of good reduction we take the smooth model.
We denote the relative dualizing sheaf with its Arakelov metric by
$\overline\omega$. We write $(\,\cdot\,,\,\cdot\,)$ for the arithmetic
intersection pairing divided by $[F:\mathbb Q]$.

At $v\mid p$ we normalize lengths by $v(p)=1$ and write $\Sigma_p$
for the resulting geometric graph with marked vertices $c_0,c_\infty$.
We use the same marked graph at every place over $p$, up to
subdivision. Let $V_i$ be the sum of the vertical corrections of
Corollary~\ref{cor:x0-correction} for $H_i$. We put
\begin{equation}\label{eq:x0-energies}
 E_{ij}^{(p)}=\int_{\Sigma_p}\phi_{c_i}'\phi_{c_j}'\,d\mu,
 \qquad r_p=r(c_0,c_\infty),\qquad i,j\in\{0,\infty\}.
\end{equation}
If $e_v$ is the ramification index and $\mathrm N v$ the residue
field cardinality, then
$\sum_{v\mid p}e_v\log\mathrm N v=[F:\mathbb Q]\log p$.
Corollary~\ref{cor:x0-correction} therefore gives
\begin{equation}\label{eq:x0-arith-integral}
 (V_i,V_j)=-\sum_{p\mid N} E_{ij}^{(p)}\log p .
\end{equation}

Let $\ell_p$ be the total length of $\Sigma_p$ and $T_p$ the total
length of the rational tails removed upon stabilization. We denote
the stable length by $\ell_p^{\mathrm{st}}$ and the stable Arakelov
self-intersection by $\overline\omega_{\mathrm{st}}^{\,2}$. We have
\begin{equation}\label{eq:x0-stabilization}
 \ell_p^{\mathrm{st}}=\ell_p-T_p,\qquad
 \overline\omega_{\mathrm{st}}^{\,2}
 =(\overline\omega,\overline\omega)+\sum_{p\mid N}T_p\log p.
\end{equation}
Indeed, a blowup at a smooth point of a split fiber adds a segment
of length $1/e_v$. The new relative canonical class is the pullback
of the old one plus the exceptional curve, whose square is $-1$.
This gives the two corrections in \eqref{eq:x0-stabilization}.
A subdivision at a node preserves total length and the dualizing class.

We normalize the canonical Green function $G_{\mathrm{can}}$ to have
mean zero and singularity $-\log|z-w|^2$. For the N\'eron--Tate
height $\widehat h_\Theta$ associated to the principal polarization
of $J$ we put
\begin{align*}
 A_\infty&=-4g(g-1)(H_0,H_\infty)
          =-2g(g-1)G_{\mathrm{can}}(0,\infty),\\
 H_N&=-2\widehat h_\Theta([K_X-D(0)])
     =-2\widehat h_\Theta([K_X-D(\infty)]) .
\end{align*}
The first line uses the disjointness of the two sections. The two
heights agree by the Manin--Drinfeld theorem.

\begin{proposition}\label{prop:x0-cusps}
The stable self-intersection of the Arakelov canonical divisor is
\begin{equation}\label{eq:x0-cusps}
 \overline\omega_{\mathrm{st}}^{\,2}
 =A_\infty+H_N+\sum_{p\mid N}(B_p+T_p)\log p,
 \qquad
 B_p=\frac{E_{00}^{(p)}-gE_{0\infty}^{(p)}}{g-1}.
\end{equation}
In terms of the mixed integral and the resistance we have
\begin{equation}\label{eq:x0-difference}
 E_{00}^{(p)}-E_{0\infty}^{(p)}=2(g-1)^2r_p,\qquad
 B_p=-E_{0\infty}^{(p)}+2(g-1)r_p .
\end{equation}
\end{proposition}

\begin{proof}
We give the argument of \cite[Proposition~4.4]{DM24} on the chosen
semistable model. For $i=0,\infty$ the class
$\mathcal D_i=\overline\omega-DH_i+V_i$ is vertically orthogonal.
By the Faltings--Hriljac theorem and arithmetic adjunction we have
\[
 H_N=(\mathcal D_i,\mathcal D_i)
   =(\overline\omega,\overline\omega)+D(D+2)(H_i,H_i)-(V_i,V_i).
\]
Here we used $(\overline\omega,H_i)=-(H_i,H_i)$ and
$(\mathcal D_i,V_i)=0$.

Put $Y=H_0-H_\infty$ and $Z=V_0-V_\infty$. The class $-DY+Z$
is vertically orthogonal and restricts to a torsion class on $X$.
We obtain $(-DY+Z,Z)=(-DY+Z,-DY+Z)=0$, whence
$D^2(Y,Y)=(Z,Z)$. We average the two expressions for $H_N$ and
substitute
\[
 (H_0,H_0)+(H_\infty,H_\infty)
 =2(H_0,H_\infty)+D^{-2}(Z,Z).
\]
Since $D(D+2)=4g(g-1)$, this gives
\[
 (\overline\omega,\overline\omega)
 =A_\infty+H_N+\frac{g}{g-1}(V_0,V_\infty)
   -\frac{(V_0,V_0)+(V_\infty,V_\infty)}{D}.
\]
The Atkin--Lehner involution $w_N$ exchanges the two marked vertices,
so $E_{00}^{(p)}=E_{\infty\infty}^{(p)}$. We obtain
\eqref{eq:x0-cusps} from \eqref{eq:x0-arith-integral} and
\eqref{eq:x0-stabilization}. Finally,
$\Delta(\phi_{c_\infty}-\phi_{c_0})=D([c_0]-[c_\infty])$.
By \eqref{eq:x0-resistance} the integral of the square of the
derivative of this difference is $D^2r_p$. We expand the square
and use the same symmetry to obtain \eqref{eq:x0-difference}.
\end{proof}

\subsection[The local epsilon and phi invariants]{The local invariants $\epsilon$ and $\varphi$}

We recall how to compute the two invariants from the same Laplacian
as the cusp functions. We work on a polarized metric graph $\Sigma$
of genus $g\geq2$ with effective canonical divisor, and we write
$\ell=\sum_e\ell_e$. For each edge $e=ab$ put $r_e=r(a,b)$.
The admissible probability measure is
\[
 \mu_a=\frac1g\left(\sum_v g(v)\delta_v+
    \sum_e\left(1-\frac{r_e}{\ell_e}\right)
              \frac{\mu|_e}{\ell_e}\right),
\]
where $\delta_v$ denotes the point mass at $v$. In the normalization
of \cite[\S~2]{CinkirPM} we have
\begin{align*}
 \epsilon(\Sigma)&=\sum_v\mathcal K(v)\int_\Sigma r(v,x)\,d\mu_a(x),\\
 \varphi(\Sigma)&=\frac{3g}{2}
    \int_{\Sigma\times\Sigma}r(x,y)\,d\mu_a(x)d\mu_a(y)
    -\frac{\epsilon(\Sigma)+\ell}{4}.
\end{align*}
We write $\epsilon_p^{\mathrm{st}}$ and $\varphi_p^{\mathrm{st}}$
for these invariants on the stabilized graph at $p$.

\begin{lemma}\label{lem:x0-graph-invariants}
Choose a vertex $o$ of $\Sigma$ and put
\[
 \theta=\sum_{v,w}\mathcal K(v)\mathcal K(w)r(v,w),
 \qquad
 \tau=\frac14\int_\Sigma
       \left(\frac{\partial}{\partial x}r(o,x)\right)^2\,d\mu(x).
\]
The sum for $\theta$ runs over ordered pairs. We have
\begin{align}
 \tau&=\frac14\sum_{e=ab}
 \left(\frac{(r(o,a)-r(o,b))^2}{\ell_e}
       +\frac{(\ell_e-r_e)^2}{3\ell_e}\right),\label{eq:x0-tau}\\
 \epsilon&=\frac{4(g-1)}g\tau+\frac{\theta}{2g},
 \qquad
 \varphi=3\tau+\frac{\epsilon}{2}-\frac{\ell}{4}.
 \label{eq:x0-phi}
\end{align}
In particular $0\leq\tau\leq\ell/4$.
\end{lemma}

\begin{proof}
Let $x_t$ be the point at distance $t\ell_e$ from $a$ along $e$.
The resistance along this edge is
\[
 r(o,x_t)=(1-t)r(o,a)+tr(o,b)+t(1-t)(\ell_e-r_e).
\]
Indeed, we decompose $[x_t]-[o]$ into $[x_t]-(1-t)[a]-t[b]$
and $(1-t)([a]-[o])+t([b]-[o])$. The first potential can be
taken to vanish off $e$ and has energy $t(1-t)\ell_e$. It is
orthogonal to the second potential, which is affine on $e$.
We expand the energy of the second potential using
\eqref{eq:x0-resistance} to obtain the formula.

We now differentiate with respect to arclength and integrate the
square over $e$. The term linear in $1-2t$ integrates to zero, and
$\int_0^1(1-2t)^2\,dt=1/3$. This proves \eqref{eq:x0-tau}.
The resistance metric satisfies
$|r(o,x)-r(o,y)|\leq r(x,y)\leq d_\Sigma(x,y)$, which gives the
bound on $\tau$. The formulas in \eqref{eq:x0-phi} follow from
\cite[Lemma~2.1 and Theorem~2.3]{CinkirPM}.
\end{proof}

\begin{lemma}\label{lem:x0-bridge}
Let $e$ be a bridge of length $l$ separating subgraphs of genera
$G$ and $g-G$. If we contract $e$ and add the genera of its two
endpoints, then
\begin{align*}
 \epsilon(\Sigma)-\epsilon(\Sigma/e)
   &=\left(\frac{4G(g-G)}g-1\right)l,\\
 \varphi(\Sigma)-\varphi(\Sigma/e)&=\frac{2G(g-G)}g\,l .
\end{align*}
\end{lemma}

\begin{proof}
The two sides have canonical degrees $2G-1$ and $2(g-G)-1$,
including the two directions along the bridge. For a pair of points
on opposite sides, contraction decreases the resistance by $l$.
All other resistances within the two sides are unchanged. The
decrease in $\theta$ is therefore $2(2G-1)(2(g-G)-1)l$, and the
decrease in $\tau$ is $l/4$ by \eqref{eq:x0-tau}. We substitute
these differences into \eqref{eq:x0-phi}.
\end{proof}

For a graph with rational tails we use the right hand sides of
\eqref{eq:x0-phi} before stabilization as auxiliary quantities
$\epsilon_p,\varphi_p$. The calculation in
Lemma~\ref{lem:x0-bridge} also applies to these expressions for
$G=0$. Consequently
\begin{equation}\label{eq:x0-tails-eps}
 \epsilon_p^{\mathrm{st}}=\epsilon_p+T_p,\qquad
 \varphi_p^{\mathrm{st}}=\varphi_p .
\end{equation}
In particular, we can compute the invariant $\varphi$ directly on
the graph retaining the two cusps.

\subsection{The supersingular graphs and the two cusp integrals}
\label{sec:x0-local-graphs}

Fix $p^n\parallel N$ and write $N=p^nM$. For a positive integer $m$
we put
\[
 \mu_0(m)=[\mathrm{SL}_2(\mathbb Z):\Gamma_0(m)]
     =m\prod_{q\mid m}(1+q^{-1}),\qquad
 c(m)=\sum_{d\mid m}\varphi_{\mathrm{Euler}}(\gcd(d,m/d)),
\]
where the product is over primes and $c(m)$ counts the cusps.
Let $\mathcal S$ be the set of geometric supersingular points of
$X_0(M)$ in characteristic $p$. For $P=(\overline E,\overline H_M)$
we recall the stack index of Definition~\ref{def:x0-stack-index},
\[
 a_P=\tfrac12\#\{u\in\operatorname{Aut}(\overline E):
                         u(\overline H_M)=\overline H_M\}.
\]
We will need three sums over the supersingular points,
\begin{equation}\label{eq:x0-mass}
 S=\#\mathcal S,\qquad W=\sum_{P\in\mathcal S}a_P^{-1}
       =\frac{(p-1)\mu_0(M)}{12},\qquad A=\sum_{P\in\mathcal S}a_P.
\end{equation}
For each supersingular elliptic curve there are $\mu_0(M)$ cyclic
subgroups of order $M$. We sum the reciprocal stabilizer orders
over their orbits and apply the Deuring mass formula to obtain $W$.
Since $a_P\in\{1,2,3\}$, we have $W\leq S\leq3W$ and $A\leq9W$.
Only the points above $j=0,1728$ can have $a_P>1$, so
$S-W$ and $A-W$ are both $O(\mu_0(M))$.

\begin{lemma}[Primes dividing the level exactly once]\label{lem:x0-once}
If $n=1$, then $r_p=1/W$, $T_p=0$ and $\ell_p^{\mathrm{st}}=A$.
The two integrals and the local invariants are
\begin{align}
 E_{00}^{(p)}&=-E_{0\infty}^{(p)}=\frac{(g-1)^2}{W},
 & B_p&=\frac{g^2-1}{W},\label{eq:x0-once-integrals}\\
 \epsilon_p^{\mathrm{st}}
 &=\frac{g-1}{W}+\frac{g-1}{3g}
          \left(A-\frac{2S-1}{W}\right),
 &\varphi_p^{\mathrm{st}}
 &=\frac{\epsilon_p^{\mathrm{st}}}{2}-\frac{S-2}{2W}.
 \label{eq:x0-once-inv}
\end{align}
\end{lemma}

\begin{proof}
The two vertices $c_0,c_\infty$ have genus $g_M=g(X_0(M))$ and are
joined by one edge of length $a_P$ for every $P\in\mathcal S$.
Thus $g=2g_M+S-1$ and the canonical coefficient at either vertex is
$g-1$. The parallel edges have total conductance $W$. In particular
$\mathcal K_{c_0}=(g-1)([c_\infty]-[c_0])=-\mathcal K_{c_\infty}$,
which gives \eqref{eq:x0-once-integrals} by \eqref{eq:x0-resistance}.

In the sum for $\theta$ only the two ordered pairs of distinct
vertices contribute. We obtain
\[
 \theta=\frac{2(g-1)^2}{W},\qquad
 4\tau=\frac1W+\frac13\sum_P\frac{(a_P-W^{-1})^2}{a_P}
       =\frac A3-\frac{2(S-2)}{3W}.
\]
We apply \eqref{eq:x0-phi} to obtain \eqref{eq:x0-once-inv}.
\end{proof}

For example, $X_0(37)$ has genus two and its three supersingular
edges have length one. We have $W=S=A=3$, so the two cusp integrals
are $1/3$ and $-1/3$, respectively. The local terms are
$B_{37}=1$, $\epsilon_{37}^{\mathrm{st}}=5/9$ and
$\varphi_{37}^{\mathrm{st}}=1/9$. Thus the finite contribution to the
stable self-intersection is $\log 37$, and the finite contribution to
the admissible self-intersection is $(4/9)\log 37$.

\subsubsection{The divisor problem on a single tree}

Suppose that $n\geq2$. We specify the geometric data used in the
calculation for higher prime powers. We use the pruned graph of
\cite[Theorem~4.9, Definition~4.11 and proof of Lemma~4.16]{Hel24}.
The genera and the CM attachment data are given in
Proposition~\ref{prop:x0-geometry}.
We first contract each attached CM tree to its root and add the
genera of its components to the genus of the root. We denote this
graph by $\Sigma_p^{\mathrm{pr}}$. The canonical divisor pushes
forward to the canonical divisor of $\Sigma_p^{\mathrm{pr}}$, since
each contraction of a tree edge removes two directions and one vertex.

Let $T$ be the tree with path from $c_0$ to $c_\infty$ through
$\sigma_{1,U},\ldots,\sigma_{n-1,U}$ in this order, with $\sigma_{k,R}$ between $\sigma_{k,U}$ and
$\sigma_{k+1,U}$ for $1\leq k\leq n-2$. At each $\sigma_{k,U}$ we attach two leaves
$O_k^+,O_k^-$. We put
\begin{equation}\label{eq:x0-lengths}
 B=\frac{1}{p^{n-2}(p+1)},\qquad
 C=\frac{p-1}{p^{n-1}(p+1)},\qquad
 \lambda=\frac{2}{p^{n-2}(p^2-1)}.
\end{equation}
The two outer edges of the path have length $B$, each edge incident
to $\sigma_{k,R}$ has length $C/2$, and the edges from $\sigma_{k,U}$ to $O_k^\pm$
have length $\lambda$. We take a copy of $T$ for every $P\in\mathcal S$
and multiply its lengths by $a_P$. We identify the copies of each of
the $2n$ leaves, including the two cusp vertices, as in
Figures~\ref{fig:GraphForp37n5} and~\ref{fig:Graphp37n6} for $p=37$. Each of the resulting
shared vertices has valence $S$.

We use the notation $h_U(k)$, $h_R(k)$ and $I_h$ of
Proposition~\ref{prop:x0-geometry}. The vertices $\sigma_{k,U}$ have valence four and the vertices $\sigma_{k,R}$ have
valence two. By \eqref{eq:x0-igusa} their canonical coefficients are
$(p^{2h_U(k)-1}+1)/a_P$ and $2(p^{2h_R(k)}-1)/a_P$, respectively.

\begin{definition}
For $i=0,\infty$ we distribute the coefficient of
$\mathcal K_{c_i}$ on $\Sigma_p^{\mathrm{pr}}$ at each shared vertex
among its copies in the proportions $1/(a_PW)$. We keep the
coefficient at each interior vertex in its own copy. We denote the
resulting divisor on the copy indexed by $P$ by $\mathcal K'_{i,P}$.

On $T$ we define a divisor $\kappa$ by the following coefficients,
where we put $q_h=(2I_h-2+S)/W$.
\[
 \begin{array}{c|cccc}
 v&c_0,c_\infty&O_k^\pm&\sigma_{k,U}&\sigma_{k,R}\\ \hline
 \kappa(v)&(2g_M-2+S)/W&q_{h_U(k)}
      &p^{2h_U(k)-1}+1&2(p^{2h_R(k)}-1).
 \end{array}
\]
We put $d=D/W$. In these coordinates we have
$\mathcal K'_{i,P}=a_P^{-1}(\kappa-d[c_i])$.
\end{definition}

\begin{lemma}\label{lem:DegreeZero}
Each divisor $\mathcal K'_{i,P}$ has degree zero. If
$\Delta f_i=\kappa-d[c_i]$ on $T$, then the functions with the
same vertex values as $f_i$ on every copy give a solution of the
cusp equation on $\Sigma_p^{\mathrm{pr}}$.
\end{lemma}

\begin{proof}
The sum of the degrees of the local divisors is the degree of
$\mathcal K_{c_i}$ on the pruned graph. Thus
$0=\sum_P a_P^{-1}(\deg\kappa-d)=W(\deg\kappa-d)$.
By Lemma~\ref{lem:x0-laplacian} we can solve the equation on $T$.

The values of $f_i$ agree at the shared vertices. In the copy over
$P$ each slope is divided by $a_P$, since we multiplied the edge
lengths by $a_P$. At an interior vertex we obtain the required
coefficient of $\mathcal K'_{i,P}$. At a shared vertex the slopes
add to the prescribed coefficient since $\sum_P1/(a_PW)=1$.
\end{proof}

When $p\equiv1\bmod 12$, all stack indices are one and
$W=S=(p-1)\mu_0(M)/12$. In this case we simply divide each shared
coefficient by the number of supersingular points, as in the
unweighted divisor problem.

\subsubsection{The slopes and the attached CM trees}

We orient the cusp path $\mathcal P$ in $T$ from $c_0$ to $c_\infty$.
For an edge $e$ on this path let $P_e$ be the sum of the coefficients
of $\kappa$ on the side of $e$ containing $c_0$. We orient all other
edges away from the path. For an edge $e$ in an attached CM tree of
the full graph, let $G_e$ be the genus of the part separated from
the root by $e$. We write $\mathcal A_p$ for the set of these attached
edges and $L_n=2B+(n-2)C$ for the length of $\mathcal P$ in $T$.

\begin{proposition}\label{prop:x0-integrals}
For $n\geq2$ we have
\begin{align}
 E_{0\infty}^{(p)}
 &= W\left(\sum_{e\in\mathcal P}\ell_e P_e(P_e-d)
               +2\lambda\sum_{k=1}^{n-1}q_{h_U(k)}^2\right)
     +\sum_{e\in\mathcal A_p}\ell_e(2G_e-1)^2,
   \label{eq:x0-mixed}\\
 E_{00}^{(p)}
 &= W\left(\sum_{e\in\mathcal P}\ell_e(P_e-d)^2
               +2\lambda\sum_{k=1}^{n-1}q_{h_U(k)}^2\right)
     +\sum_{e\in\mathcal A_p}\ell_e(2G_e-1)^2.
   \label{eq:x0-self}
\end{align}
The lengths in the path sums are those of $T$. The total length
and the resistance between the cusps are
\begin{align}
 \ell_p&=A\bigl(L_n+2(n-1)\lambda\bigr)
                 +\sum_{e\in\mathcal A_p}\ell_e,\label{eq:x0-total-length}\\
 r_p&=\frac{L_n}{W}
     =\frac{12}{\mu_0(N)}\left(n+\frac{2}{p-1}\right).
 \label{eq:x0-rp}
\end{align}
The last expression for $r_p$ also holds for $n=1$.
\end{proposition}

\begin{proof}
We sum each of the two Laplacian equations on the side of $e$
containing $c_0$. All internal slopes cancel, leaving the outgoing
slope along $e$. On $T$ the two slopes are given by
\[
 \begin{array}{c|cc}
 e&\delta_e(f_0)&\delta_e(f_\infty)\\ \hline
 e\in\mathcal P&P_e-d&P_e\\
 \sigma_{k,U}O_k^\pm&-q_{h_U(k)}&-q_{h_U(k)} .
 \end{array}
\]
For the second row we used the equation at the leaf itself.
Lemma~\ref{lem:DegreeZero} shows that the integral in each copy is
$1/a_P$ times its value on $T$.

On an attached edge the far side has canonical degree $2G_e-1$
and contains neither cusp. Both outgoing slopes away from the root
are therefore $-(2G_e-1)$. The restrictions of the two potentials
to the pruned graph solve the equations for the pushed-forward
divisors, as one sees by summing over each contracted tree.
This proves \eqref{eq:x0-mixed} and \eqref{eq:x0-self}.

The lengths in the pruned graph sum with the factor $\sum_Pa_P=A$.
For the difference $f_\infty-f_0$ only the cusp path contributes,
with slope $d$ on every edge. Thus $D^2r_p=Wd^2L_n$.
We substitute \eqref{eq:x0-lengths} and \eqref{eq:x0-mass} to
obtain \eqref{eq:x0-rp}. At $n=1$ its right hand side is $1/W$.
\end{proof}

We now use the attachment data in Proposition~\ref{prop:x0-geometry}.
For an edge $e$ at depth $m$ we have $G_e=G_m$. The last column
of \eqref{eq:x0-attachment-data} gives $2G_m$. There are $b_m/a_P$ such edges of
length $l_m$ at the given root over $P$.
For any function $F$ of the genus we can now evaluate the edge sum
by the rule
\begin{equation}\label{eq:x0-attachment-sum}
 \sum_{e\in\mathcal A_p}\ell_e F(G_e)
  =W\sum_{\substack{v\in T\\v\ \mathrm{interior}}}
       \ \sum_{m} b_m l_m F(G_m),
\end{equation}
where we use the rows for $v$ and an empty sum is zero. We use
$F(G)=1$ for the length and $F(G)=(2G-1)^2$ for either integral.
For $\epsilon_p$ and $\varphi_p$ we add the bridge terms in
Lemma~\ref{lem:x0-bridge} to the invariants of the pruned graph.

\begin{remark}\label{rem:x0-small-tails}
We can also read off the rational tails in \eqref{eq:x0-stabilization}.
For $g\geq2$ the only nonzero corrections have $M=1$ and are as
follows, where $a$ denotes the stack index of the unique
supersingular point.
\[
\begin{array}{c|c|c|c}
 p& n & a&T_p\\ \hline
 13&\geq2&1&2aB\\
 7 &\geq3&2&2aB+4a\lambda\\
 5 &\geq3&3&2aB+4a\lambda+aC .
\end{array}
\]
Indeed, the terminal vertices of the attached trees have positive
genus. A shared vertex can have valence one only if $S=1$, which
by \eqref{eq:x0-mass} forces $M=1$ and $p\in\{5,7,11,13\}$.
At $p=11$ both $0$ and $1728$ are supersingular. In the three
remaining cases we remove both outer edges. At $p=5,7$ we have
$I_1=0$, so we also remove the four edges from $\sigma_{1,U},\sigma_{n-1,U}$ to
their ordinary leaves. Only for $p=5$ do these two $U$-vertices
then have genus zero and valence one. Their two remaining edges
have total length $aC$.
\end{remark}

\subsubsection{The resistance calculation on the pruned graph}

For a fixed level we can compute $\epsilon_p$ and $\varphi_p$ without
inverting a matrix on the full graph. By Lemma~\ref{lem:x0-bridge}
and \eqref{eq:x0-attachment-sum} it suffices to calculate the
resistances on $\Sigma_p^{\mathrm{pr}}$. We express these resistances in terms of the
single tree $T$ from Lemma~\ref{lem:DegreeZero}.

\begin{lemma}\label{lem:x0-pruned-resistance}
For an interior vertex $y$ of $T$ let $H(\,\cdot\,,y)$ vanish on
the leaves and satisfy $-\Delta H(\,\cdot\,,y)=[y]$ at the interior
vertices. Set $H(\,\cdot\,,y)=0$ when $y$ is a leaf. Then $H$ is
symmetric and
\begin{align}
 H(\sigma_{i,U},\sigma_{j,U})&=\frac B{p+1}p^{-|i-j|},\notag\\
 H(\sigma_{i,R},y)&=\frac{H(\sigma_{i,U},y)+H(\sigma_{i+1,U},y)}2
                  +\frac C4\mathbf{1}_{\{y=\sigma_{i,R}\}} .
 \label{eq:x0-grounded}
\end{align}
Write $x_P,y_Q$ for the images of vertices $x,y$ of $T$ in the
copies indexed by $P,Q$. Their effective resistance is
\begin{equation}\label{eq:x0-pruned-resistance}
\begin{aligned}
 r(x_P,y_Q)={}&\frac{d_T(x,y)}W
        +(a_P-W^{-1})H(x,x)+(a_Q-W^{-1})H(y,y)\\
      &-2\bigl(a_P\mathbf{1}_{\{P=Q\}}-W^{-1}\bigr)H(x,y).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
On functions vanishing on the leaves, the interior matrix of
$-\Delta$ is symmetric positive definite by
Lemma~\ref{lem:x0-laplacian}. Its inverse gives $H$ on the interior.
At $\sigma_{i,R}$ the two edges have length $C/2$, so the equation there
gives the second identity of \eqref{eq:x0-grounded}.

For $y=\sigma_{j,U}$ we write $h_i=H(\sigma_{i,U},\sigma_{j,U})$. We eliminate the values at the
$\sigma_{i,R}$ and multiply the equations at the $\sigma_{i,U}$ by $C$. Since
$2+2C/\lambda=p+p^{-1}$ and $C/B=1-p^{-1}$, we obtain
\[
 (p+p^{-1})h_i-h_{i-1}-h_{i+1}=C\mathbf{1}_{\{i=j\}},
 \qquad h_0=h_1/p,\quad h_n=h_{n-1}/p.
\]
The sequence $p^{-|i-j|}$ satisfies the boundary conditions and
gives zero on the left except at $j$, where it gives $p-p^{-1}$.
This proves the first identity since $C/(p-p^{-1})=B/(p+1)$.

Choose $u$ on $T$ with $\Delta u=[x]-[y]$. For each copy $P'$ define
\[
 u_{P'}=\frac{u}{W}
 -\bigl(a_P\mathbf{1}_{\{P'=P\}}-W^{-1}\bigr)H(\,\cdot\,,x)
 +\bigl(a_Q\mathbf{1}_{\{P'=Q\}}-W^{-1}\bigr)H(\,\cdot\,,y).
\]
All these functions agree on the leaves. In copy $P'$ we divide
the slopes by $a_{P'}$. At the interior vertices the terms with
coefficient $W^{-1}$ then cancel in the Laplacian, leaving the
prescribed coefficients at $x_P$ and $y_Q$ whenever they are
interior. At a shared leaf the two $H$ terms each contribute zero
in total, since
$\sum_{P'}(a_P\mathbf{1}_{\{P'=P\}}-W^{-1})/a_{P'}=0$
and the same identity holds for $Q$. The glued function therefore
has Laplacian $[x_P]-[y_Q]$. We evaluate $u_Q(y)-u_P(x)$ and use
$u(y)-u(x)=d_T(x,y)$ on the tree to obtain the formula.
\end{proof}

For example, at $n=2$ the only interior vertex of $T$ is $\sigma_{1,U}$.
We obtain $H(\sigma_{1,U},\sigma_{1,U})=1/(p+1)^2$. For two different supersingular
points $P,Q$, formula~\eqref{eq:x0-pruned-resistance} gives
$r(\sigma_{1,U,P},\sigma_{1,U,Q})=(a_P+a_Q)/(p+1)^2$. For the two cusps it gives
$r_p=2B/W$, in agreement with \eqref{eq:x0-rp}.

\subsection{Uniform estimates for the graph invariants}
\label{sec:x0-local-estimates}

We first bound all four contributions from the attached trees by
one sum. We then use the distribution of the canonical divisor
along the cusp path to estimate the mixed integral.

\begin{lemma}\label{lem:x0-attachments}
For $p^n\parallel N$ with $n\geq2$ we have
\[
 Z_p:=\sum_{e\in\mathcal A_p}\ell_e(2G_e)^2\ll Wp^{n-2}.
\]
The same bound holds for the length of the attached edges, their
contributions to both integrals, and the absolute changes in
$\epsilon_p$ and $\varphi_p$ upon contraction of all attached trees.
\end{lemma}

\begin{proof}
We multiply the entries of \eqref{eq:x0-attachment-data} and bound
each factor $p^a-1$ by $p^a$. With $j\geq0$ in each nonempty row
we obtain
\[
\begin{array}{c|cc}
 b_m l_m(2G_m)^2\ \text{is bounded by}
      &m=2j+1&m=2j+2\\ \hline
 U &p^{4h-n-2-j}&p^{4h-n-3-j}\\
 R &p^{4h-n-\lfloor j/2\rfloor}&p^{4h-n-\lfloor j/2\rfloor}.
\end{array}
\]
Thus the sum at a single root before division by $a_P$ is
$O(p^{4h-n-2})$ at $U$ and $O(p^{4h-n})$ at $R$.
Each value of $h$ occurs at most twice for either type.
Since $2h_U(k)\leq n$ and $2h_R(k)\leq n-1$, a second geometric
sum gives the assertion by \eqref{eq:x0-attachment-sum}.
Every $G_e$ is at least one, so the other estimates follow from
\eqref{eq:x0-mixed}--\eqref{eq:x0-total-length} and
Lemma~\ref{lem:x0-bridge}.
\end{proof}

\begin{lemma}\label{lem:x0-mixed-small}
If $n\geq2$, the mixed integral satisfies
$|E_{0\infty}^{(p)}|\ll Wp^{n-2}$. The implied constant is independent
of $p$, $n$ and $M$.
\end{lemma}

\begin{proof}
Let $z$ be the midpoint of the cusp path in $T$. It is $\sigma_{n/2,U}$
for even $n$ and $\sigma_{(n-1)/2,R}$ for odd $n$. We claim that
\begin{equation}\label{eq:x0-moment}
 \sum_v|\kappa(v)|\ll p^{n-1},\qquad
 \sum_v|\kappa(v)|d_T(v,z)\ll p^{-1},
\end{equation}
where $d_T$ is the path metric on $T$.
Indeed, $g_M\ll \mu_0(M)$ and $c(M)\leq \mu_0(M)$, so the cusp coefficients
are $O(1)$ and $|q_h|\ll p^{2h-1}$ by \eqref{eq:x0-igusa}.
At $b$ edges from $z$ on the path the coefficient is
$O(p^{n-1-b})$, as are the coefficients of the two leaves attached
there when the vertex is of type $U$. There are at most two path
vertices for each $b$. Their distance from $z$ is $O(bp^{1-n})$
and a leaf adds $\lambda\ll p^{-n}$. The first sum in
\eqref{eq:x0-moment} is therefore bounded by a geometric series
and the second is
\[
 \ll\sum_{b\geq0}p^{n-1-b}(bp^{1-n}+p^{-n})\ll p^{-1}.
\]

For each edge $e$ of $T$, let $m_e$ be the sum of $\kappa$ on the
side away from $z$. The absolute product of the two slopes is
$|m_e(m_e-d)|$ on the path and $m_e^2$ off the path. In either
case it is $O(p^{n-1}|m_e|)$ by \eqref{eq:x0-moment}. A vertex $v$
contributes to $m_e$ precisely for the edges between $v$ and $z$.
It follows that
\[
 \left|\int_T f_0'f_\infty'\,d\mu\right|
 \ll p^{n-1}\sum_e\ell_e|m_e|
 \leq p^{n-1}\sum_v|\kappa(v)|d_T(v,z)\ll p^{n-2}.
\]
We multiply by $W$ and apply Lemma~\ref{lem:x0-attachments} to the
remaining sum in \eqref{eq:x0-mixed}.
\end{proof}

\begin{proposition}\label{prop:x0-local-table}
For $p^n\parallel N$ the following table gives the main term of each
quantity. Every entry has an additive error $O(g/p)$ with an
absolute implied constant.
\begin{equation}\label{eq:x0-local-table}
 \renewcommand{\arraystretch}{1.18}
 \begin{array}{c|cc}
 & n=1 & n\geq2\\ \hline
 E_{00}^{(p)}=E_{\infty\infty}^{(p)}&g&2ng\\
 E_{0\infty}^{(p)}&-g&0\\
 B_p+T_p&g&0\\
 \ell_p^{\mathrm{st}}&g&0\\
 \epsilon_p^{\mathrm{st}}&g/3&0\\
 \varphi_p^{\mathrm{st}}&g/6&0
 \end{array}
\end{equation}
\end{proposition}

\begin{proof}
We put $A_N=\mu_0(N)/12$ and write $e_2(N),e_3(N)$ for the numbers
of elliptic points of orders two and three. The genus formula gives
\[
 g=1+A_N-\frac{c(N)}2-\frac{e_2(N)}4-\frac{e_3(N)}3,\qquad
 A_N=Wp^{n-1}\frac{p+1}{p-1}.
\]
In particular $g\asymp A_N$ for the levels under consideration.
For the uniform error we use
\begin{equation}\label{eq:x0-genus}
 n(|g-A_N|+1)\ll A_N/p .
\end{equation}
Indeed, $c(N)=c(M)c(p^n)$, with
$c(p^{2r})=p^{r-1}(p+1)$ for $r\geq1$ and $c(p^{2r+1})=2p^r$.
Also $e_i(N)\leq 2\mu_0(M)$. These formulas give
$n(c(p^n)+1)\ll p^{n-1}$ and hence \eqref{eq:x0-genus}.
For the comparison $g\asymp A_N$ one can use
$c(N)\leq\sqrt N\,\sum_{d\mid N}1$ and
$e_i(N)\leq\sum_{d\mid N}1$ in the genus formula.

If $n=1$, we have $W,S,A=g+O(g/p)$ by \eqref{eq:x0-mass}
and \eqref{eq:x0-genus}. We substitute these estimates in
Lemma~\ref{lem:x0-once} to obtain the first column.

Suppose that $n\geq2$. Lemmas~\ref{lem:x0-attachments} and
\ref{lem:x0-mixed-small} give $Z_p+|E_{0\infty}^{(p)}|\ll g/p$.
The total length of the pruned graph is
$O(Anp^{1-n})=O(g/p)$ by \eqref{eq:x0-total-length}. It follows
that $0\leq T_p\leq\ell_p\ll g/p$. By \eqref{eq:x0-rp}
and \eqref{eq:x0-genus},
\[
 2(g-1)^2r_p=\frac{2(g-1)^2}{A_N}
                 \left(n+\frac{2}{p-1}\right)
              =2ng+O(g/p),\qquad
 (g-1)r_p\ll n\ll g/p .
\]
This proves the first three rows of the second column by
\eqref{eq:x0-difference}.

On the pruned graph any two points can be joined through a common
leaf by a path of length $O(np^{1-n})=O(1/p)$. The sum of the
absolute canonical coefficients is $O(g)$, since the vertex genera
sum to at most $g$ and the graph has $O(nS)=O(g)$ vertices and
edges. Consequently $|\theta|\ll g^2/p$ and $\tau\ll g/p$ on this
graph. Equations~\eqref{eq:x0-phi} and \eqref{eq:x0-tails-eps},
together with Lemma~\ref{lem:x0-attachments}, give the last two rows.
\end{proof}

\subsection{The global sums and the canonical self-intersection}

We now let $N$ tend to infinity through integers prime to $6$.
We write $L_N=\log\log(3N)$ and retain the notation
$N_1=\prod_{p\parallel N}p$, with $N_1=1$ for an empty product.
For the two cusp integrals we put
$\mathcal E_{ij}(N)=\sum_{p\mid N}E_{ij}^{(p)}\log p$.

\begin{corollary}[Asymptotics of the weighted integrals]
\label{cor:x0int-asymptotics}
The weighted integrals satisfy
\begin{align}
 \mathcal E_{00}(N)=\mathcal E_{\infty\infty}(N)
   &=g(2\log N-\log N_1)+O(gL_N),\label{eq:x0int-weighted-self}\\
 \mathcal E_{0\infty}(N)
   &=-g\log N_1+O(gL_N).\label{eq:x0int-weighted-mixed}
\end{align}
For the remaining finite contributions we have
\begin{align}
 \sum_{p\mid N}(B_p+T_p)\log p&=g\log N_1+O(gL_N),\notag\\
 \Delta_{\mathrm{st}}:=\sum_{p\mid N}\ell_p^{\mathrm{st}}\log p
   &=g\log N_1+O(gL_N),\label{eq:x0-discriminant}\\
 \epsilon_{\mathrm{fin}}:=\sum_{p\mid N}\epsilon_p^{\mathrm{st}}\log p
   &=\tfrac{g}{3}\log N_1+O(gL_N),\label{eq:x0-epsfin}\\
 \varphi_{\mathrm{fin}}:=\sum_{p\mid N}\varphi_p^{\mathrm{st}}\log p
   &=\tfrac{g}{6}\log N_1+O(gL_N).\label{eq:x0-phifin}
\end{align}
\end{corollary}

\begin{proof}
We split the sum $\sum_{p\mid N}(\log p)/p$ at $x=\log(3N)$.
For the primes up to $x$, partial summation and Chebyshev's bound
give $O(\log x)$. The remaining primes contribute at most
$(\log N)/x$. We thus have
\begin{equation}\label{eq:x0-logsum}
  \sum_{p\mid N}\frac{\log p}{p}\ll L_N.
\end{equation}
We multiply the entries of \eqref{eq:x0-local-table} by $\log p$
and sum over $p\mid N$. In the first row we use
$\sum_{p^n\parallel N,\,n\geq2} n\log p=\log N-\log N_1$.
In the other rows the main terms come from $p\parallel N$ alone.
\end{proof}

\begin{theorem}\label{thm:x0-self-intersections}
Let $\overline\omega_a^{\,2}$ denote the absolute self-intersection
of the admissible dualizing sheaf. The stable Arakelov and admissible
self-intersections satisfy
\begin{align}
 \overline\omega_{\mathrm{st}}^{\,2}
   &=g(2\log N+\log N_1)+O(gL_N),\label{eq:x0-stable-main}\\
 \overline\omega_a^{\,2}
   &=g\left(2\log N+\tfrac23\log N_1\right)+O(gL_N).
   \label{eq:x0-admissible-main}
\end{align}
\end{theorem}

\begin{proof}
We use the analytic and height terms of
\cite[Proposition~2.4 and Theorem~4.1]{JKSS}. In our normalization
these estimates give, for every $\eta>0$,
\[
 A_\infty=2g\log N-4g\sum_{p\mid N}\frac{p\log p}{p^2-1}+O(g),
 \qquad H_N=O_\eta(N^\eta).
\]
The Green function and the height of the class $[K_X-D(0)]$
depend only on the complex marked curve and the generic Jacobian,
respectively. We can therefore use these estimates after passing
to a field of semistable reduction. By \eqref{eq:x0-logsum} we
obtain $A_\infty+H_N=2g\log N+O(gL_N)$. We apply
Proposition~\ref{prop:x0-cusps} and
Corollary~\ref{cor:x0int-asymptotics} to obtain
\eqref{eq:x0-stable-main}.

By \cite[Theorem~5.5]{Zha93} we have
\begin{equation}\label{eq:x0-admissible-exact}
 \overline\omega_a^{\,2}
 =\overline\omega_{\mathrm{st}}^{\,2}-\epsilon_{\mathrm{fin}}
 =A_\infty+H_N+\sum_{p\mid N}(B_p-\epsilon_p)\log p .
\end{equation}
The second equality follows from \eqref{eq:x0-tails-eps}, since
the two terms involving $T_p$ cancel. We subtract
\eqref{eq:x0-epsfin} from \eqref{eq:x0-stable-main} to obtain
\eqref{eq:x0-admissible-main}.
\end{proof}

\begin{remark}
For the minimal regular model over $\mathbb Z$,
\cite[Theorem~4.1]{JKSS} gives the self-intersection
$3g\log N+O(gL_N)$. Its geometric contribution has main term
$g\log N$. On the semistable model the corresponding term is
$g\log N_1$, so the difference between the two self-intersections
is $g\log(N/N_1)+O(gL_N)$.
\end{remark}

\subsection{The stable Faltings height}

We use the absolute stable Faltings height of $J_0(N)$ and the
normalization of Faltings' delta-invariant in \cite[(1)]{JKSS}.
For the semistable model the arithmetic Noether formula reads
\begin{equation}\label{eq:x0-noether}
 12h_F^{\mathrm{st}}(J)
  =\overline\omega_{\mathrm{st}}^{\,2}+\Delta_{\mathrm{st}}
       +\delta_F(X(\mathbb C))-4g\log(2\pi).
\end{equation}
Indeed, at a place $v\mid p$ each node of the regular semistable
model contributes $1/e_v$ to the normalized length. The sum of the
local discriminant terms divided by $[F:\mathbb Q]$ therefore gives
$\Delta_{\mathrm{st}}$ on the relatively minimal model.

\begin{theorem}\label{thm:x0-faltings}
In terms of the two cusp integrals the stable Faltings height is
given by
\begin{equation}\label{eq:x0-faltings-exact}
\begin{aligned}
 12h_F^{\mathrm{st}}(J_0(N))
   ={}&A_\infty+H_N+\delta_F(X(\mathbb C))-4g\log(2\pi)\\
      &+\sum_{p\mid N}\left(\ell_p+
       \frac{E_{00}^{(p)}-gE_{0\infty}^{(p)}}{g-1}\right)\log p.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:x0-faltings-main}
 h_F^{\mathrm{st}}(J_0(N))
     =\frac g6(\log N+\log N_1)+O(gL_N).
\end{equation}
\end{theorem}

\begin{proof}
We substitute \eqref{eq:x0-cusps} into \eqref{eq:x0-noether}.
At every bad prime the finite contribution is
$B_p+T_p+\ell_p^{\mathrm{st}}=B_p+\ell_p$.
This gives \eqref{eq:x0-faltings-exact} on the graph retaining
both cusps. By \cite[Theorem~2.3]{JKSS} we have
$\delta_F(X(\mathbb C))=O(g)$. Equations~\eqref{eq:x0-discriminant}
and \eqref{eq:x0-stable-main} now give
\[
 12h_F^{\mathrm{st}}(J)=2g\log N+2g\log N_1+O(gL_N),
\]
as claimed.
\end{proof}

For squarefree $N$ the leading term is $g\log N/3$. If every
prime dividing $N$ occurs to exponent at least two, the leading
term is $g\log N/6$. For fixed $p,M$ with $p\nmid M$ the genus
formula gives the more explicit specialization
\[
 h_F^{\mathrm{st}}(J_0(p^nM))
 \sim\frac{(p+1)\mu_0(M)}{72}\,np^{n-1}\log p
 \qquad(n\longrightarrow\infty).
\]

\subsection[The phi-invariant and the Bogomolov bounds]{The $\varphi$-invariant and the Bogomolov bounds}

We write $\varphi_{\mathrm{ZK}}(X(\mathbb C))$ for the archimedean
Zhang--Kawazumi invariant. With our absolute normalization the
global invariant is
\[
 \Phi(X)=\varphi_{\mathrm{ZK}}(X(\mathbb C))+\varphi_{\mathrm{fin}}.
\]
By \cite[Theorem~6.3]{JKSS} the first term is
$g+O(g^{1-1/28})$. In particular,
\begin{equation}\label{eq:x0-Phi}
 \Phi(X)=g+\sum_{p\mid N}\varphi_p^{\mathrm{st}}\log p
             +O(g^{1-1/28})
        =\frac g6\log N_1+O(gL_N).
\end{equation}
The first expression retains the archimedean contribution when
$N_1$ is small. We will use the admissible self-intersection to
obtain a lower bound that grows with $\log N$ even when $N_1=1$.

Choose $\xi\in\operatorname{Pic}^1(X_{\overline{\mathbb Q}})$ with
$D\xi=[K_X]$. For a class $\alpha$ of degree one we denote the image
of $P\mapsto[P]-\alpha$ in $J$ by $Z_\alpha$ and put
\[
 e_\alpha(X)=
 \sup_{\substack{S_0\subset X(\overline{\mathbb Q})\\ S_0\ \mathrm{finite}}}
 \ \inf_{P\in X(\overline{\mathbb Q})\setminus S_0}
         \widehat h_\Theta([P]-\alpha).
\]
This is the essential minimum for the indicated embedding.
Two choices of $\xi$ differ by torsion and give the same heights.

\begin{lemma}\label{lem:x0-essential}
Let $h'_\Theta(Z_\alpha)$ denote the normalized N\'eron--Tate height
of the curve for the principal polarization. Then
\begin{align}
 h'_\Theta(Z_\alpha)
  &=\frac{\overline\omega_a^{\,2}}{8(g-1)}
       +\frac{g-1}{g}\widehat h_\Theta(\alpha-\xi),
       \label{eq:x0-cycle}\\
 h'_\Theta(Z_\alpha)&\leq e_\alpha(X)\leq 2h'_\Theta(Z_\alpha).
       \label{eq:x0-minima}
\end{align}
In particular, for every $\alpha$ we have
\[
 e_\alpha(X)\geq\frac{\overline\omega_a^{\,2}}{8(g-1)}
               \geq\frac{\Phi(X)}{8(2g+1)} .
\]
\end{lemma}

\begin{proof}
The identity \eqref{eq:x0-cycle} is the height formula for the
Abel--Jacobi curve in \cite[(1.3)]{deJongCycles}.
The inequalities \eqref{eq:x0-minima} follow from Zhang's theorem
of successive minima and nonnegativity of the point heights,
see \cite[Theorem~5.2]{ZhangMinima} and \cite[(1.1)]{deJongCycles}.
Finally, \cite[Theorem~1.2]{WilmsIntersection} gives
$\overline\omega_a^{\,2}\geq(g-1)\Phi(X)/(2g+1)$ after division
by the degree of the field of definition.
\end{proof}

\begin{corollary}[Bogomolov bounds for $X_0(N)$]\label{cor:x0-bogomolov}
Put
\[
 b_N=\tfrac14\log N+\tfrac1{12}\log N_1 .
\]
For $\alpha\in\{\xi,[0],[\infty]\}$ we have
\begin{equation}\label{eq:x0-bogomolov}
 h'_\Theta(Z_\alpha)=b_N+O(L_N),\qquad
 b_N-C_0L_N\leq e_\alpha(X)\leq 2b_N+C_0L_N
\end{equation}
with an absolute constant $C_0$. The lower bound holds for every
class $\alpha$ of degree one. For each fixed $0<\delta<1$ and
all sufficiently large $N$ prime to $6$, the set
\[
 \left\{P\in X_0(N)(\overline{\mathbb Q}):
   \widehat h_\Theta([P]-\alpha)\leq(1-\delta)b_N\right\}
\]
is finite for every such $\alpha$.
\end{corollary}

\begin{proof}
By \eqref{eq:x0-admissible-main} we have
\[
 \frac{\overline\omega_a^{\,2}}{8(g-1)}
  =\frac{g}{g-1}\left(\frac14\log N+\frac1{12}\log N_1\right)
         +O(L_N)
  =b_N+O(L_N).
\]
The second term in \eqref{eq:x0-cycle} vanishes for $\alpha=\xi$.
For $i=0,\infty$ we use $D([i]-\xi)=[D(i)-K_X]$ to get
\[
 \widehat h_\Theta([i]-\xi)=-\frac{H_N}{2D^2}=o(1).
\]
Lemma~\ref{lem:x0-essential} gives \eqref{eq:x0-bogomolov} and
the uniform lower bound. Since $b_N\geq(\log N)/4$, we have
$C_0L_N<\delta b_N$ for all sufficiently large $N$. The threshold
is then strictly below the essential minimum, which proves finiteness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:intro-bogomolov}]
Since $L_N=o(b_N)$, Corollary~\ref{cor:x0-bogomolov} gives
\[
 (1-\epsilon)b_N<e_{[\infty]}(X)<(2+\epsilon)b_N
\]
for all sufficiently large $N$. Both assertions now follow from the
definition of the essential minimum.
\end{proof}

For squarefree $N$ the lower threshold has leading term $(\log N)/3$.
For $N=p^n$ with $n\geq2$ it has leading term $(\log N)/4$.
If we use the polarization $2\Theta$, all the point heights and
the two bounds for the essential minimum are multiplied by two.

\begin{corollary}\label{cor:x0-translate-count}
Suppose that $0<\delta<1$. For all sufficiently large $N$ prime to $6$
and every degree-one class $\alpha$, we have
\[
 \#\{P\in X(\overline{\mathbb Q}):
       \widehat h_\Theta([P]-\alpha)\leq(1-\delta)b_N\}
 <
 \frac{6.4\cdot10^{11}g^{17/3}}{\delta}
 \left(1+10^{-6}\log\frac2\delta\right).
\]
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:x0-bogomolov}, the set in question is finite.
We may thus choose a number field $K$ over which all its points,
$\xi$ and $\alpha$ are defined. We apply \cite[Theorem~1.11(1)]{YYZ26}
with center $x=\alpha-\xi$ and
\[
 r^2=\frac{1-\delta/2}{8g}.
\]
After dividing by $[K:\mathbb Q]$, the squared distance to $x$ is
$\widehat h_\Theta([P]-\alpha)$, and the squared radius is
\[
 r^2\overline\omega_a^{\,2}
 =(1-\delta/2)(b_N+O(L_N))
 \geq(1-\delta)b_N
\]
for all sufficiently large $N$ by \eqref{eq:x0-admissible-main}.
The result follows since $1-8gr^2=\delta/2$.
\end{proof}

\clearpage
\appendix 
\section{Ramified CM affinoids for even \texorpdfstring{$m$}{m}}

In this section, we prove the equivariance and stability assertions
of \cite[Theorem~5.1.2]{WS16} for ramified even vertices,
including the case where $m=0$.

Throughout, $p$ is odd, $C$ is a complete algebraically closed extension of
$\Qp$, and $G_0$ is a one-dimensional formal group of height two over the
residue field of $C$. Its rational endomorphism algebra is $D$, with maximal
order $\OD$. The formal vector space $\GG$ carries the action of $D$.
We use Weinstein's distinction between formal-vector-space elements and
their coordinates: the coordinate of $\mathbf T$ is denoted by
$T=[\mathbf T]$. The base field remains $\Qp$, so Weinstein's
residue-field cardinality is $q=p$.

We first record the norm estimates used below. Let $B$ be a complete
nonarchimedean normed $C$-algebra with multiplicative norm $|\cdot|$
extending the absolute value on $C$, and put
\[
 B^+=\{b\in B:|b|\leq1\}.
\]
For $\mathbf T,\mathbf V\in\GG(B^+)$ with $|T|,|V|<1$, we have
\begin{equation}\label{eq:norms}
 \begin{gathered}
 \bigl|[\mathbf T+\mathbf V]\bigr|
 \leq\max\{|T|,|V|\},\qquad
 \bigl|[d\mathbf T]\bigr|=|T|^{p^{\operatorname{ord}_D(d)}},\\
 \operatorname{ord}_D(d):=v_p(\Nrd(d))=2v_D(d),\qquad d\in D^\times.
 \end{gathered}
\end{equation}
The first inequality follows from the integral formal group law.
For the second, \cite[Lemma~5.2.2]{WS16} expresses $[d\mathbf T]$
as an $\mathcal O_C$-unit multiple of $T^{p^{\operatorname{ord}_D(d)}}$ plus terms of strictly smaller
norm. Multiplicativity gives the stated equality. Below, $B$ will be
the coordinate algebra of $\Y_{x,m}$ with its Gauss norm.

Let $x$ have CM by a ramified quadratic extension $L/\Qp$. We write
\[
 i=i_{2,x}:L\hookrightarrow D,
 \qquad \sigma\in\operatorname{Gal}(L/\Qp)\setminus\{1\}.
\]
There are a $\Qp$-basis $(\alpha_1,\alpha_2)$ of $L$ and a nonzero
$\mathbf{x}_0\in\GG(\mathcal O_C)$ such that the image of $x$ in $\GG^2$ is
\[
 \mathbf{x}_j=i(\alpha_j)\mathbf{x}_0,\qquad j=1,2.
\]
The variables $\mathbf{Y}_1,\mathbf{Y}_2$ are determined by
\begin{equation}\label{eq:coordinates}
 \mathbf{X}_j=i(\alpha_j)(\mathbf{x}_0+\mathbf{Y}_1)+i(\alpha_j^\sigma)\mathbf{Y}_2,
 \qquad j=1,2.
\end{equation}
Equivalently, with
\[
 A=\begin{pmatrix}\alpha_1&\alpha_2\\
                   \alpha_1^\sigma&\alpha_2^\sigma\end{pmatrix},
\]
this is Weinstein's equation~(5.4.1):
\[
 (\mathbf{X}_1,\mathbf{X}_2)
 =(\mathbf{x}_1,\mathbf{x}_2)+(\mathbf{Y}_1,\mathbf{Y}_2)A.
\]
Here the entries of $A$ act through $i$. We write
\[
 X_j=[\mathbf{X}_j],\qquad Y_j=[\mathbf{Y}_j],\qquad
 x_0=[\mathbf{x}_0],
\]
and use the same convention for primed variables.
All additions and scalar actions in the formal-vector-space formulas take
place in $\GG$.
For even $m\geq0$, the ramified case of
\cite[Definition~5.4.2]{WS16} is
\begin{equation}\label{eq:domain}
 \Y_{x,m}
 =\left\{|Y_1|\leq |x_0|^{p^m},\quad
             |Y_2|\leq |x_0|^{p^{m/2}}\right\},
 \qquad
 \Zcal_{x,m}=\Y_{x,m}\cap\M.
\end{equation}
The inequalities in \eqref{eq:domain} are conditions on the valuations
defining points of the ambient adic space.
Here $\M$ is the fixed nonzero determinant fiber containing $x$.
Its acting group is
\[
 \mathcal G
 =\{(a_1,a_2)\in\mathrm{GL}_2(\Qp)\times D^\times:
                  \det(a_1)=\Nrd(a_2)\}.
\]

To express the defining inequalities in terms of an algebra norm, put
\[
 Z_1=Y_1/x_0^{p^m},\qquad Z_2=Y_2/x_0^{p^{m/2}}.
\]
Then
\[
 \Y_{x,m}=\operatorname{Spa}(R,R^+),\qquad
 R=C\langle Z_1^{1/p^\infty},Z_2^{1/p^\infty}\rangle,\qquad
 R^+=\mathcal O_C\langle Z_1^{1/p^\infty},Z_2^{1/p^\infty}\rangle,
\]
with compatible choices of the roots of the constants used in the
normalization. The Gauss norm on $R$ is multiplicative. Indeed, the
usual Gauss norms on
\[
 R_n=C\langle Z_1^{1/p^n},Z_2^{1/p^n}\rangle,\qquad n\geq0,
\]
are multiplicative and compatible under the isometric inclusions
$R_n\hookrightarrow R_{n+1}$. Multiplicativity passes to their
completed union $R$. This is the perfectoid version of Gauss' lemma
used in \cite[Section~5.5]{WS16}.

The Gauss norm equals the supremum over the rank-one points of
$\Y_{x,m}$ normalized to extend the absolute value on $C$:
every such point is bounded by it, and the
Gauss norm itself defines a point attaining the supremum. Moreover,
\[
 R^+=\{f\in R:\|f\|_{\mathrm G}\leq1\},\qquad
 \|f\|_{\mathrm G}\leq|c|
 \iff f/c\in R^+\quad(c\in C^\times).
\]
The latter condition implies $|f(y)|\leq|c(y)|$ at every adic point $y$.
Below, $|f|$ denotes the Gauss norm in the source affinoid algebra; thus
\begin{equation}\label{eq:coordinate-gauss-norms}
 |Z_1|=|Z_2|=1,\qquad
 |Y_1|=|x_0|^{p^m},\qquad |Y_2|=|x_0|^{p^{m/2}}.
\end{equation}
In particular, ``smaller terms'' refers to this norm.

For an ambient coordinate change, bounds of norm at most $1$ on the
normalized target coordinates also bound their compatible $p$-power
roots. They define a bounded homomorphism of affinoid pairs and hence
a restriction to the indicated domains. The same bounds for the
inverse give equality. This criterion is used throughout the proofs.

The domain is independent of the auxiliary choice of $\mathbf x_0$.
Indeed, another choice has the form
\[
 \mathbf x'_0=i(c)\mathbf x_0,\qquad
 \alpha'_j=c^{-1}\alpha_j,\qquad c\in L^\times,
\]
and \eqref{eq:coordinates} gives
$\mathbf Y'_1=i(c)\mathbf Y_1$ and
$\mathbf Y'_2=i(c^\sigma)\mathbf Y_2$.
By \eqref{eq:norms}, the norms of $x_0,Y_1,Y_2$ are all raised
to the power $p^{\operatorname{ord}_D(i(c))}$. The normalized primed coordinates
therefore have norm $1$; applying the criterion in both directions
proves independence.

For $a=(a_1,a_2)\in\mathcal G$, the data at $x^a$ can be chosen as
$i'=a_2^{-1}ia_2$, $(\alpha'_1,\alpha'_2)=(\alpha_1,\alpha_2)a_1$, and
\begin{equation}\label{eq:transformed-data}
 \mathbf x'_0=a_2^{-1}\mathbf x_0,\qquad
 \mathbf Y'_j=a_2^{-1}\mathbf Y_j\quad(j=1,2).
\end{equation}
By \eqref{eq:norms}, the source Gauss norms of $x_0,Y_1,Y_2$
are all raised to the power $p^{-\operatorname{ord}_D(a_2)}$.
The defining bounds are therefore preserved in both directions.
Since $a$ also preserves $\M$, we obtain
\[
 \Y_{x,m}^{\,a}=\Y_{x^a,m},\qquad
 \Zcal_{x,m}^{\,a}=\Zcal_{x^a,m}.
\]

\subsection{Stability under the linking group}

The embeddings of $L$ in the two factors are suppressed in this section.
We choose a uniformizer $\pi_L\in L$ with $\pi_L^\sigma=-\pi_L$
and normalize $v_L(\pi_L)=1$. In ramified CM coordinates,
\begin{equation}\label{eq:orders}
 \begin{gathered}
 \A=\OL\oplus\OL \varpi_1,\qquad
 \OD=\OL\oplus\OL \varpi_2,\\
 \varpi_i b=b^\sigma \varpi_i,\qquad \varpi_1^2=1,\qquad
 \varpi_2^2=\nu\in\Zp^\times.
 \end{gathered}
\end{equation}
Here $\varpi_1$ is the Galois-conjugation operator in the matrix factor.
For $b\in L^\times$ the ramification gives
$\operatorname{ord}_D(i(b))=v_L(b)$. In particular,
\begin{equation}\label{eq:coefficient-bound}
 b\in\pi_L^t\OL
 \quad\Longrightarrow\quad
 \bigl|[b\mathbf T]\bigr|\leq|T|^{p^t},
 \qquad
 \bigl|[\varpi_2\mathbf T]\bigr|=|T|.
\end{equation}
The assertion for $b=0$ is interpreted directly.

For even $m=2s$, the linking order is
\begin{equation}\label{eq:linking}
 \mathcal L_{x,2s}
 =\Delta_x(\OL)
  +(\pi_L^{2s}\OL\times\pi_L^{2s}\OL)
  +(\pi_L^s\OL \varpi_1\times\pi_L^s\OL \varpi_2).
\end{equation}
We distinguish the full linking group from its determinant-compatible subgroup:
\begin{equation}\label{eq:groups}
 \K_{x,2s}=\Delta_x(L^\times)\mathcal L_{x,2s}^{\times},
 \qquad
 \K^1_{x,2s}=\K_{x,2s}\cap\mathcal G.
\end{equation}

\begin{proposition}\label{prop:stability}
For every $s\geq0$,
\[
 \Y_{x,2s}^{\,u}=\Y_{x,2s}\quad(u\in \K_{x,2s}),
 \qquad
 \Zcal_{x,2s}^{\,u}=\Zcal_{x,2s}\quad(u\in \K^1_{x,2s}).
\]
\end{proposition}
\begin{proof}
All norms are taken in the source algebra $R$ of $\Y_{x,2s}$.
We use the coordinates
\[
 \mathbf{U}_1=\mathbf{x}_0+\mathbf{Y}_1,\qquad \mathbf{U}_2=\mathbf{Y}_2.
\]
For $h=a+b\varpi_1$ in the matrix factor, \eqref{eq:coordinates} gives
\begin{equation}\label{eq:matrix-action}
 \mathbf{U}'_1=a\mathbf{U}_1+b^\sigma \mathbf{U}_2,\qquad
 \mathbf{U}'_2=b\mathbf{U}_1+a^\sigma \mathbf{U}_2.
\end{equation}
For the right action of $(1,d)$, if $d^{-1}=c+e\varpi_2$, the relation
$\varpi_2\alpha=\alpha^\sigma \varpi_2$ gives
\begin{equation}\label{eq:quaternion-action}
 \mathbf{U}'_1=c\mathbf{U}_1+e\varpi_2 \mathbf{U}_2,\qquad
 \mathbf{U}'_2=c\mathbf{U}_2+e\varpi_2 \mathbf{U}_1.
\end{equation}
Here $U_i=[\mathbf U_i]$.

\medskip\noindent
\emph{Diagonal factors.}
For $\ell\in L^\times$, combining the two actions gives
\[
 \Delta_x(\ell):(\mathbf{Y}_1,\mathbf{Y}_2)
 \longmapsto\bigl(\mathbf{Y}_1,(\ell^\sigma/\ell)\mathbf{Y}_2\bigr).
\]
Since $\ell^\sigma/\ell\in\OL^\times$, both coordinate norms are
unchanged by \eqref{eq:norms}. The same holds for $\ell^{-1}$,
so $\Delta_x(\ell)$ preserves $\Y_{x,2s}$ for every $s\geq0$.

\medskip\noindent
\emph{Positive even levels: factorization.}
Suppose $s\geq1$. A unit of \eqref{eq:linking} has the form
\[
 (a+b\varpi_1,c+e\varpi_2),\qquad
 a-c\in\pi_L^{2s}\OL,\quad b,e\in\pi_L^s\OL,
 \quad a,c\in\OL.
\]
Its second entry is in $\OD^\times$. As $e\varpi_2\in\pi_L\OD$, this forces
$c\in\OL^\times$. Multiplication on the left by $\Delta_x(c^{-1})$
therefore expresses this unit as a product of a diagonal factor and factors
\begin{equation}\label{eq:factors}
 \begin{gathered}
 (h,1),\qquad (1,d),\\
 h=a_0+b_0\varpi_1,\qquad
 a_0\in1+\pi_L^{2s}\OL,\quad b_0\in\pi_L^s\OL,\\
 d=1+t\varpi_2,\qquad t\in\pi_L^s\OL.
 \end{gathered}
\end{equation}
It suffices to prove that these factors and their inverses preserve the domain.
For the remaining estimates, put
\[
 r=|x_0|\in(0,1),\qquad
 R_1=r^{p^{2s}},\qquad R_2=r^{p^s}.
\]

\medskip\noindent
\emph{Matrix factors.}
Writing $h=a+b\varpi_1$ as in \eqref{eq:factors}, equation~\eqref{eq:matrix-action}
becomes
\begin{equation}\label{eq:matrix-centered}
 \begin{aligned}
 \mathbf{Y}'_1&=a\mathbf{Y}_1+b^\sigma \mathbf{Y}_2+(a-1)\mathbf{x}_0,\\
 \mathbf{Y}'_2&=b\mathbf{Y}_1+a^\sigma \mathbf{Y}_2+b\mathbf{x}_0.
 \end{aligned}
\end{equation}
In $R$, the diagonal unit terms have Gauss norms $R_1,R_2$,
respectively. By \eqref{eq:coefficient-bound}, the other terms satisfy
\begin{equation}\label{eq:bounds}
 \begin{aligned}
 \bigl|[b^\sigma \mathbf{Y}_2]\bigr|&\leq R_2^{p^s}=R_1,
 &\bigl|[(a-1)\mathbf{x}_0]\bigr|&\leq R_1,\\
 \bigl|[b\mathbf{Y}_1]\bigr|&\leq R_1^{p^s}=r^{p^{3s}}\leq R_2,
 &\bigl|[b\mathbf{x}_0]\bigr|&\leq R_2.
 \end{aligned}
\end{equation}
Thus $|Y'_i|\leq R_i$, so $(h,1)$ maps $\Y_{x,2s}$ into itself.
Writing $N=N_{L/\Qp}$, we have
\[
 h^{-1}=\frac{a^\sigma-b\varpi_1}{N(a)-N(b)},\qquad
 N(a)-N(b)\in1+\pi_L^{2s}\OL.
\]
The inverse satisfies the same coefficient bounds, proving
$\Y_{x,2s}^{\,(h,1)}=\Y_{x,2s}$.

\medskip\noindent
\emph{Quaternion factors.}
For $d=1+t\varpi_2$ as in \eqref{eq:factors},
\[
 d^{-1}=c+e\varpi_2,\qquad
 c=(1-\nu N(t))^{-1},\qquad e=-t(1-\nu N(t))^{-1}.
\]
Since $N(t)\in\pi_L^{2s}\OL\cap\Qp$, we have
$c\in1+\pi_L^{2s}\OL$ and $e\in\pi_L^s\OL$.
Equation~\eqref{eq:quaternion-action} gives
\begin{equation}\label{eq:quaternion-centered}
 \begin{aligned}
 \mathbf{Y}'_1&=c\mathbf{Y}_1+e\varpi_2 \mathbf{Y}_2+(c-1)\mathbf{x}_0,\\
 \mathbf{Y}'_2&=c\mathbf{Y}_2+e\varpi_2 \mathbf{Y}_1+e\varpi_2 \mathbf{x}_0.
 \end{aligned}
\end{equation}
By \eqref{eq:coefficient-bound},
\[
 \bigl|[e\varpi_2 \mathbf{Y}_2]\bigr|,\ \bigl|[(c-1)\mathbf{x}_0]\bigr|\leq R_1,
 \qquad
 \bigl|[e\varpi_2 \mathbf{Y}_1]\bigr|,\ \bigl|[e\varpi_2 \mathbf{x}_0]\bigr|\leq R_2.
\]
Hence $|Y'_i|\leq R_i$. The inverse transformation has $c=1$ and
$e=t$, so the same bounds prove $\Y_{x,2s}^{\,(1,d)}=\Y_{x,2s}$.
This proves $\K_{x,2s}$-stability for $s\geq1$.

\medskip\noindent
\emph{Level zero.}
Here $\mathcal L_{x,0}=\A\times\OD$ and, with $r=|x_0|$,
\[
 |Y_1|=|Y_2|=r,\qquad |U_1|,|U_2|\leq r.
\]
For $h=a+b\varpi_1\in\A^\times$ and
$d^{-1}=c+e\varpi_2\in\OD^\times$, all four coefficients lie
in $\OL$. Equations \eqref{eq:matrix-action} and
\eqref{eq:quaternion-action}, together with
\eqref{eq:coefficient-bound}, therefore give $|U'_1|,|U'_2|\leq r$
for either action. Since
\[
 \mathbf Y'_1=\mathbf U'_1-\mathbf x_0,\qquad
 \mathbf Y'_2=\mathbf U'_2,
\]
we obtain $|Y'_1|,|Y'_2|\leq r$.
The inverses also have integral coefficients, so both actions preserve
$\Y_{x,0}$. Together with the diagonal factors, this proves
$\K_{x,0}$-stability.

Finally, every element of $\K^1_{x,2s}$ preserves $\M$. Intersecting the
equalities for $\Y_{x,2s}$ with $\M$ proves the assertion for $\Zcal_{x,2s}$.
\end{proof}

Consequently, for even $m$, the assignment $[x,m]\mapsto\Zcal_{x,m}$, with
$[x,m]$ as in \cite[Definition~6.3.1]{WS16}, is well-defined and
$\mathcal G$-equivariant. Indeed, if $y=x^u$ with
$u\in\K^1_{x,m}$, then
\[
 \Zcal_{y,m}=\Zcal_{x,m}^{\,u}=\Zcal_{x,m}.
\]

We fix the determinant $\mathbf t$ and the lattice chain. We first
consider a CM point $x$ with endomorphism ring $\mathcal O_L$.
For the basis $(1,\pi_L)$ of $L$ over $\Qp$, equation~\eqref{eq:coordinates} gives
\[
 \mathbf x_0+\mathbf Y_1
  =\tfrac12(\mathbf X_1+\pi_L^{-1}\mathbf X_2),
 \qquad
 \mathbf Y_2=\tfrac12(\mathbf X_1-\pi_L^{-1}\mathbf X_2).
\]
Since $2$ is a unit and $|[\pi_L\mathbf T]|=|T|^p$, the two
inequalities at $m=0$ are precisely
\begin{equation}\label{eq:common-ramified-box}
        |X_1|\leq r,\qquad |X_2|\leq r^p,\qquad
        r=|[\mathbf t]|^{1/(2p)} .
\end{equation}
Indeed, translation by $\mathbf x_0$ preserves the closed ball of
radius $|x_0|$, and $|[\mathbf t]|=|x_0|^{2p}$ by
\cite[\S5.5, p.~52]{WS16}. The calculation for $m=0$ above shows
that these inequalities are preserved by $\A^\times$.

Since the inequalities in \eqref{eq:common-ramified-box} are independent
of $L$, the two ramified quadratic extensions give rise to the same
affinoid. We pass to the upper Iwahori convention by replacing
$(\mathbf X_1,\mathbf X_2)$ by $(\mathbf X_2,-\mathbf X_1)$, which
preserves the determinant. For conductor exponent $k$, the result
follows by applying $(\diag(1,p),\Phi)^{-k}$, with $\Nrd(\Phi)=p$,
to both affinoids, see \eqref{eq:transformed-data}.

\subsection{The transverse coordinate at the Shilov point}

\begin{lemma}[Transcendence from equivariance]
\label{lem:ramified-even-transverse-reduction}
Let $s\geq1$, and suppose that $\Zcal_{x,2s}$ has a unique
Shilov point $\xi$. Then
\[
 |Y_2(\xi)|=|x_0|^{p^s},
\]
and the reduction of $Z_2=Y_2/x_0^{p^s}$ in
$\widetilde{\mathcal H(\xi)}$ is transcendental over
$\kappa=\widetilde C$.
\end{lemma}

\begin{proof}
Since $p$ is odd and $v_p(N_{L/\Qp}(\pi_L^s))=s\geq1$,
choose
\[
 c\in1+p^s\Zp,
 \qquad c^2=1-N_{L/\Qp}(\pi_L^s),
 \qquad g=(1+\pi_L^s\varpi_1,c).
\]
Then $\det(1+\pi_L^s\varpi_1)=c^2=\Nrd(c)$ and
$1-c\in\pi_L^{2s}\OL$. Both $g$ and $g^{-1}$ belong to
$\mathcal L_{x,2s}$: the first component of $g^{-1}$ is
$c^{-2}(1-\pi_L^s\varpi_1)$, and
$c^{-2}-c^{-1}=c^{-2}(1-c)\in\pi_L^{2s}\OL$.
Thus $g\in\K^1_{x,2s}$, so Proposition~\ref{prop:stability}
shows that $g$ preserves $\Zcal_{x,2s}$.

The coordinate-action formulas give
\[
 \mathbf Y'_2
 =c^{-1}(\mathbf Y_2+\pi_L^s\mathbf x_0+\pi_L^s\mathbf Y_1).
\]
In the ambient Gauss norm, with $r=|x_0|$ and $R_2=r^{p^s}$,
\[
 |Y_2|=|[\pi_L^s\mathbf x_0]|=R_2,
 \qquad
 |[\pi_L^s\mathbf Y_1]|\leq r^{p^{3s}}<R_2.
\]
Since $c^{-1}\equiv1\pmod p$, the initial-form rules for
addition and scalar action \cite[Lemma~5.2.2(1)]{WS16} give
\[
 |Y'_2-Y_2-[\pi_L^s\mathbf x_0]|<R_2.
\]
After division by $x_0^{p^s}$ and restriction to
$\Zcal_{x,2s}$, this gives
\[
 \overline{Z'_2}=\overline{Z_2}+\eta,
 \qquad
 \eta=\overline{\frac{[\pi_L^s\mathbf x_0]}{x_0^{p^s}}}
 \in\kappa^\times.
\]

Uniqueness of the Shilov point implies $g(\xi)=\xi$.
Hence $g$ induces a $\kappa$-automorphism of
$\widetilde{\mathcal H(\xi)}$ taking $\overline{Z_2}$ to
$\overline{Z_2}+\eta$. Since $\eta\neq0$, this element cannot
belong to $\kappa$. As $\kappa$ is algebraically closed,
$\overline{Z_2}$ is transcendental over $\kappa$.
In particular it is nonzero, so $|Z_2(\xi)|=1$.
\end{proof}

\printbibliography

\end{document}